\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.89]{helvet}
\usepackage{lmodern}

\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=21pt,headsep=13pt,footskip=29pt]{geometry}
\usepackage{microtype,graphicx,booktabs,array,xcolor,caption,fancyhdr,titlesec,enumitem,needspace}
\DisableLigatures{encoding = T1, family = lmtt}
\usepackage{hyperref}
\definecolor{ink}{HTML}{172F42}
\definecolor{sea}{HTML}{006D70}
\definecolor{grayblue}{HTML}{465C6E}
\definecolor{ruleblue}{HTML}{9DBABF}
\definecolor{rust}{HTML}{9F3F19}
\hypersetup{colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,
 pdfauthor={Joshua Wicoff},
 pdftitle={A lower bound of 43 vertices for 4-regular matchstick graphs},
 pdfsubject={Computer-assisted proof in discrete geometry. Open Inquiry preprint, version 1.0.}}
\renewcommand{\subsectionmark}[1]{}
\newcommand{\folio}{\textcolor{sea}{\sffamily\bfseries\thepage}}
\newcommand{\hfont}{\sffamily\fontsize{8.5}{10}\selectfont\color{grayblue}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{ruleblue}\leaders\hrule height .4pt\hfill}}
\fancypagestyle{front}{\fancyhf{}\fancyfoot[L]{\hfont OPEN INQUIRY\quad /\quad PREPRINT 1.0\quad /\quad 28 DECEMBER 2026}\fancyfoot[R]{\folio}\renewcommand{\headrule}{}}
\titleformat{\section}{\color{ink}\sffamily\Large\bfseries}{\textcolor{sea}{\thesection}}{.7em}{}
\titleformat{\subsection}{\color{sea}\sffamily\large\bfseries}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.3ex plus 1ex minus .3ex}{1.2ex}
\titlespacing*{\subsection}{0pt}{2ex plus .8ex minus .3ex}{.7ex}
\setlist{leftmargin=1.6em,itemsep=2pt,topsep=3pt,parsep=0pt}
\newtheoremstyle{proofnote}{7pt}{5pt}{\normalfont}{}{\color{ink}\sffamily\bfseries}{.}{.55em}{}
\theoremstyle{proofnote}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{claim}[theorem]{Proposition}
\newcommand{\runin}[1]{\par\smallskip\noindent\textcolor{ink}{\sffamily\bfseries #1.}\enspace}
\newcommand{\file}[1]{\texttt{\small\detokenize{#1}}}
\newcommand{\floor}[1]{\left\lfloor #1 \right\rfloor}
\newcommand{\dd}{\delta}
\newcommand{\area}{\mathcal A}
\newcommand{\ii}{\mathrm i}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\K}{\mathbb K}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\string:#1}}
\newcommand{\border}{\par\noindent\textcolor{ruleblue}{\rule{\linewidth}{.45pt}}\par}
\newcommand{\morder}{43}
\newsavebox{\eqbox}\newsavebox{\tabbox}
\newcommand{\boxfit}[1]{\ifdim\wd#1>\linewidth\resizebox{\linewidth}{!}{\usebox{#1}}\else\usebox{#1}\fi}
\pdftrailerid{}
\begin{document}
\thispagestyle{front}
\noindent{\hfont DISCRETE GEOMETRY \hfill COMPUTER-ASSISTED PROOF}\vspace{-3pt}
\border
\vspace{4pt}
{\raggedright\noindent\color{ink}\bfseries\fontsize{24.5}{28.3}\selectfont
A lower bound of 43 vertices for\\4-regular matchstick graphs\par}
\vspace{6pt}
\noindent{\sffamily\color{sea}\bfseries Joshua Wicoff}
\quad{\sffamily\small Independent Researcher}\hfill\href{https://orcid.org/0009-0004-8884-2305}{\small ORCID 0009-0004-8884-2305}\par
\noindent{\small 28 December 2026 \quad $\cdot$ \quad Preprint 1.0 \quad $\cdot$ \quad \href{https://joshuawicoff.com/harborth/}{Paper, code and verification data}}\par
\noindent{\small Primarily AI-generated. No human mathematical verification or peer review. See Appendix~\ref{replay}.}
\vspace{9pt}
\par\noindent\textbf{Abstract.}
We prove that every finite nonempty simple 4-regular matchstick graph has at least 43 vertices. The argument first bounds the size of pieces exposed by cuts. We then remove the outer cycle and enumerate the remaining plane blocks together with their attachments. Area and angle bounds restrict the enumeration. Exact vector identities and inequalities exclude the surviving maps. At order 42 the computation reduces 133,664 records to 57,344 marked maps. Eleven of the last twelve maps have integer certificates, and one admits a direct geometric contradiction. The supplement includes source code and verification data.
\begin{theorem}\label{main}
Let $m_4$ be the minimum order of a finite, nonempty, simple 4-regular matchstick graph in the plane. Then
\[
              \color{sea}\boldsymbol{\morder\ \leq\ m_4\ \leq\ 52}.
\]
\end{theorem}
\noindent
A drawing places distinct vertices at distinct points of $\R^2$. Each edge is a straight segment of length one. Two segments may intersect only at an endpoint common to both. Unjoined vertices may be one unit apart or closer. We allow straight corners and nonconvex faces. There is no symmetry, connectedness or girth hypothesis.
\begin{figure}[h!]
\centering
\includegraphics[width=.91\linewidth]{through39/art/harborth.pdf}
\caption{Harborth's 52-vertex example. Removing the twenty vertices of the outer cycle leaves a core on 32 vertices. The four circled cut vertices occur twice on its outer walk, which therefore has length 36. Section~\ref{upper} certifies the drawing.}
\label{fig:graph}
\end{figure}

\noindent\textbf{Scope.} We exclude every order through 42. Whether 43 is attainable remains open.
\clearpage

\section{Prior work and the structure of the proof}\label{intro}

Harborth's example \cite{harborth} has 52 vertices. Gerbracht \cite{gerbracht} gave an algebraic treatment of its coordinates. Winkler, Dinkelacker and Vogel \cite[Theorem~2]{wdv} give existence at 52. A lower bound requires control over all plane embeddings, including those without symmetry.

Kurz and Pinchasi \cite[\S3]{kp} give a geometric lower bound of 20. Kurz \cite[Theorem~13]{kurz} proves the lower bound 34 for the connected case with zero outer deficit. Applying it to a component gives the same bound here. His argument combines the study of small deficient pieces with a computation for the 3-connected case \cite{fast}. In particular, his Corollary~12 gives the earlier bound 17 for the deficit-four minimum with all defects exterior, and he reports the order-20 upper example for deficit four in Figure~5. We use his ideas of cutting into deficient pieces and testing areas and angles. We supply the reductions and computational tests afresh, including the smaller orders. No undocumented output of the earlier search is used.

\runin{Proof plan}
Each connected component inherits all four edges at each of its vertices. It suffices to exclude connected examples up to order 42. We give four finite arguments. The first uses a common ceiling $N=39$. The other three fix the order and rederive the separation conditions, including equality cases that the first argument does not need.

\begin{center}
\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}llrl@{}}\toprule
Order & Sections & Marked maps & Main issue\\\midrule
Through 39 & \ref{area}--\ref{ledger} & 45,630 & Repeated outer walks of the core\\
40 & \ref{forty} & 4,209 & Core splits and exact sums\\
41 & \ref{fortyone} & 6,982 & Two pieces of order 20\\
42 & \ref{fortytwo} & 57,344 & Connectors, ties and residual maps\\\bottomrule
\end{tabular}
\end{center}
Counts are taken at the stated verification stages, after different preliminary filters. They exclude auxiliary disks. At the first ceiling an additional 2,406 such disks are used. Counts from two implementations of the same stage must never be added.

\runin{Guide to the computations}
Sections~\ref{area}--\ref{small} bound small deficient pieces. Sections~\ref{cuts}--\ref{boundary} restrict cuts and the rim. Sections~\ref{disks}--\ref{pruning} generate and prune the block trees. Sections~\ref{angles}--\ref{ledger} give the exact tests and their accounting. Each later section states its local notation and records its own tests. We retain the outer face as part of the map, even when the same abstract graph occurs more than once. A filter that cannot certify a contradiction must pass the case onward.

Section~\ref{upper} verifies the known upper bound. Appendices~\ref{short} and~\ref{last} give two checks on the first calculation. Appendix~\ref{replay} explains how to locate the evidence and the scope of the internal reviews. The proof of the lower bound does not use any search above order 42.

\section{Deficit, faces and area}\label{area}

For a connected graph $P$ of maximum degree four let $v$ and $e$ denote its numbers of vertices and edges. Write
\[
 D(P)=4v-2e=\sum_{x\in V(P)}(4-\deg_P x).
\]
In Kurz's incomplete graphs \cite[Definitions 1--2]{kurz}, vertices off the exterior have full degree. For his minima the minimum degree is at least two. In that setting $D$ equals the exterior sum, with each exterior vertex counted once. In our subgraphs a defect can be interior. We always use the total $D$. For a vertex-induced part of a quartic graph $D$ counts precisely the edges leaving it. A singleton has $D=4$ and is excluded whenever we require a piece with an edge.

A \emph{disk} is a 2-connected plane graph with a specified exterior face. Its face boundaries are simple cycles. More generally, let $p$ be the length of the exterior walk, counting edge occurrences, and $s$ the length of a bounded face, with the same convention. A bridge is counted twice on one face. Write $f,T,O$ for the numbers of bounded faces, triangular bounded faces and odd bounded faces, respectively. Put $j(s)=\floor{(s-3)/2}$ and $J=\sum j(s)$ over bounded faces. When their lengths are at least three,
\begin{align}
 f&=v+1-D/2, \notag\\
 T&=p+4-D+\sum_{s\ge5}(s-4),&
 O&=p+4-D+2J. \label{euler}
\end{align}
The sum counts faces with multiplicity. Euler gives the first equality. Subtract $4f$ from $\sum s=2e-p$ for the second. Adding the odd faces of length at least five gives the third.

\subsection{Polygon bounds}
Measure area in units of $\sqrt3/4$, the area of a unit equilateral triangle. A simple odd unit polygon has area at least one by the theorem of Böröczky, Kertész and Makai \cite[Theorem~1]{bkm}, also used in \cite[\S3]{winkler}. To see the odd-perimeter consequence, merge consecutive collinear segments first. Reversal would overlap an edge. The merged lengths are positive integers of odd sum. The theorem reduces the infimum to triangles with sides obtained by signed sums on a partition of the lengths. Their integer perimeter is still odd, precluding degeneracy. In Heron's product for sixteen times the squared Euclidean area the perimeter is at least three and the other three integer factors are at least one. A triangle after merging satisfies the same bound directly.

A simple equilateral quadrilateral is a convex rhombus. Its two vertices off a diagonal are the two distinct intersections of equal circles about the diagonal endpoints. At an angle $\alpha$ in radians its area in our units is $4\sin\alpha/\sqrt3$.

For any simple unit $p$-gon, including a nonconvex one, the polygonal isoperimetric inequality gives the following cap. We use integers $A(p)$ with
\begin{equation}
 \area\ \le\ \frac{p\cot(\pi/p)}{\sqrt3}\ <\ A(p)+1 .
 \label{area:cap}
\end{equation}
\begin{center}
\small\setlength{\tabcolsep}{4.15pt}
\begin{tabular}{@{}r*{18}{r}@{}}\toprule
$p$ &3&4&5&6&7&8&9&10&11&12&13&14&15&16&17&18&19&20\\
$A(p)$&1&2&3&6&8&11&14&17&21&25&30&35&40&46&52&58&65&72\\\bottomrule
\end{tabular}
\end{center}
A weaker cap $\floor{25p^2/136}$ is also safe, by the circle inequality and $\pi\sqrt3>136/25$. Both are used in the code. The rational checks in \file{constants.py} use $3.14159<\pi<3.14160$ from the alternating series in Machin's identity, $1.73205<\sqrt3$, and $\tan x>x+x^3/3+2x^5/15$ on $0<x<\pi/2$, by successive integration of $1+\tan^2 x$. Thus for a disk,
\begin{equation}
  J\ \le\ \floor{(A(p)-p-4+D)/2}.
  \label{jcap}
\end{equation}
Here and below a valid weaker cap may be substituted. We do not use a repeated walk as a simple polygon.

\begin{lemma}[Rhombus area at a vertex]\label{star}
At an interior vertex of degree three or four incident only with triangles and rhombi, at least one triangle forces at least two units of total incident rhombus area.
\end{lemma}
\begin{proof}
Three or more triangles cannot fill the vertex with the allowed faces, since a remaining rhombus angle would have to be at least $\pi$. With one or two triangles the rhombus angles sum to $5\pi/3$ or $4\pi/3$. On the closed box $[0,\pi]^r$ at fixed sum, the concave sine sum takes its minimum at an extreme point. All but at most one angle there are $0$ or $\pi$, so the sine sum is at least $\sqrt3/2$.
\end{proof}
One may add these charges at vertices whose incident rhombus sets are disjoint. For an arbitrary set divide the total by four. Both bounds are valid simultaneously, so a greedy disjoint selection is sufficient. In particular, if $O$ bounded faces are odd, $d$ disjoint stars and $u$ eligible stars require area at least $O+\max(2d,u/2)$.

\section{A finite lemma for small pieces}\label{small}
\begin{lemma}[Computer-assisted]\label{d4}
A connected plane matchstick graph with an edge, maximum degree at most four and $D\le4$ has at least 20 vertices. In particular a connected piece with an edge and $D\le2$ has at least 21 vertices.
\end{lemma}
\begin{proof}
Choose a least-order exception to the first assertion. It has at least four vertices by simplicity. Deleting a vertex of degree $a$ changes $D$ by $2a-4$, taking the sum over components. If the new total is at most four, there must be a nontrivial remaining component. Indeed, at least three vertices remain, and two isolated vertices alone would cost eight. Every component has nonnegative deficit. Minimality therefore rules out a degree at most two. Deficit zero permits deletion of any vertex, and deficit two permits deletion of a degree-three vertex. Only $D=4$ remains, with exactly four trivalent vertices and all others of degree four.

Splitting at a cut vertex gives two smaller connected pieces with edges and deficits summing to $D+4=8$. Each needs at least six by minimality and parity. This is impossible. The graph is a disk. An exterior chord similarly splits it into disks sharing the chord and its ends, so their deficits sum to $D+6=10$, again impossible.

For $p\le7$, $A(p)\le p+1$ implies $J=0$ and $T=p$. At most $3(p-2)$ triangle corners fit at the exterior vertices by the polygon angle sum in units of $60^\circ$. At least six triangle corners are interior, and the charge of even one incident star contradicts the cap. Thus the search range is
\[
                 8\le p\le v\le19,\qquad
        0\le z\le\min(4,v-p),
\]
where $z$ counts interior trivalent vertices. The rim has $4-z$ threes and otherwise fours. For each $p,v,z$ the recursion takes every rim word up to a rotation or reversal, and tries all distributions of the interior defects. The cap for its face and disjoint star costs is $\floor{(A(p)-p)/2}$, using the displayed table through $p=12$ and the circle bound above that. The minimality test on proper disks is justified here even for spanning subgraphs, since dropping an edge raises $D$ by two.

The finite check in \file{small.cpp} with arguments \texttt{19 8 19 4}, followed by the exact tests below, has the following ledger.
\begin{center}\small
\begin{tabular}{@{}lr@{}}\toprule
Chordless records after disk filters & 3,601\\
Distinct maps with marked exterior & 2,406\\
Contradictions from linear angles & 2,240\\
Maps sent to exact vector tests &166\\
Unresolved maps &0\\\bottomrule
\end{tabular}
\end{center}
Of the 166, 33 fail the length test (including equality), three force coincident vertices, three have local and 123 have full polynomial covers, and four fail by Laurent identities. Sections~\ref{disks}, \ref{angles} and~\ref{vectors} justify the procedure. No quartic separator or branch-table assertion enters this calculation.

For the second assertion, an order-20 example of deficit at most two would have a deficient vertex to delete if $D=2$, or allow any deletion if $D=0$. The remaining deficit is at most four, with a nontrivial component of order at most 19, a contradiction.
\end{proof}

\runin{Scope of the lemma}
The distinction between interior and exterior is essential. For example, an interior trivalent vertex is allowed even when all vertices on the selected rim have full degree. The two control drawings used below have $(v,e)=(22,42)$ and $(20,38)$, both with $D=4$. No exact value of a deficit-two minimum is assumed.

\section{Separators and repeated walks}\label{cuts}
Suppose a connected quartic example has $n\le N=39$ vertices. Every edge cut is even, by summing degrees on one side. In a cut of size two each side is connected, since each component of a proper side contributes at least two edges. A single vertex would contribute four. Both sides would therefore have order at least 21 by Lemma~\ref{d4}. A cut vertex would give a component joined to it by at most two edges, also impossible.

If two vertices separate, deleting them leaves components of total deficit six if the pair is adjacent, eight otherwise. No singleton component is possible in a simple quartic graph. Each component now costs at least four by the two-edge cut result. The only possible split would be $4+4$, requiring at least $20+20$ vertices in addition to the two deleted ones. Thus the graph is 3-connected.

\runin{The rim}
Faces in a simple 3-connected plane graph are cycles and two distinct faces meet in at most a vertex or a common edge with its ends. Indeed two common vertices can be joined by arcs in the two open faces to form a Jordan curve through them. Other vertices on both sides give a separating pair. An empty side must contain their common edge, since the two faces have an intervening incident edge on either side at the common vertices and the graph is simple. Three common vertices would be pairwise consecutive on both cycles and force a triangle bounding both faces. Similarly an exterior chord separates the interiors of the two exterior arcs at its ends.

Let the exterior cycle, or \emph{rim}, have length $k$. By \eqref{euler} and the area caps, $k\ge9$. Each rim vertex has two \emph{spokes} into the \emph{core}, the induced graph remaining after deleting the rim. There are $2k$ spokes, so the core cannot be a singleton.

\begin{lemma}\label{core}
The core is connected and bridgeless. Each cut vertex belongs to precisely two blocks, with two incident edges in each. Its two visits on the outer walk both lie in gaps between the two spokes of a single rim vertex, possibly a different rim vertex for each visit.
\end{lemma}
\begin{proof}
Separate the two spoke ends at each rim vertex slightly in circular order. Distinct components of the core cannot have alternating ends, as paths between alternating ends would intersect. Each component attaches to at least three distinct rim vertices by 3-connectivity. Were there more than one component, all the ends of another would lie in one gap between successive ends of a first. Every component with an end strictly in that gap is confined to it by the same nonalternation argument. Deleting the rim vertices delimiting the gap separates the two components. This argument also allows another end at a delimiting vertex.

There are $k$ distinct faces $A$ on rim edges and $k$ faces $B$ between the two spokes at rim vertices. All $2k$ are different by proper intersection with the exterior face. Traverse the boundary of a thin neighbourhood of the connected core. Its outer walk is divided by the spokes into alternating paths, called gaps, of lengths $a\ge0$ on $A$ and $b\ge1$ on $B$. The corresponding face lengths are $a+3$ and $b+2$. Each gap is a simple path, possibly a single vertex, because its full face is simple. Two spokes of one rim vertex have distinct endpoints. This accounts for every occurrence of an edge on the walk, including both sides of a potential bridge.

\begin{figure}[ht]
\centering\includegraphics[width=.94\linewidth]{through39/art/gaps.pdf}
\caption{A piece of the rim and the corresponding outer walk of the core, drawn schematically. The spokes are in grey. A gap of length $a=0$ gives a triangle whose tip is circled. Labels below the walk give the number of core edges in each gap.}
\label{fig:gaps}
\end{figure}

A core bridge separates two parts with odd numbers of spokes by the degree sum. One spoke would give a two-edge cut in the full graph, so both numbers are at least three. The two intervals of spokes are consecutive on the outer walk. Indeed both parts have access to the rim and the bridge is traversed once in each direction. Odd length gives one break in an $A$ and one in a $B$. Exactly one rim vertex has split spokes. Delete that vertex. Each core part together with its wholly attached rim vertices is connected, with four lost edges, namely the bridge, one spoke to the deleted vertex and two rim edges. The two orders add to $n-1<40$, contradicting Lemma~\ref{d4}.

A cut vertex $x$ of the bridgeless core has at least two edges to each part. There are exactly two parts, two edges into each and no spoke at $x$. Each part needs spokes by 3-connectivity. Neither lies in a bounded region of the other because the spokes reach the rim. Thus the two parts occur in consecutive sectors about $x$ and $x$ occurs twice on the outer walk. The spoke counts on the parts are even, so the visits are in two $A$ gaps or two $B$ gaps. In the first case deleting $x$ and including the wholly attached rim vertices gives two connected pieces of deficit four, each losing two edges at $x$ and two on the rim. Their orders again sum to $n-1$. Only the $B$--$B$ case remains. With no bridges each sector belongs to a single block at $x$.
\end{proof}

The blocks are non-nested disks. Their incidence tree has an edge for each shared cut vertex. Multiple cuts on a single $B$ path are permitted. The core has
\begin{equation}
                    h_{\mathrm{core}}=n+1-2k
 \label{faces-core}
\end{equation}
bounded faces, by subtracting the $2k$ rim faces. It has an edge and is bridgeless, so $h_{\mathrm{core}}\ge1$ and $k\le\floor{n/2}$. No argument below applies a polygon inequality to the possibly repeated outer walk of the entire core.

\section{Bounding the rim}\label{boundary}
In this section an angle unit is $60^\circ$. A \emph{tip} is the core vertex of a triangular $A$. Its two spokes leave exactly two core edges, since a third spoke would force a bridge or an isolated core vertex. Different triangular $A$ faces have distinct tips. Both core edges of a tip lie on the outer walk. The faces at a tip are its $A$, the two adjacent $B$ faces and one bounded core face.

Let $p,q$ count respectively the $A$ faces of size at least five and size four. Let $b_*$ count the $B$ faces of size at least five. We call faces of size at least five \emph{large}. Write $\beta_i$ for the $B$ angle at rim vertex $i$. The two rim angles of an $A$ face sum to 2 for a triangle and 3 for a rhombus. For a large $A$ the sum exceeds $3/2$. Indeed, if the adjacent angles had sum at most $90^\circ$, the other two incident unit segments would meet on the same side of their common base by the sine rule. Simplicity precludes this. Subtract from the polygon angle sum $3(k-2)$ to obtain
\begin{equation}
       2\sum_i\beta_i \ \le\ 2k-12-2q+p .
       \label{angles-budget}
\end{equation}
The inequality is strict when $p>0$.

A tip is \emph{good} when both its $B$ faces are triangles or rhombi. Write $g$ for their number. At a good tip the two neighbouring $\beta$ angles sum to more than one. This is immediate if one is triangular. Otherwise the two angles at the tip are $3-\beta_i$ and $3-\beta_{i+1}$, and the core angle is positive after accounting for the $A$ triangle. Each $\beta$ is used at most twice, so
\[
 k-p-q-2b_*\le g<2\sum_i\beta_i\le 2k-12-2q+p.
\]
Strictness when $g=0$ follows from positivity. In particular $q\le k-13+2(p+b_*)$, whence $g\ge13-3p-4b_*$.

\begin{lemma}\label{tip}
A bounded core face of length $s\ge4$ has at most $s-2$ tips. A triangular leaf can have two tips.
\end{lemma}
\begin{proof}
If at least $s-1$ vertices are tips, take $s-1$ consecutive ones. A core edge between consecutive tips is on the core exterior and lies along a $B$ triangle. Each of the $s-3$ middle tips therefore sees three triangles, making the angle of the core face straight. For $s=4$ this contradicts nondegeneracy of the rhombus. For $s\ge5$ a straight stretch of $s-2$ edges cannot close with two unit edges. The run argument does not prohibit two tips on a triangle.
\end{proof}

\begin{claim}\label{k12}
A 3-connected quartic matchstick graph with connected bridgeless core has $k\ge12$, even if the core has cut vertices.
\end{claim}
\begin{proof}
For $k=9,10,11$ the area is respectively below $15,18,22$. By \eqref{euler}, $O=k+4+2J$, so $J\le3$ and all rhombi together cost less than $7-2J$. A large bounded core face contains at most $s-2\le4j(s)$ tips. Thus at least
\[
        13-3p-4b_*-4(J-p-b_*)=13+p-4J
\]
good tips meet only triangles and rhombi. Each charges two units by Lemma~\ref{star}. A core rhombus receives at most two charges by Lemma~\ref{tip}. A $B$ rhombus has at most two tip endpoints, and an $A$ rhombus cannot touch a tip. Thus the rhombi cost at least $13+p-4J\ge7-2J$, impossible.
\end{proof}

\subsection{The length-twelve exception}
\begin{claim}\label{oneblock}
For $n\le39$ and $k=12$ the core cannot be 2-connected.
\end{claim}
\begin{proof}
Assume otherwise. Now the core exterior is simple. Let $t$ be the number of triangular $B$ faces, $X$ the number of good tips flanked by two such triangles, and $d$ the sum of $j(s)$ over the large bounded core faces. Put $L=4-p-b_*$. Since the area is below 26, $J\le4$, $d\le L$ and the rhombus area is less than $2(L-d)+2$.

Two runs of tips in a bounded core face are separated by at least two nontips. A lone intervening vertex would have the two incident edges consecutive on the bounded face and also on the simple core exterior. Thus its core degree would be two. Its two spokes would be consecutive on the outer side, making it a tip as well. A run of $\ell\ge2$ tips has $\ell-2$ straight middle corners. Its $\ell-1$ edges must be strictly fewer than half the face length, since equality would force retracing.

On a large core face multiple runs give at most $s-4\le2j(s)$ tips. One run gives at most $\floor{(s+1)/2}$, at most $2j(s)$ for $s\ge7$. For $s=5,6$ it gives at most three, and three good tips force a middle one counted by $X$. Thus good tips on large core faces number at most both $3d$ and $2d+X$. On small core faces the two-charge argument bounds their number by $2(L-d)+1$, and by zero when $d=L$ since a single star then costs too much. Combining these bounds with $g\ge12-p-q-2b_*$ gives
\begin{equation}
 g\le3L,\quad g\le2L+1+X,\qquad q\ge2p+b_*,\quad q+X\ge3+p .
 \label{tip-counts}
\end{equation}

At least $g-2t+X$ good tips lie between two $B$ rhombi by counting incidences with triangular $B$ faces. These pairs are edges on the even cycle of twelve $B$ positions. One of the two alternating matchings takes at least half. Each selected pair contributes more than one angle unit. All $B$ faces cannot be triangular by \eqref{angles-budget}, since $p\le4$. Thus twice $t$ plus twice the selected matching size is an even integer strictly smaller than $12-2q+p$. With $\epsilon=1$ for even $p$ and $0$ otherwise,
\[
      2t\le11-\epsilon-2q+p,\qquad
      g+X\le11-\epsilon-2q+p .
\]
It follows that $q+X\le2p+2b_*-1-\epsilon$, hence $p+2b_*\ge4+\epsilon$ by \eqref{tip-counts}.

Finally the simple core exterior contains at least $q+2p$ edges in $A$ gaps and $24-t+b_*$ in $B$ gaps. It has at most $n-12\le27$ vertices. Thus $t\ge q+2p+b_*-3$. Substitution yields
\[
        11p+6b_*\le 4q+3p+2b_*\le17-\epsilon .
\]
For $p=0$ this gives $b_*\le2$, for $p=1$ it gives $b_*\le1$, and $p\ge2$ is impossible. Each possibility contradicts $p+2b_*\ge4+\epsilon$.
\end{proof}
Consequently we retain every $12\le k\le\floor{n/2}$, requiring at least two core blocks at $k=12$. In particular, no length-twelve core with a cut is dropped by this argument.

\section{Generating disks with a fixed boundary}\label{disks}

The basic object in \file{disk.hpp} is a disk with a distinguished cyclic list of boundary positions. Its input consists of a word of boundary degrees in $\{2,3,4\}$, the number $i$ of interior vertices, and the number $z$ of those of degree three. Other interior degrees are four. Only the auxiliary calculation allows $z>0$. The output gives the bounded face cycles. Boundary positions are fixed and interior labels arbitrary.

\begin{lemma}[Boundary path recursion]\label{recursion}
Before geometric tests, the following recursion covers every simple disk with the specified degrees. The tests described below retain every disk arising from a candidate in the respective calculation.
\end{lemma}
\begin{proof}
If every boundary degree is two, only a cycle with empty interior is possible. Exactly one higher entry would separate the interior at that vertex, or require a forbidden loop. Otherwise select a longest path $P$ of rim edges between successive higher entries with all internal positions of degree two. If there are no twos, use a single edge. Its internal side is on a single bounded face. Delete the edges and internal vertices of $P$. Lower the two endpoint degrees by one each. The complementary boundary path $Q$ connects the endpoints $x,y$ and keeps the remainder connected.

Every cut vertex of the remainder separates $x$ from $y$, with exactly two sides. Otherwise a part not containing either end would stay separated on restoring $P$. For the same reason neither endpoint is a cut vertex. The blocks form a chain of bridges and disks. Each block receives a nonempty successive interval of $Q$. Its other side is on the complementary path along the deleted face. Indeed both paths are simple in the original disk and follow the exterior after the deletion. In each nonbridge block they must use complementary arcs of its simple exterior. A repeated internal vertex on the new exterior separates two blocks. A bridge is traversed by both paths.

\begin{figure}[ht]
\centering\includegraphics[width=.89\linewidth]{through39/art/peel.pdf}
\caption{Removing $P$ exposes the opposite path of the shaded face. The two portions of $Q$ on the lower arcs are connected by the central bridge. Both visits to the bridge are needed when the face is restored. This schematic describes the recursion before metric tests.}
\label{fig:peel}
\end{figure}

The procedure \file{chain} chooses successive right endpoints of intervals and all divisions of the remaining degree at each joint. A residual left degree of one forces a bridge along the next edge of $Q$. Otherwise a disk uses at least two degrees at each end, with at least one reserved at a nonterminal right end. If the interval has $u$ edges, write $b'$ for the number of internal vertices of the block's opposite arc. Then $b'\ge0$, and $b'\ge1$ for $u=1$. Those vertices were interior to the original disk and retain their degrees.

Try every ordered list of threes and fours on that arc consistent with the available $i,z$. Divide the remaining two counts in all ways between this disk and the later blocks. Recurse with the resulting boundary degrees, using fresh labels except at consecutive joints. Each subdisk has fewer edges than its parent. At the last endpoint all counts and remaining degrees must be exhausted. Restoring $P$ adds the face determined by the concatenated opposite arcs and $P$. Reject a face of length below three and, for $|P|=1$, any already present edge $xy$. In particular one block spanning all of $Q$ with $b'=0$ then fails. This proves coverage by induction.

The recursion may rotate or reverse the input, provided the inverse labelling is applied on return. All fillings for the fixed boundary positions are retained, including different placements under a stabilizer of the degree word. Memoization uses the whole normalized word and both interior counts, with a fixed budget per cache.
\end{proof}

\runin{Tests inherited by subdisks}
Require even deficit, a positive face count and $p+4-D\le\min(f,A(p))$, by \eqref{euler} and \eqref{area:cap}. The disk routine also uses $2O+u\le\floor{25p^2/68}$ for the eligible degree-four stars, by Lemma~\ref{star} and the circle bound. Use the area cap and star charges of Section~\ref{area}. A triangle as rim cannot enclose an incident unit edge at an interior vertex, since only corner pairs attain its diameter. Every bounded face of a subdisk persists in the parent. A vertex interior to a subdisk retains its entire star, since attaching further blocks uses boundary vertices alone. This permits both a cap from the subdisk's own perimeter and an upper bound on its contribution to a parent's face and area costs.

If the available cost is $B$, no bounded face can be longer than $4+2B$. In a partial chain count the edges of $P$, the opposite path already used, the proposed $b'+1$ new edges and at least one more if a subsequent block is necessary. This gives the implemented lower bound on the new face length. In the small-piece calculation proper subdisks with $D\le4$ are forbidden by minimality. In the quartic calculation the corresponding recursive filter is restricted to at most 16 vertices, covered by Lemma~\ref{d4}. The angle tests of Section~\ref{angles} can also be applied to a subdisk with its own exterior.

\runin{Check of the recursion}
A second small-order enumeration in \file{rot8.cpp} tries simple edge sets and cyclic orders through eight vertices, with the named rim fixed and its edges consecutive in the specified direction. Following directed edges checks the face walks. Simple faces and Euler characteristic two give sphere maps with the designated exterior. A rotation-preserving automorphism fixing a directed edge fixes all darts of a connected map, so a map with $i$ interior vertices gives $i!$ interior labellings. With geometric filters disabled, comparison of the actual lists after minimizing over those labels gave $796{,}923{,}413$ rotation trials, $184{,}067$ successful labelled records and $7{,}293$ maps in both enumerations. This is a check at small sizes. Lemma~\ref{recursion} supplies the general coverage argument.

\section{The block tree and its assembly}\label{blocks}
For a fixed rim length $K=k$ put $H=N+1-2K$. This caps the total number of bounded core faces. For a core block with $v$ vertices and $h$ bounded faces put
\[
             t=v+1-h=D(\text{block})/2.
\]
Internal degrees are four. A degree-three boundary vertex carries one spoke. A degree-two boundary vertex is either a tip or a shared vertex. In the former case its two spokes are consecutive in the exterior sector, so it gives a zero-length $A$ gap. At a shared vertex split the two $B$ passages of Lemma~\ref{core}. Insert in each block a \emph{temporary} zero $A$ position with two formal spoke ends. This records order only. No equilateral triangle is prescribed at the cut.

\subsection{Ordered words}
The resulting cyclic word has $t$ pairs $(a_j,b_j)$, with $a_j\ge0$ and $b_j\ge1$. A genuine $A$ gap is unchanged. Every segment of a $B$ gap between spokes or cut positions has positive length. The boundary degree word is the concatenation of
\begin{equation}
 \left\{\begin{array}{ll}
    2 & a_j=0,\\
    3\,4^{a_j-1}\,3 & a_j>0
 \end{array}\right\}\quad\text{followed by }4^{b_j-1}
 \label{word}
\end{equation}
for each pair, where superscripts indicate repetitions. Conversely, gluing two temporary positions identifies one vertex and deletes both formal pairs of spokes. Concatenate the incident $B$ paths in the cyclic order on either side. This operation also handles several cuts in one $B$ path. The word accounts for exactly $2t$ missing incidences. If $i$ vertices are strictly interior to the block,
\begin{equation}
     i+\sum_{j=1}^t(a_j+b_j-1)=h-1.
     \label{fuel}
\end{equation}
Indeed the boundary has length $t+\sum(a_j+b_j-1)$ and $v=t+h-1$.

A block with $t\le2$ would have $v\le H+1\le17$ and $D\le4$, impossible. Assign positive weight $t-2$ to each block. Each graft reduces the sum of the two $t$ values by two, so the tree has total weight $K-2$ and total face count $h_{\mathrm{core}}\le H$. Thus
\[
  3\le t\le K,\qquad 1\le h\le H-\mathbf1_{\{t<K\}} .
\]
For $t<K$ at least one $a_j$ must vanish. At $K=12$ we also require $t<K$.

For each $(t,h)$ generate all words satisfying \eqref{fuel} by spending $a_j+b_j-1$ nonnegative units at each successive site and leaving $i$ unused. Take the lexicographically least representative under site rotations and reversal about an $A$ position. This allows the first $a$ to be minimal and, at equal $a$, the first $b$ to be no larger than any corresponding later $b$. Test all remaining dihedral competitors at completion. Use Section~\ref{disks} with \eqref{word} and $z=0$.

\subsection{Rooting and joining}
A weighted tree has a vertex for which every branch off it weighs at most half the total. Move into a component heavier than half as long as one exists. The step cannot reverse, so it terminates. Use such a block as the central block. Ties may cause repeated records.

A \emph{planted branch} is the tree on one side of a cut with one distinguished zero site reserved at the root. Prepare all planted branches by increasing total weight up to $\floor{(K-2)/2}$. For every possible top block, take every zero site as root in both traversal directions. Graft children of already constructed smaller weights onto subsets of other zero sites. Visiting sites in decreasing index order leaves indices of unprocessed sites unchanged. Reserve at least one face for the opposite side. For each possible central block use the same process without a reserved site and require the whole weight $K-2$. The one-block case needs no grafts.

This construction contains every admissible block tree by induction from its leaves toward a center. In a noncentral block the root and orientation choices undo any dihedral reduction. At the center one global reversal or rotation merely relabels the entire drawing. The relative choices of attached branches are still made separately. One must not identify drawings by reflecting an arbitrary subset of attached blocks.

\runin{The open disk test}
A planted branch represents a genuine disk on its side of the cut. Its real $A$ gaps give a chain of consecutive distinct rim edges with the intervening $B$ faces. Close the chain by the two end spokes and the exposed $B$ paths to the cut. These paths meet only at the root. In the root block they go toward different neighbouring positions since $t\ge3$. If either position leads into a child, the continuation is on the corresponding end arm of a disjoint subtree. The arms cannot rejoin. Together with the block interiors the enclosed faces give the required disk, with all incidence data at interior vertices unchanged. Use the resulting perimeter and allow a free exterior angle at every boundary vertex. Applying the same tests after closure of the full graph is therefore safe as well.

\runin{Identifying repetitions}
The branch key records all ordered paths and all core faces after a consistent relabelling. Exact equality implies a relabelling preserving the attachments. For complete maps, start at a directed rim edge, assign the rim labels successively and visit faces across edges, numbering each new vertex on first encounter. Record all face lengths and labels. Minimize over all directed starts. Equal codes recover the same faces with the same exterior, up to relabelling and global reflection. The implementations in \file{dedupe.hpp}, \file{canonical.hpp} and \file{unique.py} compare full strings. Incomplete removal of repeats can only add work. The graph's abstract isomorphism type alone is insufficient.

\section{Safe pruning of partial trees}\label{pruning}

\subsection{Two bounds for a ring}
Give an $A$ path of length $0,1,\ge2$ a score of $0,-2,1$ respectively. Give a $B$ path two points if $b\ge2$ and zero otherwise. Let $y$ be the number of these longer $B$ paths. Select any matching of consecutive $B$ rhombi separated by a triangular $A$, and let $M$ be its size. Use $p,q$ as in Section~\ref{boundary}.

\begin{lemma}\label{score}
Every realizable complete ring satisfies
\[
                      p-2q+2y-2M>12.
\]
\end{lemma}
\begin{proof}
The $K-y$ triangular $B$ faces each contribute one angle unit. Each matched pair contributes strictly more than one at the rim by the good-tip inequality. All unused angles are positive. Thus $\sum\beta_i\ge K-y+M$, strictly if $y>0$. Compare with \eqref{angles-budget}, which is strict if $p>0$. The case $p=y=0$ violates that inequality directly.
\end{proof}

The costs in $J$ of the two kinds of rim face are $\floor{a/2}$ and $\floor{(b-1)/2}$. The latter is superadditive for positive lengths. The complete cost cap from \eqref{jcap} is
\[
                      C=\floor{(A(K)-K-4)/2}.
\]
For $K=12,13$ the word generator uses $A=25,30$. Elsewhere it may use the weaker circle bound. The assembly uses the table of Section~\ref{area}.

\begin{lemma}\label{budget}
Fix a block and a lower bound $c_0$ on all cost outside its bounded core faces. At most $4(C-c_0)$ good tips belong to this block.
\end{lemma}
\begin{proof}
If the block has actual core cost $d$, its large faces contain at most $4d$ tips by Lemma~\ref{tip}. By \eqref{euler} the area available to all rhombi is strictly less than $2(C-c_0-d)+2$. Put $r=C-c_0-d\ge0$. If $r=0$ even a single good tip incident with a small core face is impossible. Otherwise the two-charge argument of Proposition~\ref{k12} allows at most $2r+1\le4r$ such tips. Adding proves the bound.
\end{proof}
The same argument works with all core faces grouped together. When using lower estimates for $B$ lengths, a provisional good tip may cease to be good. Each path increasing from at most two to at least three costs at least one more and loses at most two tips. Thus the test that the provisional count plus four times the estimated outside cost is at most $4C$ remains necessary. Use only cost terms disjoint from one another, leaving the extra cost of these paths uncounted until the increase.

\subsection{How much can a completion gain?}
Take a proposed block of type $(t,h)$. The weight still required is $W=K-t$, the remaining face allowance is $F=H-h$, and there are at most $c=\min(W,F)$ further blocks. In a planted branch the internal score and cost omit the two exposed $B$ ends. Internal cost includes all bounded core faces. Deduct two per matched pair only for pairs entirely internal to the branch. In particular such pairs survive attachment.

Suppose $m$ branches at the proposed block contain $c'\le c$ blocks. Their total internal score is at most
\begin{equation}
               2(F-c')+4(c'-m)\ \le\ 2(F+c-2m).
 \label{gain}
\end{equation}
Indeed, by \eqref{fuel} a block contributes at most twice its face count minus two before matching. Each of the $c'-m$ internal joins can raise the score by at most four, two for each merged $B$ path. Now attach the branches. Each of the $2m$ affected ends can add two for a previously short path, or erase a deduction of two for a previously matched rhombus. It cannot do both. A matching across a removed zero site also uses these ends. Thus a partial score, even after any matching, can rise by at most $2(F+c)$. This includes joins among blocks away from the proposed block. If $W=0$ the gain is zero.

\runin{Prefixes and possible cuts}
In \file{generate.cpp} a prefix with $l$ sites and $R$ unspent units from \eqref{fuel} can gain at most
\[
              2\min(l,R)+\min(l,\floor{R/2})
\]
within its own word. Ignore any further negative terms. At a complete word a greedy matching from any starting site is valid. At most $c$ zero positions can be removed as cuts. If the provisional good count is $g_0$ and the ring cost is $r_0$, Lemma~\ref{budget} therefore requires $g_0-c+4r_0\le4C$.

For a block requiring attachments, consider every nonempty subset of zero sites as the cut set. If it has size $m$, require $m\le c$. Each selected site extends both adjoining $B$ paths by at least one. Add both contributions on a path touched twice. Give every touched path its maximum score of two. Match only among untouched paths across unselected tips. Add the internal gain bound \eqref{gain} for the branches. A score at most twelve is insufficient. Count provisional good tips only at unselected sites using the updated lower lengths.

Compute the corresponding lower ring cost and add the minimum known internal cost of the branches. Apply Lemma~\ref{budget} with this sum. The least payment over eligible subsets bounds how much must be reserved outside the block. For finding this minimum, any subset already costing at least the best value found may be skipped. If no subset works, discard the block. Use the remaining allowance for the disk recursion, including one unit for every disjoint interior star from Lemma~\ref{star}, since such a star requires two area units.

\subsection{Small branches}
A branch with one bounded core face is a polygon of degree-two vertices. Its $t-1$ real tips force a straight stretch of $t-2$ unit edges if $t\ge4$, leaving just two edges for closure. Hence the polygon is a triangle. Each of its two tips already has three incident triangles, including the internal $B$ triangle. Each final exposed $B$ length must be at least three.

There is no branch with exactly two core faces. For a single block, \eqref{fuel} gives one interior vertex with all boundary degrees two, a single boundary four among twos, or two adjacent threes among twos. The first two violate connectivity or 2-connectivity. The last would duplicate a boundary edge. With two polygon blocks, the leaf is a triangle by the preceding argument. In the parent polygon at least one neighbour of the attachment is a real tip, since the only other reserved position is the root. The corresponding $B$ has length two, impossible.

Consequently, if $m<W$ then $F\ge m+2$. At most $\floor{(F-m)/2}$ attachments can require more than one face. A length-one $B$ path extended at only one end needs such an attachment. Count the distinct sites thus required, even when both paths at a site impose this requirement.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}cccll@{}}\toprule
Weight & Faces $h$ & Internal gain at most & Cost $\ge1$ & Both ends $\ge2$\\\midrule
1 & 1 & 0 & --- & ---\\
2 & 5--8 & 2 for $h\le7$, else 4 & all & all\\
3 & 3--8 & 2, 4, 6 at $h\le5$, $6$--$7$, $8$ & $h\le7$ & $h\le5$\\
4 & 4--8 & 2, 4, 6 at $h=4$, $5$--$6$, $7$--$8$ & $h\le6$ & $h=4$\\
5 & 4--8 & 8 & $h=4$ & ---\\\bottomrule
\end{tabular}
\caption{Necessary bounds for planted branches of weight at most five and at most eight bounded core faces. The last two columns specify when the improved bounds apply. The defaults are zero internal cost and end lengths at least one.}
\label{tab:branch}
\end{table}

\runin{Finite refinement}
The small calculation \file{branch5.cpp} checks Table~\ref{tab:branch} directly. For $t=3,\ldots,7$ it generates every rooted word with first $a=0$, using one to eight faces. It fills each disk, then tries all grafts onto other zero positions, in descending order. Smaller children are already available by induction on weight. Each result is tested as an open disk under Section~\ref{blocks}, using the angle conditions below and, at weights four and five, the area test. There is no use of the table in generating its entries. The numbers of filled initial blocks by weight are $48$, $890$, $5{,}918$, $26{,}007$ and $89{,}349$. Assertions check all surviving trees against the stated bounds.

For $F\le8$ use the table when $W\le5$ at $K=12$, and when $W\le3$ otherwise. Try all $m$-tuples of total weight $W$ and at most $F$ faces. Take the maximum total gain, maximum count of branches with more than one face, minimum total internal cost and minimum end length separately. Within this range the table gives gain at most $4W$ including four per attachment. Allowing an extra two in one case only weakens this bound.

\subsection{Checks during assembly}
At a partial tree use the same completion estimate with the actual remaining weight and face allowance for the whole tree. In \file{join.cpp} a planted tree reserves one face for the other side. At its completion, the entire other side is one branch, so \eqref{gain} plus four bounds the additional score by $2(F+c)$. Each even exposed length incurs at least one additional cost on extension, since $\floor{b/2}>\floor{(b-1)/2}$ for even $b$. The two exposed paths are distinct.

If $s$ sites are available, at most $s\floor{(K-2)/2}$ weight can still be added to this component. For a specified child, add to the current raw score two for each adjacent path of length one, the child's internal gain, and the completion bound for the remainder. Internal matches in a finished child cannot be disturbed. Replacing that child's gain by the maximum over all children of its weight, face count and affordable cost also gives an upper bound. The child's cost including its exposed paths may be added to the parent's by superadditivity.

At closure check cost and Lemma~\ref{score}. For a closed or open disk of perimeter $s$ put $U=A(s)-O$. With $d$ disjoint eligible stars and $u$ eligible stars in all, require $U\ge0$, $2d\le U$ and $u\le2U+1$, by the strict area bound $\area<A(s)+1$. This last rounding allows half units. All checks relax necessary inequalities or exhibit an explicit violation.

\section{Necessary angle conditions}\label{angles}
Measure angles in degrees. Each is strictly between 0 and 360. At a vertex their sum is 360. An $s$-gon has sum $180(s-2)$ on its bounded side and $180(s+2)$ on its unbounded side. Triangles have angles 60. In a rhombus, adjacent angles sum to 180 and opposite angles agree. For a subdisk the exterior angles are the unused angles at its boundary vertices. All these rules include straight corners when possible.

\begin{lemma}\label{adjacent}
Adjacent angles $\alpha,\beta$ in a simple face of length at least four satisfy
\[
            \alpha+\beta+\max(\alpha,\beta)>180.
\]
This holds for exterior angles as well.
\end{lemma}
\begin{proof}
Otherwise both adjacent rays are on the same side of their common edge and meet to form a triangle. Its third angle is at least each base angle. The side opposite it is the unit base, so both other sides have length at most one. The two adjoining edges then meet in a point forbidden by simplicity. A bounded triangle is excepted because the third vertex may be common. The exterior angles of a triangle are already 300.
\end{proof}
In particular $\alpha+\beta>90$. If $\beta\le B<90$, then
\[
             \alpha>\min\{(180-B)/2,\ 180-2B\}
\]
by considering which angle is larger. Downward rounding of the right side is safe.

\subsection{Propagation and straight runs}
In \file{angle.hpp} an integral endpoint $x$ has code $2x$ when closed, $2x+1$ as a strict lower bound and $2x-1$ as a strict upper bound. For example lower and upper codes both 57 describe the entire interval $(28,29)$. No discretization of the unknown angles is made. Given a prescribed sum, subtract upper bounds on the other terms to get a lower bound and conversely. The endpoint is strict if any subtracted endpoint is strict. Reject an empty interval or a sum outside its allowable range, including equality at an open endpoint. Tightening integer bounds terminates.

A run of $\ell$ forced straight corners is a straight stretch of $\ell+1$ edges. Necessarily $2(\ell+1)<s$, since equality forces retracing. Fewer than three remaining corners cannot enclose area. For a bounded face suppress the forced straight corners, retaining the length of each new side. An equilateral triangle has angles 60. For a triangle of sides $2,2,1$ the apex cosine is $7/8$ and the base cosines are $1/4$. The corresponding angles lie in $(28,29)$ and $(75,76)$. The endpoint comparisons in \file{constants.py} use rational Taylor bounds.

\runin{A pentagon with a straight corner}
Suppose the new side lengths are $2,1,1,1$. Place the long side at $A=(0,0)$, $B=(2,0)$. The two neighbours on the other path have horizontal coordinates in $[0,1]$ and $[1,2]$, using their unit distances to the ends and distances at most two to the opposite ends. Neither can be on the line $AB$, since it would overlap the long edge or be too far from the far endpoint. They lie on the same side of that line by simplicity.

The diagonals thus have lengths strictly greater than one and at most two. By the cosine rule the angles $\alpha,\beta$ at $A,B$ lie in $(0,\arccos(1/4)]$, and each other angle is in $(60,300)$, allowing a reflex angle. Put $s=(\alpha+\beta)/2$, $d=(\alpha-\beta)/2$. The length of the edge opposite $AB$ gives
\[
                     3+4\cos^2 s-8\cos s\cos d=0.
\]
Since $0<\cos s<\cos d\le1$, comparison with $\cos d=\cos s$ and $\cos d=1$ gives $30<s\le60$. Hence $60<\alpha+\beta<121$ is safe. In particular a sum of 120 is retained. These tests remain valid if another corner is straight but has not yet been recognized.

\subsection{Integer elimination and the linear certificates}
The final linear pass in \file{fourier.py} takes one variable per rhombus and one per longer-face angle. Use the face sums and all interior vertex sums. At each boundary vertex use 360 minus the incident bounded angles as the exterior angle. Require positivity and the adjacent sum bound on longer faces and on the exterior. Use the reduced shapes just proved when the suppressed corners are forced by three incident triangles at an interior vertex.

Write each row as an affine integer form required to vanish or be strictly positive. A positive common divisor may be removed. To cancel a column using an equality, add a signed multiple of the equality to a positive multiple of the other row. For inequalities pair each positive coefficient with each negative one, using positive multipliers to cancel. With a one-sided column the rows containing it can be dropped. For identical left sides keep the smallest additive constant. A nonzero constant equality or a required positive form reduced to a nonpositive constant is a contradiction. More than $12{,}000$ proposed pairs at a step forwards the record to the next test.

There is a shorter check of these eliminations. For every map removed here, the corresponding \file{.dual} line gives its index, a digest of its input and sparse integer row multipliers in the indexing of \file{angles/AngleAudit.py}. The checker regenerates those rows from the faces. Every variable coefficient must cancel. All used inequality multipliers must be positive. If any are used the resulting constant must be nonpositive, and otherwise it must be nonzero. A multiset comparison accounts for every line transferred unchanged to \file{.next}. The checker does not need the elimination order.

\section{Exact vector obstructions}\label{vectors}
Let $\dd=\ii\sqrt3$, $\omega=(1+\dd)/2$ and $\K=\Q(\dd)$. Reflect the entire drawing if needed to orient the rim $0,1,\ldots,p-1$ counterclockwise about the bounded part. Orient all bounded faces counterclockwise by crossing common edges in opposite directions. Write $P_v$ for a complex position and fix $P_0=0$. The necessary face equations are
\begin{align*}
 T(a,b,c)&=(\omega-1)P_a-\omega P_b+P_c=0,\\
 Q(a,b,c,d)&=P_a-P_b+P_c-P_d=0 .
\end{align*}
The first follows by a positive rotation through $60^\circ$ in an equilateral triangle. The second is the parallelogram law. Both hold in the specified cyclic order.

Gaussian elimination over $\K$ gives a linear expression for every position in $r$ complex parameters. Actual edge differences span the space of linear forms in these parameters. Otherwise a nonzero assignment would make every edge zero, hence every position zero by connectedness and the fixed translation. Choose $r$ independent edge differences as the new parameters $z_0,\ldots,z_{r-1}$. Each has modulus one. Identical position rows already violate distinctness, and a zero edge row violates the length condition.

\subsection{Length bounds, including equality}
Suppose an edge has displacement $\sum_j a_j z_j$. The lengths $1,|a_0|,\ldots,|a_{r-1}|$ obey the polygon inequalities. With
\[
          u_j=10^{-8}\left\lceil 10^8\sqrt{a_j\overline{a_j}}\right\rceil
\]
computed by integer square roots and an exact equality comparison, reject if $\sum_j u_j<1$ or if $a_i\overline{a_i}>(1+\sum_{j\ne i}u_j)^2$. If the latter comparison gives equality, feasibility forces each of the other bounds to be exact. The largest length is then exact too. Each nonzero summand other than the largest points opposite to it. Write $z_i=(\overline{a_i}/u_i)z$ and $z_j=-(\overline{a_j}/u_j)z$ for the other nonzero terms. Substitution giving two identical position rows proves a collision. Parameters absent from this edge stay free.

\runin{An explicit obstruction at order 36}
In the unique order-36 record reaching this stage, let $D_j=P_j-P_{j+1}$. Summing the indicated face equations gives
\begin{equation}
        D_{20}+3\omega D_{21}+\omega D_{22}+\omega D_{23}=0 .
        \label{36id}
\end{equation}
Here are the summands grouped by multiplier. Each entry denotes $T$ or $Q$ according to its length, with the displayed orientation.
\begin{center}\small
\begin{tabular}{@{}rl@{}}\toprule
Multiplier & Face cycles\\\midrule
$\omega-1$ & $(0,1,14),\ (1,2,15),\ (2,3,16),\ (25,17,21)$\\
$1$ & $(1,15,14),\ (2,16,15),\ (4,5,19)$\\
$-1$ & $(3,18,17,16),\ (4,19,18)$\\
$-1-\omega$ & $(5,20,19)$\\
$2$ & $(5,6,20)$\\
$2\omega$ & $(6,22,21,20)$\\
$\omega$ & $(0,14,25,24)$\\\bottomrule
\end{tabular}
\end{center}
Expand using $\omega^2=\omega-1$. All four differences in \eqref{36id} are edges. Equality with the sum of the three unit lengths forces $D_{22}=-D_{21}$, hence $P_{23}=P_{21}$. The small checker \file{check36.py} verifies the orientations, coefficient sum and edges directly on the stored map.

\subsection{Polynomial signs on products of circles}
For each edge require $|P_a-P_b|^2-1=0$. For each nontriangular bounded face with cyclic vertices $v_j$ require
\[
       \frac{1}{\sqrt3}\Ima\left(\sum_j\overline{P_{v_j}}P_{v_{j+1}}\right)>0 .
\]
This is its signed doubled area divided by $\sqrt3$. It is positive for a simple counterclockwise boundary, including a nonconvex one. Replacing $|z_i|^2$ by 1 and using $\Ima(w)/\sqrt3=\Rea(-\dd w/3)$ puts each row in the form
\[
             c+\sum_{i>j}\Rea(c_{ij} z_i\overline{z_j}),
              \qquad c\in\Q,\quad c_{ij}\in\K .
\]
Clear denominators and divide out common factors by positive scalings. Any subset of rows depending on a smaller set of directions is necessary by itself. The same is true after a change to another basis of actual edge differences.

Fix the first active direction at one by a common rotation. For each remaining direction use the three parametrizations
\begin{equation}
          z=\rho\,\frac{1-3u^2+2\dd u}{1+3u^2},
          \qquad -1/3\le u\le1/3,\qquad
          \rho\in\{1,\omega^2,-\omega\}.
 \label{arcs}
\end{equation}
The central arc has angle $2\arctan(\sqrt3 u)$ between $-60^\circ$ and $60^\circ$. The three closed arcs cover the circle. Multiply by the common positive product of the denominators. Each variable has degree at most two because diagonal terms have already been removed.

In the quadratic Bernstein basis $(1-t)^2,2t(1-t),t^2$ with $t=(3u+1)/2$, the denominator and unrotated numerator have coefficient triples, scaled by $3/2$,
\[
                  (2,1,2),\qquad(1-\dd,2,1+\dd).
\]
Use the appropriate rotated numerator, conjugate numerator or denominator in each factor. For a tensor entry $x+y\dd$ the real part after multiplication by $a+b\dd$ is $ax-3by$. These operations give integer coefficients after the row scaling.

The tensor basis is nonnegative and sums to one on the box. An equation with all coefficients strictly positive or all strictly negative is impossible. A strict positivity row with maximum at most zero is impossible. In either case discard the box. A row already strictly positive throughout may be omitted on descendants. Otherwise bisect successive coordinates cyclically. The two coefficient triples for each line $(a,b,c)$, scaled by four, are
\[
         (4a,\,2(a+b),\,a+2b+c),\qquad
         (a+2b+c,\,2(b+c),\,4c).
\]
They follow by substituting $t/2$ and $(1+t)/2$. Only exclusion of every box in every sector proves a contradiction. Faces of boxes are included throughout.

\runin{Finite arithmetic}
The Python version uses arbitrary integers. The accelerated version in \file{tensor.cpp} accepts at most seven directions including the fixed one, at most 100 rows and depth at most 40. Each integer row has absolute coefficient sum at most $10^9$. The denominator factor is at most $2^6=64$. Rotated numerator entries have modulus at most two. A product of two has each field component bounded by four in absolute value. Thus $64\cdot12\cdot10^9$ bounds the initialization, within signed 64-bit arithmetic. Each subdivision increases the bound by at most a factor of four. Thus all entries remain below $64\cdot12\cdot10^9\cdot4^{40}<2^{127}$ in absolute value. Signed 128-bit integers suffice.

\subsection{Laurent identities and stopping rules}
On the unit circle $\overline{z_j}=z_j^{-1}$. The length equations are Laurent polynomials over $\K$. Form their linear span and, in a second round, include their multiples by $z_i/z_j$ for every ordered pair. Reduce the constant one, all position differences divided by $z_0$ and nonzero scalar multiples of the signed face areas against these rows. Membership of any target in the span forces its vanishing on every solution. This contradicts consistency, distinct positions or positive area, respectively.

The routine \file{exact.py} tries the elementary length and coincidence tests first. Local sign tests try row supports of at most four directions, with at most 600 boxes and depth 24 per trial. A full test through six directions allows $40{,}000$ boxes. Further local tests use alternative edge bases. The last full test through seven directions allows $300{,}000$ boxes. Full tests use depth 40. The two Laurent rounds are attempted through four directions. Exceeding a limit, finding no identity or failing to resolve a box gives no exclusion. Every unresolved record must be carried forward and accounted for.

\runin{Checking an exact decision}
Each log entry specifies a family and a line in its terminal stream. For a sign test the entry also gives the change of basis and, in a local test, the parameter indices. Form the necessary rows from the bounded face list. Select only rows whose nonconstant terms use the indicated directions. For each choice in \eqref{arcs}, construct the initial tensor and apply the sign tests to the two children whenever a split is needed. The reported box count and maximum depth describe the traversal. The actual certificate is the finite successful traversal with the indicated rows. A change in traversal order may alter these two statistics.

\runin{Index bounds}
In the calculation through order 39, a tested disk, including a closed graph or one side of a cut with its exposed boundary, uses at most 39 vertices. Its maximum degree is at most four. It has at most 40 bounded faces and at most 156 corners counting the exterior. The corresponding limits for the known 52-vertex control are 53 and 208. Thus the 64-bit incident-rhombus masks, the arrays for 80 vertices and 360 angles and the single-byte vertex labels suffice. The generation masks for subsets of a block's sites use at most 19 bits. Branch keys separate labels from path and face delimiters, which are all at least 100. These bounds concern the specified computations only.

\clearpage
\section{Exclusion through order 39}\label{ledger}
The enumeration is of plane maps with a distinguished exterior. A \emph{block record} is a retained filling of a word. A \emph{test} is an assembled record passing size, score and cost checks and reaching the star test. The next columns count passes of the stars and of angle propagation, including repetitions. The distinct count removes repetitions of marked maps. The linear count includes all maps forwarded after linear elimination, including any stopped by its work limit.

\begin{table}[ht]
\centering\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrrrrrr@{}}\toprule
$k$ & $H$ & Block records & Tests & Stars & Angles & Distinct & Linear\\\midrule
12 &16&1,152,532&4,794,355&0&0&0&0\\
13 &14&29,730,411&73,811,124&41,256&3,846&2,650&11\\
14 &12&2,770,010&24,612,814&1,038,905&130,479&40,859&1,696\\
15 &10&63,918&1,072,264&56,149&6,535&2,102&149\\
16 &8&981&37,395&610&35&19&0\\
17 &6&11&1,139&0&0&0&0\\
18 &4&0&0&0&0&0&0\\
19 &2&0&0&0&0&0&0\\\midrule
\multicolumn{2}{@{}l}{Total}&33,717,863&104,329,091&1,136,920&140,895&45,630&1,856\\\bottomrule
\end{tabular}
\caption{Pooled generation at $N=39$. Each ceiling is $H=N+1-2k$. At $k=12$ only cores with a cut are generated, by Proposition~\ref{oneblock}. These totals include order 39.}
\label{tab:runs}
\end{table}

\runin{The large split at perimeter 13}
The multiblock part uses $7{,}834{,}187$ records and $51{,}914{,}900$ tests. For a single block with $h\le13$ there are $3{,}511{,}113$ records and as many tests. For $h=14$ the retained words, numbered from one before disk filling, are split as follows.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}\toprule
First word & Last word & Tests & Stars & Angles\\\midrule
1 & 430,000 & 1,784,467 & 5,109 & 5\\
430,001 & 1,050,000 & 4,960,681 & 6,726 & 621\\
1,050,001 & 1,658,269 & 11,639,963 & 1,152 & 44\\\bottomrule
\end{tabular}
\end{center}
The split covers every ordinal, including words with empty output. The direct mode calls the same final test on the single block. Every other perimeter from 14 through 19 allows all block sizes in Section~\ref{blocks}.

\subsection{Restricting to exact orders}
The true order is the number of distinct labels in the face cycles, also the number of bounded faces minus one for a quartic graph. The labels are consecutive starting at zero. Isomorphic marked maps have the same order. Thus one can restrict the larger calculation to smaller orders after deduplication. A larger allowance for a completion can only admit extra possibilities when used as an upper bound. In particular \eqref{faces-core} and the covered ranges include every smaller order. There is no need to identify differently pruned intermediate lists between computations.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrrrrrrr@{}}\toprule
Order & Distinct & Linear & Length & Equal & Local & Full & Laurent & Left\\\midrule
$\le34$ &0&0&0&0&0&0&0&0\\
35 &8&0&0&0&0&0&0&0\\
36 &74&1&1&0&0&0&0&0\\
37 &730&20&2&0&16&2&0&0\\
38 &5,709&215&32&0&127&56&0&0\\\midrule
Through 38 &6,521&236&35&0&143&58&0&0\\
39 &39,109&1,620&165&1&954&500&0&0\\
Through 39 &45,630&1,856&200&1&1,097&558&0&0\\\midrule
Small pieces &2,406&166&33&3&3&123&4&0\\\bottomrule
\end{tabular}
\caption{The accelerated exact decisions. Length includes collisions forced by equality. Equal denotes identical position rows before imposing those extra constraints. Local and full refer to the two types of Bernstein covers. The last row is separate from the quartic orders. Appendix~\ref{last} compares the order-39 maps with a second calculation.}
\label{tab:orders}
\end{table}

The two calculations together give $48{,}036$ distinct inputs, $46{,}014$ integer angle contradictions and $2{,}022$ exact decisions. Through order 38 the quartic part uses $6{,}285$ angle contradictions and $236$ exact decisions. The latter split as two at $k=13$, 228 at $k=14$ and six at $k=15$. The supplement pairs decisions with inputs by family, zero-based line number and SHA-256 digest. The two polynomial implementations agree on exclusion. The one change of proof route is recorded in Appendix~\ref{last}.

\Needspace{11\baselineskip}
\begin{proof}[Conclusion through order 39]
A connected component of a counterexample is quartic, with order in the range of Section~\ref{cuts}. The verified small-piece lemma implies 3-connectivity and the stated restriction on core cuts. Propositions~\ref{k12} and~\ref{oneblock} give the required exterior cases. By the disk and tree constructions, at least one representation of its marked map would appear before geometric pruning. The partial tests of Section~\ref{pruning} are necessary in every such realization. Every subsequent removal requires an angle contradiction or one of the exact obstructions of Sections~\ref{angles}--\ref{vectors}. Table~\ref{tab:orders} accounts for all marked maps at the linear stage and leaves none unresolved. In particular, at order 39 the generator includes every $k=12,\ldots,19$ allowed by the reductions, including the cases with repeated core walks at 12. The argument for that order uses the full enumeration and the exact contradictions. Its additional comparison in Appendix~\ref{last} is a check on the terminal lists. This proves $m_4\ge40$.
\end{proof}

\clearpage
\section{Exclusion at order 40}\label{forty}
A separate calculation now fixes the order at 40. We first bound the size of a graph of small deficit with its defects anywhere. Then we classify cuts and enumerate the core. A second enumeration changes the construction of the fillings. The bracketed identifiers in this section locate supporting derivations in the supplement's \file{notes/} directory. We use $k$ for the length of the rim. Variables in the local counts are defined anew.
\Needspace{5\baselineskip}\subsection{Geometric estimates}

Measure area in units of $\sqrt{3}$/4. First, a simple polygon with integer side lengths and odd total length has area at least one. This includes concave polygons and successive straight edges. See also Böröczky, Kertész and Makai \cite{bkm}. Here is a self-contained proof of the needed case. Temporarily use ordinary area. For $p$ = 0 or 1 let $\delta{}{}_{p}$($x$) be distance to the integers of parity $p$. Put $F$($t$) = $t{}\surd$(4$-{}t{}{}^{2}$)/4 for 0 $\leq$ $t$ $\leq$ 1 and $H{}{}_{p}$($x$) = $F$($\delta{}{}_{p}$($x$)). Then $F$ is increasing and concave. Between consecutive parity-$p$ integers $H{}{}_{p}$ is concave, since the distance is the minimum of the distances to the two ends. With subscripts modulo two and $\Delta$ the area of a triangle of sides a,$b$,$c$ we claim

\sbox{\eqbox}{$\displaystyle
H_{p+q}(c)\le H_p(a)+H_q(b)+\Delta.
$}\[\boxfit{\eqbox}\]

In a degenerate triangle add or subtract nearest parity representatives, using absolute values when needed. This bounds $\delta_{p+q}$($c$) by the sum of the other two distances truncated at one. Concavity from zero gives $F$(min(1,$x$+$y$)) $\leq$ $F$($x$)+$F$($y$). For $x$+$y$ $\geq$ 1 use $F$($x$) $\geq$ xF(1).

Triangle area is concave in each side on its full admissible interval. In fact 4$\Delta$ = $\surd$[(a$\surd$($S{}-$a${}^{2}$))${}^{2}{}-{}D{}{}^{2}$] for $S$ = 2$b{}{}^{2}$+2$c{}{}^{2}$ and $D$ = $b{}{}^{2}{}-{}c{}{}^{2}$. The inner function a$\surd$($S{}-$a${}^{2}$) is concave for 0 $\leq$ a $\leq$ $\surd{}S$, and $y$ $\mapsto$ $\surd$($y{}{}^{2}{}-{}D{}{}^{2}$) is increasing and concave for $y$ $\geq$ $\vert{}D{}\vert$. Cut the admissible interval of a at parity-$p$ integers. The right side of the claim is minimized at a cut or a degenerate end. Repeat with $b$. A zero side already gives degeneracy. By symmetry it remains to handle integers a $\geq$ $b$ $\geq$ 1 of the specified parities.

For $t$ = $\delta_{p+q}$($c$), we have a$-{}b$+$t$ $\leq$ $c$ $\leq$ a+$b{}-{}t$. At these two ends, 16$\Delta{}{}^{2}$ respectively equals $t$(2$b{}-{}t$)(2a+$t$)(2a$-$2$b$+$t$) and $t$(2a$-{}t$)(2$b{}-{}t$)(2a+2$b{}-{}t$). Each is at least $t{}{}^{2}$(4$-{}t{}{}^{2}$), using (2$-{}t$)(4$-{}t$) $\geq$ $t$(2+$t$) for the second product. Concavity in $c$ proves the claim. Merge successive straight edges and triangulate the simple polygon. Root at one side, giving each boundary chain the parity of its original length. The claim inductively lower bounds the area on the far side of each diagonal by $H$ at its length with the parity of the far boundary chain. A boundary leaf has value zero. At the root the opposite chain has opposite parity to that edge, so the bound is $F$(1) = $\sqrt{3}$/4. We use this inequality only on simple polygons, never on repeated face walks.

Back in triangle units, let a simple polygon have $k$ unit steps. Combine each run through certified straight vertices into one length $l$. Then 2$l$ $<$ $k$ by closure without retracing. For the resulting sides we have

\sbox{\eqbox}{$\displaystyle
\mathcal A\le \sum_l\frac{l^2}{\sqrt3}\cot(\pi l/k).
$}\[\boxfit{\eqbox}\]

Orient the polygon positively. Replace each chord $l$ with the outward arc of radius $R$ = $l$/(2 sin $x$) turning positively through 2$x$ in time 2$x$, with $x$ = $\pi{}l$/$k$. This adds signed ordinary area $R{}{}^{2}$($x{}-$sin $x$ cos $x$). The periodic path $z$ has period 2$\pi$. Translate to mean zero. Fourier modes give $\int{}\vert{}z{}\vert{}{}^{2}$ $\leq$ $\int{}\vert{}z{}{}^\prime{}\vert{}{}^{2}$, because the zero mode vanishes and the other squared frequencies are at least one. Thus its signed area is at most half the latter integral, or $\Sigma{}R{}{}^{2}{}x$. Subtract the additions. Crossing of the auxiliary arcs is harmless. For one unmerged unit edge this gives cot($\pi$/$k$)/$\sqrt{3}$ in triangle units.

The estimates in the area proof and rational arithmetic {\footnotesize\textcolor{sea}{\mbox{[40-area]}}} bound each term strictly from above by $c{}{}_{k}$($l$)/100000 using $\pi$ $>$ 3.14159, $\sqrt{3}$ $>$ 1.73205 and the positive tangent terms through degree seven. These terms give a lower bound on tan $x$ by successive integration of 1 + tan${}^{2}{}x$ starting with tan $x$ $\geq$ $x$. For the decimal inequalities, use 16 arctan(1/5)$-$4 arctan(1/239) = $\pi$ by the addition law, taking six alternating terms in the first series and three in the second, and square the rational lower bound for $\sqrt{3}$. Let A($k$) be the largest integer strictly below $k$ $c{}{}_{k}$(1)/100000. An integral lower bound cannot exceed A($k$). On longer cycles one may use area $<$ 25$k{}{}^{2}$/136 by cot $x$ $<$ 1/$x$.

For simple bounded faces write $j$($s$) = floor(($s{}-$3)/2) for face length $s$, and let $J$ be the sum over bounded faces. For a connected graph filling a simple disk with $k$ boundary edges, $v$ vertices, $e$ edges and deficit $D$ = 4$v{}-$2$e$, the bounded lengths total 2$e{}-{}k$ and each equals 4+2$j$ minus its odd indicator. Euler gives bounded face count $f$ and odd count $O$

\sbox{\eqbox}{$\displaystyle
f=v+1-D/2,\qquad O=k+4-D+2J.
$}\[\boxfit{\eqbox}\]

A unit triangle is equilateral. A simple unit quadrilateral is a strictly convex rhombus because for either diagonal, the two remaining vertices are the distinct intersections of the unit circles about its endpoints. In 60${}^\circ$ units take every undirected edge direction modulo three. Add the same shift in [0,1) to all, take floors and reduce modulo three. Around each counterclockwise triangle successive colors advance by two. Opposite rhombus edges have the same color. Call a rhombus charged when its two pairs have different colors.

At rhombus angle $x$ the fraction of shifts charging it is min($x$,1,3$-{}x$). Its area 4 sin($\pi{}x$/3)/$\sqrt{3}$ is at least twice that fraction by the sine chords at 0, 1, 2 and 3 in sixth-turns. If every assignment satisfying the stated hard relations costs at least $c$ charges, summing areas and averaging over the common shift gives area $\geq$ $O$+2$c$. An inconsistent system is impossible. Lower bounds on disjoint face sets can be added. At a full interior star of degree three or four seeing only triangles and rhombi, three or more triangles are impossible by angles. With one or two triangles some incident rhombus must be charged. Otherwise each rhombus contributes zero to the color change around the star, leaving just one or two identical nonzero triangle increments, impossible modulo three. These are deterministic inequalities.

\Needspace{5\baselineskip}\subsection{Small pieces needed for separation}

\runin{Finite lemma}A connected nonsingleton plane unit-edge drawing of maximum degree four and deficit $D$ $\leq$ 4 has at least 20 vertices. Vertices of degree three may be strictly interior. The isolated vertex has $D$ = 4 and is an exception throughout.

Suppose such a nonsingleton has at most 19 vertices. First minimize order, then maximize $D$ among these counterexamples. Deficits are even and nonnegative. A single edge has $D$ = 6. Removing a leaf would lower $D$ by two and leave a smaller connected nonsingleton. At a cut, the deficits of two smaller nonsingletons retaining that cut sum to $D$+4 $\leq$ 8, although each needs six. With cut vertices excluded, a degree-two vertex could be removed without raising $D$ or disconnecting. An edge that is now on a cycle could be deleted to raise $D$ by two if $D$ $<$ 4. Thus the chosen counterexample has four trivalent vertices, all other degrees four, and is 2-connected. Its outside cycle has no chord since that would give smaller disks with deficit sum $D$+6 = 10. Every connected proper nonsingleton subgraph has deficit at least six, also when spanning.

Try all $k$ = 3,$\ldots$,19, $u$ = 0,$\ldots$,min(4,19$-{}k$), sets of 4$-{}u$ distinct trivalent boundary marks when they fit, $u$ trivalent strict interior points and all orders $k$+$u$ through 19. The initial $J$ cap of 20 is harmless since $O$ $\leq$ $f$ gives 2$J$ $\leq$ $v{}-{}k{}-$1. The exterior is a simple cycle. Each strict point can be discovered later by the filling, even if it has no neighbor on that cycle. Keep one boundary degree word per dihedral orbit, with all fillings. There are 4,087 starts. Here and in the main search the following disk induction supplies the fillings.

Choose a boundary vertex 0 with inward edges. The bounded face at the incoming boundary edge leaves it inward. Follow this face to its first return $j$ to the boundary. The simple path separates the disk into two disks, each with fewer bounded faces. Each is 2-connected. Its simple boundary survives removal of any one vertex as a connected graph or path. A separated component inside would remain separated in the parent, since every exit to the other bank uses the boundary. By the empty face sectors the disk on the incoming-face side uses degree two at 0 and at every internal path vertex. The other uses $d{}{}_{0}{}-$1 at 0 and each path vertex'$s$ full degree. At $j$ try every split $z$ and $d{}{}_{j}$+1$-{}z$ with 2 $\leq$ $z$ $<$ $d{}{}_{j}$. Try all allowable path lengths, splits of remaining interior counts and distributions of interior threes, including every marked subset along the path. Try a direct chord only when simple and permitted. With no inward edges anywhere on the boundary there is just a cycle. Combine all answers on opposite banks, identifying only the path and excluding duplicate edges.

The disk induction and tests {\footnotesize\textcolor{sea}{\mbox{[40-disk]}}} give all degree, area and angle conditions, including the interior deficit test. At a chordless top all inward incidences go to interior points. A strict point inside a unit triangle is less than a unit from each corner. Thus a triangular boundary cannot reach such a point by an edge. In a disk with no strict interior vertices a nontrivial chord dissection has at least two ears by the leaves of the face adjacency tree. Each ear contains a degree-two boundary vertex. No proper-meeting rule for 3-connected graphs is used in this lemma.

The small-piece calculation {\footnotesize\textcolor{sea}{\mbox{[40-deficit]}}} gives 24,559 entries after disk tests. There is no need to quotient by symmetries of a filling at this point. Full tests leave 852. Signed angle contradictions remove 535 and exact edge tests 174 more. For the last 143, unit-edge identities {\footnotesize\textcolor{sea}{\mbox{[40-rank]}}} force a nonzero constant to vanish in 123 cases and a pair of distinct vertices to coincide in 20. subsection \ref{forty}.7 gives the terminal method. This proves the lemma by finite verification.

As a check, a direct pairing of edge ends {\footnotesize\textcolor{sea}{\mbox{[40-darts]}}} counts all 18,437,470,800 rotations before geometry. For $k$ $\leq$ 5 even $O$ $\geq$ $k$ exceeds the area cap. At 6 and 7 no $J$ or charge is affordable, but a triangle has to touch the interior by chordlessness and the small-star rule applies. For $k$ $\geq$ 8 the other 86,949,375 rotations were expanded, ruling out repeated face walks before using any polygon inequality. This broader pass retains 860 including each of the 852 and three extra marked keys. All 860 have independent exact contradictions.

When $D$ = 2 in a connected nonsingleton, the minimum degree is at least two and some vertex has degree two or three. Removing such a vertex of degree $d$ $\leq$ 3 changes $D$ by 2$d{}-$4, leaving total deficit at most four and creating no singleton by simplicity. Each remaining component has nonnegative deficit at most four, so at least 20 vertices remain. In a connected quartic graph every edge cut is even, so one may delete an edge to obtain $D$ = 2. Consequently connected nonsingletons with $D$ = 2 or 0 need at least 21 vertices.

\Needspace{5\baselineskip}\subsection{What can separate at 40}

Take a putative drawing. It is connected since each component in isolation needs at least 21 vertices, even if nested. In a connected quartic graph each nonempty proper vertex set has a positive even cut. Thus a two-edge cut has two connected sides. Each is a nonsingleton as a single vertex needs four distinct neighbors. Each has deficit two and would need 21. A cut vertex would have two sides joined by two edges each. After deleting a separating pair of vertices no remaining component can be a singleton, and each needs at least four incidences with the pair. There are at most eight available. Two components of deficit four would need 40 of the remaining 38 vertices.

Thus the drawing is 3-connected. Facial boundaries are simple cycles, since a repeated vertex would be a cut. Distinct faces can share at most a vertex or a single edge. Join two common vertices through the two faces to get a Jordan curve. If the common vertices are nonconsecutive on either cycle, the two arcs have interior vertices on opposite sides separated by deletion of the common pair. Consecutive vertices on both use the same edge by simplicity. A longer common path would force degree two. A chord of the exterior cycle, hereafter the rim, together with a return arc through the outside would likewise separate vertices.

Write $k$ for the rim length. There are 80 edges, 41 bounded faces and 2$k$ spokes from the rim to the strict interior. The induced core after removing the rim has 40$-{}k$ vertices and 80$-$3$k$ edges. It is nontrivial since $k$ $\leq$ 26. No vertex can be hidden in the interior of a drawn edge, since its incident edges would meet that edge away from a common endpoint.

Split the rim ends of the spokes infinitesimally in their circular order, still assigned to their original vertices. Each core component reaches at least three distinct rim vertices by 3-connectivity. Two components cannot alternate on the split circle because connecting paths would cross. If there are several, minimize over components the length of a circular interval containing all ends of one. A foreign end in an internal gap between successive ends of this interval would put its whole component in that gap, contradicting minimality. Deleting the two delimiting rim vertices therefore separates the chosen component together with its interval. Shared end positions before splitting do not change this, since both components still have other ends. This proves core connectivity.

Orient the rim counterclockwise. Between successive spokes lie alternately the faces A${}_{j}$ on rim edge $j$ to $j$+1 and $B{}{}_{j}$ at rim vertex $j$+1. Proper meeting with the outside prevents another rim edge or rim contact on an A. A $B$ uses both spokes at its own rim vertex. It therefore cannot share an edge there with the outside. A second rim contact would violate proper meeting. Repeated visits on one face are impossible. Thus these 2$k$ faces are distinct. The ring faces exhaust the exterior edge-sides of the core, since removing spokes and rim joins exactly these faces to the outside. Their core paths have lengths a${}_{j}$ $\geq$ 0 and $b{}{}_{j}$ $\geq$ 1, giving lengths a${}_{j}$+3 and $b{}{}_{j}$+2 for A${}_{j}$ and $B{}{}_{j}$. A zero $B$ would require duplicate spokes. Concatenate the paths in positive order on the core exterior with visits counted separately. There are $h$ = 41$-$2$k$ bounded core faces.

A core bridge gives two consecutive intervals of spoke ends since its two traversals are the only transitions between sides. Each interval has odd length by parity with one bridge incidence, and at least three ends by the two-edge-cut exclusion. A break lies inside the path whose core edges include the traversal of the bridge. Odd interval sizes in the alternating sequence put one break on an A and one on a $B$. Omit the rim vertex at the split $B$ and give each side its wholly attached rim interval. Each connected nonsingleton loses a bridge, a spoke to the omitted vertex and two rim edges. Their deficits are four and they total only 39 vertices.

At a core cut vertex, bridgelessness forces two sides, two edges to each and no spoke. Each side reaches the rim since otherwise its two edges to the cut form an edge cut. The two pairs of incident edges cannot alternate since their ends connect off the cut. Neither side can be enclosed by a cycle of the other. The two transitions therefore occur on the exterior walk. Each side uses two edges to the cut. The degree sum on that side makes its spoke interval even, so the breaks split two A or two $B$ paths. With two split A, delete the cut and give each side a whole rim interval. Two losses to the cut and two rim edges again give deficit four on just 39 vertices in total. Hence both split paths are $B$, distinct by simplicity. A single $B$ may pass through several different cuts.

The structural proof {\footnotesize\textcolor{sea}{\mbox{[40-perimeter]}}} gives further detail on the separators. Every block is a 2-connected disk. Each cut belongs to two blocks, giving a tree of blocks. No attachment can lie inside a bounded block face since it must reach the rim. Thus those faces are original bounded faces. The bridgeless core contains a cycle, so $h$ $\geq$ 1 and $k$ $\leq$ 20.

\Needspace{5\baselineskip}\subsection{Perimeter range and block identities}

At $D$ = 0 we have $O$ = $k$+4+2$J$. Put $C$ = floor((A($k$)$-{}k{}-$4)/2). If $c$ is the minimum number of charged rhombi then $J$+$c$ $\leq$ $C$. The integer caps from the arc bound are

\begin{center}\small\setlength{\tabcolsep}{4.5pt}\sbox{\tabbox}{\begin{tabular}{@{}lr@{}}\toprule
$k$ & A($k$), in the same order\\\midrule
3--8 & 1, 2, 3, 6, 8, 11\\
9--14 & 14, 17, 21, 25, 30, 35\\
15--20 & 40, 46, 52, 58, 65, 72\\
\bottomrule\end{tabular}}\boxfit{\tabbox}\end{center}

This excludes $k$ $\leq$ 8. For the rim inequalities use 60${}^\circ$ units. Let $p$ and $q$ count a $\geq$ 2 and a = 1. Let $b{}{}_{+}$ and $t$ count $b$ $\geq$ 3 and $b$ = 1. Let $\beta{}{}_{j}$ be the angle contributed by $B{}{}_{j}$ at the rim. The two rim angles of A sum to 2, 3 or more than 3/2 according as a = 0, a = 1 or a $\geq$ 2. In the last case a sum at most 3/2 would make the two unit arms intersect by the unit-arm argument of subsection \ref{forty}.7. The rim angle sum 3$k{}-$6 therefore gives 2$\Sigma{}\beta$ $\leq$ 2$k{}-$12$-$2$q$+$p$, strict if $p$ $>$ 0.

A real tip is the third vertex of a triangular A. Its two spokes and bridgelessness give core degree two. Call it good when both flanking $B$ have $b$ $\leq$ 2. Their $\beta$ sum exceeds one. This follows by positivity if one $B$ is triangular. For two rhombi add angles 3$-{}\beta$ and 3$-{}\beta{}{}^\prime$ at the tip, its triangular angle one and its positive core sector. Each $B$ can flank at most two tips. For $g$ good tips we have $k{}-{}p{}-{}q{}-$2$b{}{}_{+}$ $\leq$ $g$ $<$ 2$\Sigma{}\beta$, so $q$ $\leq$ $k{}-$13+2$p$+2$b{}{}_{+}$ and $g$ $\geq$ 13$-$3$p{}-$4$b{}{}_{+}$. Call two $B$ rhombi across a true zero A an eligible pair. If $W$ counts eligible pairs and $M$ is the greatest number of pairwise disjoint ones, then

\sbox{\eqbox}{$\displaystyle
S=p-2q+2(k-t)>12+\max(2M,W).
$}\[\boxfit{\eqbox}\]

Indeed $\Sigma{}\beta$ includes $t$ from triangular $B$ and strictly more than one per disjoint pair. Summing instead over all $W$ pairs uses each nontriangle $\beta$ at most twice, so 2$\Sigma{}\beta$ $>$ 2$t$+$W$ if $W$ is positive. With no pair, strictness follows from any nontriangle $B$ or from $p$ $>$ 0. All triangular $B$ with $p$ = 0 already contradict the angle sum.

A core face of length $s$ $\geq$ 4 has at most $s{}-$2 real tips. Adjacent tips on this face use a whole triangular $B$ path between them, since degree two puts the edge on the exterior and the true A at each tip has zero length. At the middle of three consecutive tips the A and both $B$ are triangles. Its remaining sector, on the bounded core face, must be straight. A run of $r$ tips forces a straight chain of $r{}-$1 steps, with 2($r{}-$1) $<$ $s$. Already $s{}-$1 tips force 2($s{}-$2) $<$ $s$, impossible.

If $z$ is the $J$ cost of large core faces, meaning size at least five, at most 4$z$ tips lie on them since $s{}-$2 $\leq$ 4$j$($s$). A good tip on a triangular or quadrilateral core face sees only triangles and rhombi and needs an incident charge. Each charge can serve at most two tips. This holds for a core rhombus by the run bound and for a $B$ rhombus because only the two ends can be tips. An A rhombus has none. Since $p$+$b{}{}_{+}$+$z$ $\leq$ $J$, we need 13$-$4$J$ $\leq$ $g{}-$4$z$ $\leq$ 2($C{}-{}J$). At $k$ = 9, 10, 11 the respective $C$ are 0, 1, 3, which is impossible.

For $k$ $\geq$ 12, every connected nonsingleton subgraph of the core needs $D$ $\geq$ 6. Deficit is computed inside the subgraph. Its cycle rank $\rho$ is at most $h$ $\leq$ 17 by extending a spanning tree. With $D$ $\leq$ 4, the relation $v$ = $\rho{}-$1+$D$/2 would give $v$ $\leq$ 18, contradicting the finite lemma.

Split each cut into copies of degree two and put a formal zero A between the two $B$ fragments in each block. Every $B$ fragment is positive since the cut has no spoke and two consecutive cuts require an edge. A formal slot does not assert a triangle. By a slot we mean the formal insertion or a real A path together with its outgoing $B$ fragment. At an ordinary degree-two boundary vertex the two consecutive spokes create a true zero A since $B$ is positive. One spoke gives a degree-three end of a positive A. The remaining positions are fours, including every strict interior vertex. Thus a positive A gives degrees 3, then a$-$1 fours, then 3. Insert $b{}-$1 fours before the next slot. This includes a block with every slot occupied by a cut. For $u$ slots in one block, $f$ bounded faces and $i$ strict vertices, counting degrees, Euler and boundary length gives

\sbox{\eqbox}{$\displaystyle
D=2u,\qquad u\ge3,\qquad v=u+f-1,\qquad \sum_{\rm block}(a+b-1)=f-1-i.
$}\[\boxfit{\eqbox}\]

Each join consumes two formal slots and identifies one vertex. If there are $m$ blocks, write $E$ for the full exterior walk'$s$ sum of a+$b{}-$1. The A and $B$ lengths retain their total. The number of slots drops by two per join, increasing $E$ by two compared with the separate sums. Hence

\sbox{\eqbox}{$\displaystyle
\begin{gathered}
\sum(u-2)=k-2,\quad\sum f=h,\quad\sum(v-1)=39-k,\\
1\le m\le\min(k-2,h),\qquad E=h+m-2-\sum i.
\end{gathered}
$}\[\boxfit{\eqbox}\]

There is no filling at $f$ = 2. The one spare step gives either one strict point inside a boundary of twos, a sole branching position on the boundary or two consecutive threes requiring a duplicate edge. At $f$ = 1 the boundary is a polygon of twos. A leaf of this kind is triangular by the run bound, since every vertex but the cut is a real tip.

Each site contributes at most 2(a+$b{}-$1) to $S$. Since $S$ $\leq$ 2$E$ and $E$ $\leq$ 2$h{}-$2, $h$ $\leq$ 4 is impossible. The only remaining case above $k$ = 17 is $h$ = 5. There at least four blocks are needed. Four require $f$ = 2, so all five are polygons. A triangular leaf supplies two real tips. Each lies on its own A triangle, the triangular leaf itself and the triangular $B$ between the tips. The two different $B$ faces through its cut must tolerate a straight angle, requiring $b$ $\geq$ 3. Each wastes at least one step beyond $b$ = 2. Now $S$ $\leq$ 2($E{}-$2) $\leq$ 12. This excludes 18 through 20.

\Needspace{5\baselineskip}\subsection{The twelve-edge endpoint and the exact split}

For 12 $\leq$ $k$ $\leq$ 17 a single block has $f$ = $h$ $>$ 1. On a bounded core face at least two vertices have degree above two. Otherwise the face fills the block or all other connections leave through a cut. Two runs of degree-two vertices are separated by at least two other positions. A lone intervening vertex, having a degree-two neighbor on each side, would see the same two consecutive edges on this face and on the simple outside, forcing degree two. Thus multiple runs have at most $s{}-$4 tips. A single run has at most floor(($s$+1)/2) by the straight-chain bound. On a large face there are at most 3$j$($s$) tips and at most 2$j$($s$) good tips plus the number between two triangular $B$. Only a triple at $s$ = 5 or 6 can exceed 2$j$, and its middle is between two triangular $B$.

Let $X$ count tips between two triangular $B$. Let $L$ be the integer credit remaining after subtracting the ring $J$ from $C$, first reducing $C$ for any certified straight runs by using the merged arc bound. A minimizing hard color assignment to the full map has at most $L{}-{}z$ charges. The large faces cover at most 3$z$ and at most 2$z$+$X$ good tips. The other tips need charges covering at most two each. This gives $g$ $\leq$ min(3$L$,2$L$+$X$) at odd as well as even $k$. No alternation around an odd rim is assumed.

At $k$ = 12 use the looser $L$ = 4$-{}p{}-{}b{}{}_{+}$. At least $g{}-$2$t$+$X$ pairs are eligible by counting triangular $B$ incidences and restoring the $X$ doubly counted tips. The larger parity class of eligible sites gives a disjoint matching of at least half. This parity step uses the even rim of length twelve. Write $\delta$ = 1 when $p$ is even and zero otherwise. The score is strict, $X$ $\leq$ $t$ and the simple core exterior uses at most 40$-$12 = 28 steps. The middle bound uses that $S$ has the parity of $p$. The length bound adds the smallest permitted contributions from positive A and $B$. Therefore

\sbox{\eqbox}{$\displaystyle
\begin{gathered}
12-p-q-2b_+\le g\le \min(3L,2L+X),\\
\max(2t,g+X)\le 11-\delta-2q+p,\qquad
24+q+2p-t+b_+\le 28.
\end{gathered}
$}\[\boxfit{\eqbox}\]

The bounds on $g$ give $q$ $\geq$ 2$p$+$b{}{}_{+}$ and 4+$p$ $\leq$ $q$+$X$ $\leq$ 2$p$+2$b{}{}_{+}{}-$1$-{}\delta$. Combining the bounds on $t$ gives 11$p$+6$b{}{}_{+}$ $\leq$ 4$q$+3$p$+2$b{}{}_{+}$ $\leq$ 19$-{}\delta$. Thus $p$ $\leq$ 1. If $p$ = 1, the $q$+$X$ bounds require $b{}{}_{+}$ $\geq$ 2, a contradiction. Hence $p$ = 0 and $\delta$ = 1. Now $q$+$X$ $\geq$ 4 forces $b{}{}_{+}$ $\geq$ 3 and 6$b{}{}_{+}$ $\leq$ 18 forces equality. The bounds now give $q$ = 3, $X$ = 1 and $t$ = 2. The lower length 24+$q$+2$p{}-{}t$+$b{}{}_{+}$ equals 28. All 28 steps are needed, so no strict core point remains. There are three good tips, six different bad tips at ends of three pentagonal $B$, and just one unit of credit. A charge could cover at most two good tips without a large core face. Thus $z$ = 1, all charges vanish and a single core face of size $s$ = 5 or 6 contains all three good tips in a run.

Color a core vertex red if it sees any large face. All nonred core vertices see only rhombi by the star rule and the absence of charges. In addition to the nine tips, the six inner path positions of pentagonal $B$ are red. The remaining six ends of A rhombi and seven middle positions of $B$ rhombi have at most $s{}-$3 further red positions from the sole large core face. Nonred demand on bounded core rhombi is at least 6$\cdot$2+7$\cdot$3$-$3($s{}-$3) = 42$-$3$s$ corners. The 17 bounded core faces have perimeter sum 2$\cdot$44$-$28 = 60, so if $r$ are rhombi then 60 = $s$+4$r$+3(16$-{}r$), giving $r$ = 12$-{}s$. At most 6$-{}s$ $\leq$ 1 corners remain for red vertices. But the maximal red boundary run containing the triple has two distinct ends next to nonred vertices. Both transition edges require a bounded core rhombus. This needs two red corners, a contradiction.

That simple-walk length limit cannot be imposed on repeated visits. The remaining cases are precisely multiple blocks at 12 and all cores at 13 through 17. The single case at 12 was also enumerated as a check.

\begin{center}\small\setlength{\tabcolsep}{4.5pt}\sbox{\tabbox}{\begin{tabular}{@{}lrrr@{}}\toprule
$k$ & $h$ & Single-block $i$ & Blocks $m$\\\midrule
12 & 17 & 0--16 & 2--10\\
13 & 15 & 0--14 & 2--11\\
14 & 13 & 0--12 & 2--12\\
15 & 11 & 0--10 & 2--11\\
16 & 9 & 0--8 & 2--9\\
17 & 7 & 0--6 & 2--7\\
\bottomrule\end{tabular}}\boxfit{\tabbox}\end{center}

For one block put $e$ = $h{}-$1$-{}i$. The unfiltered lists are the weak compositions of $e$ into 2$k$ entries a${}_{0}$,$b{}{}_{0}{}-$1,$\ldots$ . There are binom(2$k$+$e{}-$1,$e$) indexed words. Reflecting through slot $c$ sends A${}_{j}$ to A at $c{}-{}j$ and $B{}{}_{j}$ to $B$ at $c{}-{}j{}-$1. Rotations fix the arrays constant on their cycles. Each reflection has two fixed entries and $k{}-$1 transpositions. The 72-row traversal {\footnotesize\textcolor{sea}{\mbox{[40-raw]}}} visits all 7,483,441,463 rotation classes accounting for 92,574,288,563 indexed words and 3,742,128,519 dihedral classes. Each word may be rotated or reflected into the representative by renaming vertices and reflecting a drawing if necessary. Every filling is still tried in the chosen frame.

For multiple blocks the unfilled tree count {\footnotesize\textcolor{sea}{\mbox{[40-rcount]}}} is independent of the filters. Mark a root block and one neighbor, put that edge at slot zero and likewise put each parent edge at its child'$s$ slot zero. At each block try every subset of further occupied slots and every ordered assignment of child trees. The occupied A entries are zero. Divide $f{}-$1 among $i$, the other A and all $b{}-$1. This includes formal $f$ = 2 for counting. For $m$ $\geq$ 2 the raw marked count is (2/$m$) binom($k{}-$3,$m{}-$1) binom($k$+$m{}-$2,$m{}-$2) binom(38+2$m$,41$-$2$k{}-{}m$). All 54 multiple-block rows are covered by induction with independent coefficient and Prüfer counts. There is no need to expand every unfilled formal tree individually. To see the formula, label the $m$ blocks, put $p$ = $u{}-$2 at each and write the tree degree as $c$+1. Choose the positive $p$ list and a total of $m{}-$2 further positions among $\Sigma$($p$+1). The choice fixes each $c$, with the first incident edge at slot zero toward the marked edge and the other $c$ neighbors in order. The Prüfer product ($m{}-$2)!/$\Pi{}c$! cancels the $\Pi{}c$! assignments of neighbors to ordered positions. Choose the marked directed edge in 2($m{}-$1) ways and divide by $m$! since the ordered marking fixes every block. Distribute $h{}-{}m$ steps among the free A, all $b{}-$1 and the $m$ strict counts, a total of 2$k$+3$m{}-$2 bins. Forgetting the mark and counting up to one global reflection gives 496,261,828,854,216 formal multiple-block types {\footnotesize\textcolor{sea}{\mbox{[40-types]}}}.

\Needspace{5\baselineskip}\subsection{Completing all the disks}

The ring cost is the sum of floor(a/2) and floor(($b{}-$1)/2). A rim vertex between zero A sites with intervening $b$ = 1 is straight by its three triangles. Collapse such runs in the area estimate. The single-block search {\footnotesize\textcolor{sea}{\mbox{[40-single]}}} imposes the score inequality with maximum matching, the ring budget, $g$ $\leq$ 3$L$ and $g$ $\leq$ 2$L$+$X$, allowing one more in the last inequality at odd $k$ in the intermediate stream of 1,349,140 words. The narrower test drops that allowance. At odd $k$ with every $B$ rhombic and every A a tip the $W$ inequality also applies, including the unmatched site. Apply the disk induction within the remaining cost, assigning all $i$ strict positions degree four.

In a disk of perimeter $s$, $r$ strict points and $w$ interior threes, the number $d$ of edges from the boundary to the interior satisfies $d$ $\leq$ 2$s{}-{}D$+$w$, since every chord consumes two of the inward incidences. Equality holds at a chordless boundary. Also $d$ $\leq$ 4$r{}-{}w$. The induced interior has deficit $d$+$w$, at least four if $r$ = 1 and at least six if $r$ $>$ 1 by the component bounds. A singleton contributes four. The disk satisfies $\Sigma$(face length$-$3) = $r{}-$3+$D$/2 and $O$ is bounded by both its face count and A($s$). Path splits have additive $J$. If just one boundary vertex has inward edges it would be a cut or require a loop.

For many blocks give each block weight $v{}-$1. Move to a neighboring block if its side weighs more than half the total 39$-{}k$. The reverse side then weighs less than half, so this ends at a center. Every side hanging there has weight at most half. Equality is included. Two centers must be adjacent with the two sides of equal weight since the sides toward each other cover the tree and would count any intervening block twice. On a planted side directed toward its parent, take the parent cut as slot zero. The totals $P$ = $\Sigma$($u{}-$2) and $Q$ = $\Sigma{}f$ give weight $P$+$Q$. After internal joins the side has $P$+2 slots including the parent cut, hence at least two true slots.

Generate planted sides by increasing weight. For the top block try all $u$,$f$,a,$b$,$i$ with the block identities and a${}_{0}$ = 0. Fill its disk without imposing a standalone rim score on a fragment. Allow each other zero A independently to stay real or receive a smaller directed child, with all choices fitting the weight and leaving at least one unit each of $P$ and $Q$ outside. The lower cost on fragments cannot decrease when positive $b$ lengths concatenate because floor(($b$+$b{}{}^\prime{}-$1)/2) $\geq$ floor(($b{}-$1)/2)+floor(($b{}{}^\prime{}-$1)/2). For each insertion identify the two copies of the cut and no other vertices. Join the incoming $B$ to the first arm of the child, use all its true slots in order and append the old outgoing $B$ to its last arm. The subtree separates those two arms by true sites. This handles consecutive occupied positions and gives an induction recovering every genuine planted side.

A planted side seals its core faces, true A faces and the $B$ faces between them. Its two uncompleted $B$ arms are simple, as subpaths of simple faces. They cannot meet again beyond their root. A second meeting would be a repeated vertex on the exterior walk, necessarily a cut. On the block path to it each block has a third slot, either true or holding a subtree with true slots. Already the first block therefore has, after expanding any child, a true A on at least one of the two arcs toward the other cut. The complement also has true sites. Thus the rim chain cannot wrap, and with its two end spokes and the two arms it bounds a simple disk filled by the sealed faces. Its root cut and two end rim vertices have degree two in the disk. Every other vertex has degree four. Apply disk area, angles, proper meeting and color costs to the sealed disk only.

For an arm of length $l$ the full $B$ path needs at least $l$+1 edges. A run of $r$ consecutive arm vertices already on three sealed triangles forces a straight chain of at least $r$+1 in that $B$. Thus its path needs at least 2$r$+1 edges by strict closure of a face with two further edges. Reserve the minimum costs of both distinct open faces. A completed $B$ through a cut has length at least two and breaks a run of forced straight rim positions. Each sealed run loss from the upper bound is nonnegative by the finite tables of integer arc caps. Count only disjoint matches between sealed $B$ rhombi in the partial score.

Group by $P$,$Q$, block count, sealed $J$ plus a charge lower bound, sealed score including its matches, run loss and the two lengths and minimum requirements of the arms. Keep all members. At the center occupy slot zero by rotation and try every ordered assignment summing to $k{}-{}u$ and $h{}-{}f$. No central reflection quotient is taken. Try every composition of $f{}-$1 into the unoccupied a, all $b{}-$1 and $i$. Each completed central $B$ length $Y$ adds the last arm on the left and the first on the right if present. Enforce both minima. Count this $B$ once.

The partial score may use disjoint matches across true central tips between $Y$ of length two. These do not touch sealed matches. Use the reduced area cap and pay child fees, central A and completed $B$ costs. Let $L$ remain and $g$ count good noncut central tips. Each such tip on a small face needs a charge outside the sealed faces serving at most two such tips. Each large central face has at most 4$j$($s$) real tips. When $f$ $>$ 1 there are at most 3$j$($s$) since two runs of degree-two vertices have the earlier separation even counting formal copies as degree-two vertices. Only $s$ = 6 needs care, where four real tips would be a single run of four forcing a forbidden chain. Thus $g$ $\leq$ 4$L$, sharpened to 3$L$ when $f$ $>$ 1.

The literal traversal {\footnotesize\textcolor{sea}{\mbox{[40-literal]}}} checks the optimized central steps against all 23,941,284,934 compositions over the retained child groups. It compares the complete lists per ordered group assignment, including $i$, $L$, score and loss. Of 8,287,958 accepted words, 1,682 have every central slot occupied and 375,897 have an exact half-weight side. See planted sides {\footnotesize\textcolor{sea}{\mbox{[40-branches]}}} and centers {\footnotesize\textcolor{sea}{\mbox{[40-center]}}} for the open-disk and central calculations.

At proposed central disk cost $z$ the sum $\Sigma$($s{}-$3) = $i$+$u{}-$3 allows at most $i$+$u{}-$3$-$2$z$ rhombi. Ignore cuts and vertices already meeting a large face. Since $s$ $\leq$ 6$j$($s$) on a large face, at most 6$z$+4($L{}-{}z$) of the remaining central vertices can meet a further large face or charged rhombus. All others must see only rhombi by the star rule. Those already seeing triangles need exemptions. Give the spare exemptions to the largest demands first. Each boundary demand is degree minus one, each interior demand four. Check available corners and fill through the largest passing $z$. Recheck noncut stars with actual incidences. The second filling route omits these early tests.

Independently split a block'$s$ inward incidences into noninterleaving sets. Each set is a chord or all attachments to a connected component of strict vertices. Interleaving would require a crossing. For one component rooted at its first attachment, try every ordered spanning tree, then all noncrossing pairs of remaining ordered slots for internal edges. Unpaired slots must see the exterior, so none can lie inside an enclosing pair in the order cut at the root. A component on $r$ vertices has at most 2$r$+2 attachments by connectivity. A singleton has four and a nonsingleton needs at least six under the deficit lemma. The generator can keep extra cases, including a five-vertex wheel with four attachments. Reject loops, duplicate edges and repeated face vertices. Try every distribution of the strict count among sets and gaps. On the sphere, cutting around a spanning tree gives a disk with the remaining edge ends in just this order. This proves coverage even in the presence of nested cycles.

The incidence count {\footnotesize\textcolor{sea}{\mbox{[40-ports]}}}, explicit fillings {\footnotesize\textcolor{sea}{\mbox{[40-rotate]}}} and larger component catalog {\footnotesize\textcolor{sea}{\mbox{[40-large]}}} allow nonconvex blocks and strict interior points with no boundary neighbor. They give 78,651,394 fillings on the 1,349,140 single words, agreeing with individual counts {\footnotesize\textcolor{sea}{\mbox{[40-count]}}}, of which 53,714,426 are within cost. A center is filled by the same construction using its own strict count and inward demand. Expand every child member combination on each in-budget central filling. Use reversed core paths after the rim vertices on each surrounding face. Recompute the score, matching, straight runs and costs.

\Needspace{5\baselineskip}\subsection{Full tests and exact contradictions}

Use degrees for angles through the pentagon argument. Every sector is strictly between 0 and 360. Vertex sums are 360. Bounded and exterior sums at length $s$ are 180($s{}-$2) and 180($s$+2). A triangle gives 60. Adjacent rhombus angles sum to 180. Two adjacent angles $\alpha$,$\beta$ on a unit face of size at least four satisfy $\alpha$+$\beta$+max($\alpha$,$\beta$) $>$ 180. Otherwise their arms meet at positive distances sin $\alpha$/sin($\alpha$+$\beta$), sin $\beta$/sin($\alpha$+$\beta$) at most one. The assumed inequality places both arms on the same side of the intervening edge. This works in the exterior sector too. A shared endpoint of the arms would give a triangle or a repeated face vertex. Use these implications and sums to tighten real intervals, tracking which endpoints are strict.

Suppress forced straight vertices, rejecting a remaining length at least half the perimeter by strict chain closure. A bounded triangle of equal lengths then has angles 60. In a pentagon, consecutive straight points are impossible by chain closure. A pentagon with two straight points reduces to a 2,2,1 triangle with area $\sqrt{5}$ in our units and angle cosines 7/8 and 1/4. Its added area above one exceeds 1.23606. With just one straight point it reduces to a quadrilateral with sides 2,1,1,1. The two off-base points project strictly inside the long base. A projection beyond an end would require more than one unit horizontally to reach the opposite arm. At equality the opposite arm would overlap the base. The two points must be on the same side to avoid crossing the base.

The base angles $\alpha$,$\beta$ are acute and at most arccos(1/4) $<$ 76${}^\circ$ by the two-step diagonals. The remaining angles lie strictly between 60 and 300 since each diagonal exceeds one. Write $s$ = ($\alpha$+$\beta$)/2 and $t$ = ($\alpha{}-{}\beta$)/2. The unit opposite edge gives 3+4cos${}^{2}{}s$ = 8cos $s$ cos $t$. Since 0 $<$ cos $s$ $<$ cos $t$ $\leq$ 1, we have cos${}^{2}{}s$ $<$ 3/4 and 4cos${}^{2}{}s$ $-$ 8cos $s$ + 3 $\leq$ 0, giving 30${}^\circ$ $<$ $s$ $\leq$ 60${}^\circ$. With two straight points the triangle angles lie in (28,29) and (75,76), certified by rational cosine bounds. These tests permit unforced straight or reflex corners. No minimum distance is imposed on nonneighbors.

Apply the odd-area and pentagon lower bounds. For stars requiring charges, pick an uncovered star and try all incident rhombi recursively. Reject if no cover fits. Check proper face meeting where 3-connectivity applies, sector intervals and hard colors. Contract color equalities with offsets modulo three. Each comparison within a component now has known cost. For the others branch on the three possible relative colors and take the minimum. A work cutoff retains only charges already forced. Reject only on a proved conflict or excess. Sealed charge lower bounds are additive over disjoint faces.

Keep the distinguished exterior. Try all its starting darts in both orientations. Number the rim first, then discover further vertices in order from rotations beginning at the predecessor or discoverer. The least complete neighbor code still determines every face including the exterior. Merging equal codes therefore loses no possible drawing. Reconstruct and check connectedness, paired darts, rotations, Euler, rim and degrees. See marked maps and joining {\footnotesize\textcolor{sea}{\mbox{[40-keys]}}}. Hashes check transcription. Graph comparisons use full keys. The raw orbit calculation {\footnotesize\textcolor{sea}{\mbox{[40-types]}}} precedes all face tests. The independent check in subsection \ref{forty}.8 works through faces and checks the resulting vertex bijections on the cycles themselves.

Write linear angle equations and strict inequalities with one alternating variable per rhombus. In particular adjacent angles on a unit polygon sum to more than 90${}^\circ$, and the upper bound 120${}^\circ$ for the sum flanking a straight point on a pentagon may be relaxed to a strict bound of 121${}^\circ$. Cancel equations and eliminate opposite coefficients in pairs using positive combinations. A contradiction is a nonzero constant equation or a derived requirement that a nonpositive constant be positive. Signed weights are checked against original rows. Limits and inconclusive answers proceed to the next test.

Put $\omega$ = exp($i{}\pi$/3). Reflect the drawing if necessary so that the listed bounded faces are counterclockwise. Orient each edge and use one complex vector for it. A reverse traversal negates it. Consecutive triangle traversals multiply by $\omega{}{}^{2}$. Opposite rhombus traversals cancel. Each face closes. Where three triangles leave a straight sector, the consecutive vectors there agree. Anchor one position. Elimination over the field of $\omega$ gives every position and edge as a sum of free unit edge directions $U{}{}_{j}$ with coefficients in that field.

The independent rank check {\footnotesize\textcolor{sea}{\mbox{[40-rank]}}} verifies these formulas by substitution in the position equations and binds each variable to an actual edge. For fixed $U$ the position matrix has full column rank already after sending $\surd$($-$3) to 13 modulo 43. A nonzero minor there is nonzero in characteristic zero, so no realization is missed. The portable checker instead eliminates directly in characteristic zero. The elementary tests {\footnotesize\textcolor{sea}{\mbox{[40-algebra]}}} rule out coincident positions, wrong fixed norms and unit edges violating the triangle or reverse triangle inequality. In the equality case the nonzero summands align, with the smaller ones reversed in the reverse inequality. Substitution can then reveal further coincidences. Expand each signed shoelace area and reject an upper bound incompatible with positivity or the odd-area bound.

For the small-piece lemma, after clearing denominators write each squared edge equation as a Laurent polynomial by replacing the conjugate of $U{}{}_{j}$ by its inverse. Multiply by monomials and combine exactly in the field of $\omega$. Each multiplier on the target is nonzero and the expansion cancels coefficient by coefficient. An identity forcing 1 = 0 or a specified position difference divided by a unit direction to vanish is impossible. The identities of subsection \ref{forty}.2 are checked by expansion.

For the last order-40 maps we can use one signed sum per map. Take squared lengths, signed areas, pentagon distance bounds and angle projections. The integer sector bounds in sixth-turns can be taken as [1,1] for a triangle, [0,3] for a rhombus and [0,6] otherwise, including the exterior. For example the squared separation of the two unit neighbors at angle $\alpha$ is 2$-$2cos $\alpha$. Thus at a pentagon with one forced straight point it is at most 3/2 at either base angle and strictly above one at each remaining off-base corner. With two forced straight points use the two exact cosines above. Bound a span between ordered rays at a vertex by summing sector bounds and subtracting the complementary span from six. Do the same for the signed turns on the positive rim, whose total is six. A turn is three minus the bounded sector sum. This allows reflex corners. For an angular difference between directed unit edges $E$,$F$ bounded by $l$,$h$ in sixth-turns with $h{}-{}l$ $<$ 6, project onto the middle ray. This works even for a span wider than a semicircle, since cosine decreases from zero to half a turn. It gives

\sbox{\eqbox}{$\displaystyle
\operatorname{Re}\big(\overline E F e^{-i(l+h)\pi/6}\big)\ge\cos\big((h-l)\pi/6\big).
$}\[\boxfit{\eqbox}\]

The endpoints here are integers. Scale the projection by 2 for even $l$+$h$ and 2/$\sqrt{3}$ otherwise. Using triangle units in shoelace areas, all these conditions become equalities or weak or strict inequalities with integer coefficients after positive scaling and clearing denominators. Each has constant, cosine and sine terms on $\theta{}{}_{ij}$ = arg(conjugate($U{}{}_{i}$)$U{}{}_{j}$). Use arbitrary signed integer multipliers on equations and nonnegative integers on inequalities. The sum and its universal upper bound take the form

\sbox{\eqbox}{$\displaystyle
0\le c+\sum_{i<j}\big(a_{ij}\cos\theta_{ij}+\sqrt3 b_{ij}\sin\theta_{ij}\big)
\le c+\sum_{i<j}\sqrt{a_{ij}^2+3b_{ij}^2}.
$}\[\boxfit{\eqbox}\]

An upper bound below zero is impossible. So is zero when a strict row has positive weight. The two exact implementations {\footnotesize\textcolor{sea}{\mbox{[40-combo]}}} verify all 829 explicit sums {\footnotesize\textcolor{sea}{\mbox{[40-signs]}}}, six needing strictness. All root bounds use integers rounded outwards. Coefficient discovery is immaterial. At perimeter 16, for instance, the first remaining map forces 7+4$c{}-$4$s$ = 0 and 3$c{}-{}s$ $>$ 0 with $c$ = cos $\theta$, $s$ = $\sqrt{3}$ sin $\theta$. Subtract to require $-$7$-{}c$+3$s$ $>$ 0, although the maximum is $-$7+$\sqrt{28}$. The worked example {\footnotesize\textcolor{sea}{\mbox{[40-combo]}}} gives the faces and vectors. An alternative interval proof {\footnotesize\textcolor{sea}{\mbox{[40-cover]}}} subdivides the continuous direction domains with certified outward bounds. Its second implementation {\footnotesize\textcolor{sea}{\mbox{[40-cover2]}}} changes coordinates and enclosures. A budget exhaustion is never a contradiction.

\Needspace{5\baselineskip}\subsection{Final comparison and conclusion}

Each real drawing would have passed the geometric necessities of the first six subsections of this section. Its true block decomposition supplies the planted sides in the induction, one allowed center and all local slot data, or a single-block representative. Its disks appear among the fillings. None of the tests in subsection \ref{forty}.7 can reject it. Thus it suffices to check that every surviving map has an exact contradiction. Here are the complete counts {\footnotesize\textcolor{sea}{\mbox{[40-final]}}}. The two transfer columns count occurrences before taking the marked-map quotient, and the three exclusion columns partition the different marked maps.

\begin{center}\small\setlength{\tabcolsep}{4.5pt}\sbox{\tabbox}{\begin{tabular}{@{}lrrrrrrrr@{}}\toprule
Rim & Single & Tree & Total & Maps & Angles & Elementary & Sums & Open\\\midrule
12 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
13 & 0 & 20 & 20 & 6 & 6 & 0 & 0 & 0\\
14 & 28 & 4,999 & 5,027 & 1,579 & 1,281 & 107 & 191 & 0\\
15 & 104 & 10,214 & 10,318 & 2,604 & 1,621 & 355 & 628 & 0\\
16 & 0 & 74 & 74 & 20 & 4 & 6 & 10 & 0\\
17 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
\midrule
Total & 132 & 15,307 & 15,439 & 4,209 & 2,912 & 468 & 829 & 0\\
\bottomrule\end{tabular}}\boxfit{\tabbox}\end{center}

Here is a hand check of the six maps at 13 {\footnotesize\textcolor{sea}{\mbox{[40-six]}}}. In each there is a pentagon $P$,$Z$,$Q$,$X$,$Y$ in order. At $Z$ three other triangles force a straight angle. $X$ and $Y$ each see two triangles and the same rhombus across XY besides this pentagon. Their pentagon angles then add to 480${}^\circ{}-$180${}^\circ$ = 300${}^\circ$. The two remaining angles at $P$,$Q$ must add to 60${}^\circ$, contradicting subsection \ref{forty}.7. The same obstruction occurs in 717 of the maps at 14 and 625 at 15. These are included in the angle column.

A second count predicts the rooted multiplicities directly from these maps. If the marked automorphism group has order a, divide the number of frames realizing the chosen single-block word by a. For a block tree use twice the sum of the incident degrees of all its centers, divided by a. These actions are free on the respective frames because an oriented starting dart and sense fix every label by connectivity. The symmetry calculation {\footnotesize\textcolor{sea}{\mbox{[40-symmetry]}}} compares the exact rooted maps, including all oriented darts. There are 119 different single-block maps and 4,090 different multiple-block maps. Exactly 527 have two centers.

The second construction {\footnotesize\textcolor{sea}{\mbox{[40-route]}}} also tests the need for the tip counts and early central tests by leaving them out. Its expanded single-block check {\footnotesize\textcolor{sea}{\mbox{[40-extras]}}} takes all 20,854,387 single-block words passing the score and cost tests. At the center it expands 46,064,068 words in range {\footnotesize\textcolor{sea}{\mbox{[40-extraC]}}}, including the two requiring nine strict points {\footnotesize\textcolor{sea}{\mbox{[40-nine]}}}. This calculation includes all 19,505,247 added single words and 37,776,110 added central words. The two routes give the same 15,439 oriented transfers and the same marked quotient. The two counts overlap completely.

Both routes use the same graph model and geometric lemmas. They share the encoding, part of the word machinery, arithmetic constants and some code. There are distinct disk and small-piece enumerations, second implementations of geometric decisions {\footnotesize\textcolor{sea}{\mbox{[40-test2]}}} and independent formula checks on the main inventories. The two source directories and the saved decision packets are indexed in Appendix $C$. The enumeration here derives its own coverage.

All possible perimeters and core types are exhausted and every final record fails. This excludes order 40 under the stated hypotheses.

\clearpage
\section{Exclusion at order 41}\label{fortyone}
The new difficulty is that the bridge and cut reductions can each yield two deficient pieces of order 20 after one vertex is set aside. We classify the equality pieces themselves and use their areas and boundary gaps. This calculation uses its own two disk recursions. Lettered notes refer to the supporting calculations in \file{notes/}. We use $H$ for the number of bounded faces of the core.
\Needspace{5\baselineskip}\subsection{Bounds for a drawing}

Measure area in units of $\sqrt{3}$/4. For a bounded face of size $s$ put $j$($s$)=$\lfloor$($s{}-$3)/2$\rfloor$. Call this the tax of the face and write $J$ for the sum over bounded faces. For a connected graph with $v$ vertices, $e$ edges and maximum degree four put $D$=4$v{}-$2$e$. In a 2-connected disk with boundary length $k$, $m$ vertices strictly inside, $f$ bounded faces and $O$ odd bounded faces, Euler'$s$ formula and counting sides give

\sbox{\eqbox}{$\displaystyle
\begin{aligned}
f&=k+m+1-D/2,\\
\sum_{\text{bounded}}(s-3)&=m-3+D/2,\\
O&=k+4-D+2J .
\end{aligned}
$}\[\boxfit{\eqbox}\]

\runin{Odd faces}Every simple polygon of odd perimeter with positive integer side lengths has area at least one. Here and below a straight joint may be merged. We give the mechanism of the polygon bound credited in Note A to Böröczky, Kertész and Makai Jr. In Euclidean units let $H$($p$,$x$) be $t{}\surd$(4$-{}t{}{}^{2}$)/4 with $t$ the distance to the nearest integer of parity $p$. For triangle sides a,$b$,$c$ and area $\Delta$ we have $H$($p$+$q$,$c$)$\leq{}H$($p$,a)+$H$($q$,$b$)+$\Delta$, adding parities modulo two.

For a degenerate triangle this follows from the triangle inequality for the parity distances and increasing concavity of $t{}\surd$(4$-{}t{}{}^{2}$) on [0,1]. At fixed $b$,$c$ the right side is concave in a between successive integers of parity $p$, restricted to the feasible interval. Indeed, with $S$=2($b{}{}^{2}$+$c{}{}^{2}$), four times $\Delta$ is the increasing concave function $\surd$($y{}{}^{2}{}-$($b{}{}^{2}{}-{}c{}{}^{2}$)${}^{2}$) of $y$=a$\surd$($S{}-$a${}^{2}$), itself concave. Minimize at the endpoints, then do the same for $b$. Apart from degeneracy this leaves integers a$\geq{}b{}\geq$1 of the required parities after reordering. Now $c$ is between a$-{}b$+$t$ and a+$b{}-{}t$ with $t$ its parity distance. At both endpoints Heron'$s$ formula gives 16$\Delta{}{}^{2}{}\geq{}t{}{}^{2}$(4$-{}t{}{}^{2}$), and concavity in $c$ proves the claim. Triangulate and add from the leaves to a root edge, using the parity of the opposite boundary chain on each subtree. All original sides cost zero at their own parity and the root is evaluated at the opposite parity. This proves the bound including for nonconvex faces.

\runin{Outer area}Along a simple $k$-step cycle combine any certified straight runs into lengths $l$. Each satisfies 2$l{}<{}k$ by strict closure. In triangle units

\sbox{\eqbox}{$\displaystyle
\mathcal A\le \sum_\ell \frac{\ell^2}{\sqrt3}\cot(\pi\ell/k)
<10^{-5}\sum_\ell U(k,\ell).
$}\[\boxfit{\eqbox}\]

Replace each chord by an outward circular arc of radius $\rho$=$l$/(2sin $x$), with $x$=$\pi{}l$/$k$. Give it duration 2$x$ and angular speed one. The signed Euclidean area increases by $\rho{}{}^{2}$($x{}-$sin $x$ cos $x$). Subtract the mean position on the resulting closed curve of period 2$\pi$. By the Fourier series without its constant term, the integral of squared distance is bounded by the integral of squared speed. Cauchy--Schwarz bounds signed area by half the latter, $\Sigma{}\rho{}{}^{2}{}x$. Subtract the increments. This proof also works for a closed path with crossings if its area is signed and the positive prescribed half-angles sum to $\pi$.

The integer $U$ is the ceiling after multiplying by 100,000, using 1.73205 for $\sqrt{3}$ and replacing tan $x$ in the denominator by $y$+$y{}{}^{3}$/3+2$y{}{}^{5}$/15+17$y{}{}^{7}$/315 for $y$=3.14159$l$/$k$. These are strict lower estimates by integration of the tangent derivative and the rational comparisons in A. Write A($k$) for the unmerged integer cap $\lfloor$(kU($k$,1)$-$1)/100000$\rfloor$. The bounds used for $k$=3,$\ldots$,20 are

\par\smallskip\begingroup\raggedright\fontsize{8.6}{11}\selectfont\ttfamily\color{ink}
\noindent 1 2 3 6 8 11 14 17 21 25 30 35 40 46 52 58 65 72\par\endgroup\smallskip

\runin{Angles}A bounded triangular face is equilateral. A simple unit quadrilateral is a convex rhombus by the two unit-circle intersections about a diagonal. Each angle lies strictly between 0${}^\circ$ and 360${}^\circ$. Vertex sums are 360${}^\circ$, bounded $s$-gon sums are 180${}^\circ$($s{}-$2) and exterior-sector sums on an $s$-cycle are 180${}^\circ$($s$+2). At adjacent corners of a face of length at least four, $\alpha$+$\beta$+max($\alpha$,$\beta$)$>$180${}^\circ$. Otherwise the two unit arms from the ends of their common side meet at positive distances at most one, by the sine rule. In particular $\alpha$+$\beta{}>$90${}^\circ$. Three incident triangles at a four-valent vertex force the remaining sector to be straight.

Two straight corners on a pentagon reduce it to a triangle of sides 2,2,1 and area $\sqrt{5}$. With one straight corner the angles at the ends of the length-two side are acute. The other two points of the reduced quadrilateral project strictly inside that side and are on the same side of its line. If $\sigma$ and $\tau$ are half the sum and half the difference of the end angles, unit length of the opposite side gives 3+4cos${}^{2}{}\sigma$=8cos $\sigma$ cos $\tau$. Hence 30${}^\circ{}<{}\sigma{}\leq$60${}^\circ$. In particular the sum \textbf{may equal} 120${}^\circ$. The strict bounds for individual angles, the two-straight case and the propagation of strict endpoints are proved in Note A.

\runin{Charges}Take unoriented edge directions modulo 180${}^\circ$, in units of 60${}^\circ$. Add one common uniform shift in [0,1), take floors and reduce modulo three. Along a positively oriented triangle successive colors differ by two. Opposite rhombus edges have equal colors. Charge one for a rhombus whose adjacent colors differ. For an angle $\beta$ in degrees its charge probability and area are

\sbox{\eqbox}{$\displaystyle
\mu(\beta)=\min(1,\beta/60,(180-\beta)/60),\qquad
R(\beta)=4\sin\beta/\sqrt3\ge2\mu(\beta).
$}\[\boxfit{\eqbox}\]

The inequality follows by the sine chords at multiples of 60${}^\circ$. Around an interior vertex of degree three or four with only triangles and rhombi, three or more triangles are impossible. One or two triangles force an incident charge in every coloring, since otherwise their increments would not close modulo three. Thus if every allowed assignment pays at least $c$ charges, area is at least $O$+2$c$, plus $\sqrt{5}{}-$1 for each pentagon with two forced straights. Bounds from disjoint face sets add under the same shift. The program contracts the compulsory color equations and branches on all three differences for a pair of free classes. Stopping early uses only the costs already forced. It also tries every possible incident rhombus to cover a required star.

\Needspace{5\baselineskip}\subsection{A small-piece lemma and the two disk inductions}

\runin{Equality lemma}In the drawing model, a connected nonsingleton of maximum degree four and $D{}\leq$4 needs at least 20 vertices. At 20, $D$=4, its simple exterior has length 12, and the four trivalent vertices are on that cycle with gaps at most six. Its area is at least 16+2$\sqrt{5}$. In particular $D{}\leq$2 requires at least 21 vertices.

Take an example of least order among such deficient pieces of order at most 20. One edge has $D$=6. A split at a cut vertex gives two smaller connected nonsingletons with deficits totaling $D$+4$\leq$8, whereas both need six. Thus there is no cut. Deleting a degree-two vertex would preserve connectivity and deficit. Deleting a trivalent vertex at $D$=2 would leave $D$=4. At $D$=0 delete a nonbridge edge to obtain the already impossible minimum-order $D$=2 case. We must therefore place four trivalent vertices, anywhere. A chord of the outer cycle gives smaller disks whose deficits total $D$+6=10, again impossible. All proper connected nonsingleton subgraphs have $D{}\geq$6, including those obtained by losing an edge on the same vertex set.

The finite test in Note $B$ tries all exterior lengths 3 through 20 and all counts $u$ of interior trivalent vertices from 0 through min(4,20$-{}k$), placing 4$-{}u$ marks on the boundary up to simultaneous rotation and reflection. It tries every order $k$+$u$ through 20. Each ordered boundary retains every filling. No mark is assumed visible. A negative result through 19 makes every possible equality case at 20 minimal and subject to the same test.

\runin{First return}A disk state specifies cyclic boundary degrees 2,3,4, the two interior counts and remaining $J$ allowance. A polygon is immediate. Otherwise, rotate a vertex of degree above two to 0. Follow the face entering along ($k{}-$1,0) until first return $j$ to the boundary through $b$ strict vertices. The forward piece along 0,$\ldots$,$j$ has degree $d{}{}_{0}{}-$1 at 0 and any $z$ from 2 to $d{}{}_{j}{}-$1 at $j$. The opposite piece has degree two at 0 and at the $b$ path vertices, and $d{}{}_{j}$+1$-{}z$ at $j$. The first piece takes the full path degrees. Enumerate all $b$, marking subsets and distributions of the other strict vertices. Identify the path alone. Forbid duplicate edges and impose chordlessness only at the specified root. The children are simple disks, since a component cut off from a child boundary would be cut off in the parent. Both have fewer faces and their face costs add.

\runin{Whole-face removal}For later disks we use Note $J$. Choose a boundary arc with endpoints of degree above two and other degrees two. Delete its edges and internal points, exposing the rest $P$ of its incident face beside the retained boundary path $Q$. The remainder is connected since $Q$ joins the ends. A cut in it must separate those ends into just two sides, as the deleted arc alone restores 2-connectivity. Thus its blocks form a chain, bridges allowed. Each joint occurs on both $P$ and $Q$ in order. Between consecutive joints the paths have disjoint interiors or are the same bridge. Enumerate each next joint, the split of its degree, and all numbers and marked subsets of new points on $P$ and in the remaining strict interiors. Decrease the original end degrees by one. A link with an end degree one is a single common edge. Every other link is again a disk. Add the exposed face cost to the child costs.

In both inductions an actual parent dictates one of these choices. Restore cyclic order and labels, giving separate children distinct new names except on the prescribed join. Smaller parts satisfy the deficit premise in each application below. The arithmetic tests follow from subsection \ref{fortyone}.1, the incident degree capacities and the presence of two ears in a nontrivial dissection without strict vertices. Full rotations, Euler counts, boundary degrees and the chord condition are checked. Recursive restrictions, including when the auxiliary domain permits a hidden mark, are detailed on $B$ and $J$. Polygon leaves do not invoke the single-face comparison discussed in subsection \ref{fortyone}.8.

\runin{Outcome for the equality lemma}The first-return calculation gives 103,634 records with multiplicities. Area, stars and color screening leave 3,354, of which 1,768 at order 20 have an interior mark. The exact tests of subsection \ref{fortyone}.7 leave 66. The Laurent certificates in Note $T$ reject 62 of them. For the four others Note $C$ assembles triangles and reduced pentagons along shared points in $\mathbb{Q}$($\sqrt{3}$,$\sqrt{5}$) and checks distinctness, distances, incidence, segment separation and signed faces. One marked type has an extra unit nonedge. The results are

\begin{center}\small\setlength{\tabcolsep}{4.5pt}\sbox{\tabbox}{\begin{tabular}{@{}lrr@{}}\toprule
Boundary degrees & Copies & Maximum gap\\\midrule
334443344444 & 1 & 6\\
334444334444 & 2 & 5\\
343444343444 & 1 & 4\\
\bottomrule\end{tabular}}\boxfit{\tabbox}\end{center}

Each has 16 triangles, two double-straight pentagons and a hexagon. Their area bound follows even on omitting the hexagon. The face words on $B$ and the placements on $C$ give explicit admissible patches. This proves the lemma.

\Needspace{5\baselineskip}\subsection{Reduction at order 41}

Suppose a drawing exists. the equality lemma gives at least 21 vertices per component, even with nesting. Thus the graph is connected. Every edge cut is even. A cut of size two would have connected nonsingleton sides with $D$=2, again requiring at least 42 vertices. A cut vertex would give a two-edge cut. At a separating pair the remaining components share at most eight outgoing edges, each needs at least four and no singleton has four distinct neighbors in that pair. Two sides with $D$=4 would require forty vertices among the remaining thirty-nine. Hence the graph is 3-connected.

Every face boundary is a simple cycle. Two closed faces meet in at most one vertex or one edge with its endpoints. Indeed, join two common vertices by arcs through the two faces. The resulting Jordan curve would separate the graph at those vertices if they were nonconsecutive on either boundary. Three shared vertices would force two common edges incident to a vertex of degree two. An exterior chord also gives a separating pair.

\runin{The rim and core}There are 82 edges and 42 bounded faces. The rim is the $k$-cycle of the unbounded face, with two spokes from each vertex to the core remaining after deletion. The core has 41$-{}k$ vertices and 82$-$3$k$ edges, so $k{}\leq$27. It is connected. To see this, split the two ends of the spokes at each rim position in cyclic order. Distinct components cannot alternate on this circle, since paths joining alternating ends would cross. If there are several components, a shortest circular interval containing all attachments of some component contains no foreign end. Otherwise all ends of a foreign component would lie in one of its gaps, giving a shorter interval. Each component has at least three distinct attachment vertices on the rim by 3-connectivity. Deleting the two rim vertices delimiting the chosen interval would separate the graph.

In positive rim order call the face at edge $j$,$j$+1 an A and the next face between the spokes at $j$+1 a $B$. Proper meeting makes these 2$k$ faces distinct. Their intervening core paths have lengths a$\geq$0 and $b{}\geq$1, giving face sizes a+3 and $b$+2. These paths give the entire core exterior walk, counting repeated visits. An A with a=0 is a triangle, called a zero A, and its core vertex is a real tip. The number of bounded core faces is the cycle rank $H$=42$-$2$k$.

\runin{Separator equality}The two traversals of a core bridge split the spokes into two intervals, both odd by degree sum. Each has at least three spokes or there is a smaller edge cut. Thus one break is on A and the other on $B$. Omit the rim vertex of the split $B$ and give each core side its wholly attached rim interval. Each piece loses one bridge edge, one spoke and two rim edges, giving $D$=4.

For a core cut after bridges are excluded, the two sides have two incident edges each, no spoke at the cut, and positive even spoke counts. Their pairs cannot alternate at the cut. Both transitions must be on the outer walk because both sides reach the rim. Hence either both breaks are on A or both are on $B$. In the first case delete the cut and give each side its intact rim interval. Two edges to the cut and two rim edges are lost per piece. This again gives $D$=4.

Both partitions divide \textbf{forty} vertices between two nonsingletons. the equality lemma forces 20+20. Each piece has connected complement reaching the outside, so all lost incidences are exterior. Their bounded regions lie inside the original rim with disjoint interiors. Each retained rim path joins consecutive trivalent ends. A singleton interval would concentrate two losses on one vertex. Both paths have length at most six. At most three further rim edges are needed, so $k{}\leq$15. But the two pieces alone require at least 32+4$\sqrt{5}{}>$40.94424 units and the strict cap is at most 40.74345. This excludes the bridge and A-cut. At a remaining cut the two visits belong to distinct $B$ paths. Several cuts can lie on the same $B$.

\runin{Rim score}The nontrivial bridgeless core has a cycle, so $k{}\leq$20. Write $p$,$q$ for the numbers of A paths of lengths $\geq$2 and 1, $r$,$t$ for the numbers of $B$ paths of lengths $\geq$3 and 1, and $\beta$ for each $B$ rim angle. In units of 60${}^\circ$ the interior rim sum is 3$k{}-$6. An A contributes 2, 3 or more than 3/2 at its two rim ends according as a=0, a=1 or a$\geq$2. A good tip has both neighboring $B$ of length at most two. At such a tip the two neighboring $\beta$ sum to more than one. This is immediate for a triangular $B$. For two rhombi subtract the angles 3$-{}\beta$ and 3$-{}\beta{}{}^\prime$ and the triangular A from six, leaving a positive core angle. For $g$ good tips,

\sbox{\eqbox}{$\displaystyle
k-p-q-2r\le g<2\sum\beta\le2k-12-2q+p,\qquad
g\ge13-3p-4r.
$}\[\boxfit{\eqbox}\]

Indeed integer rounding gives $q{}\leq{}k{}-$13+2$p$+2$r$, proving the last bound. Let $P$ count adjacencies of two $B$ rhombi across a real zero A and $M$ count any disjoint selection. Each uses a $\beta$ pair with sum greater than one. Counting the $t$ triangular angles separately, we obtain

\sbox{\eqbox}{$\displaystyle
p-2q+2(k-t)>12+\max(P,2M).
$}\[\boxfit{\eqbox}\]

Strictness follows from a used pair, an unused positive nontriangle angle or the strict large-A contribution. With $p$=0 and all $B$ triangular the rim sum is impossible.

The area credit is $C$=$\lfloor$(A($k$)$-{}k{}-$4)/2$\rfloor$, bounding $J$ plus the minimum charge. Through 8 the odd count already exceeds the cap. For 9,10,11 the credits are 0,1,3. On a bounded core face of size $s{}\geq$4 at most $s{}-$2 vertices can be real tips. Consecutive tips have triangular $B$ between them and a run of $z$ gives $z{}-$1 collinear edges, requiring 2($z{}-$1)$<{}s$. If $J{}{}_{0}$ is the core tax, at most 4$J{}{}_{0}$ tips lie on large core faces. All other good tips need charges. Each rhombus covers at most two, since an A rhombus has none and a $B$ rhombus can cover only its ends. As $p$+$r$+$J{}{}_{0}{}\leq{}J$, this gives 13$-$4$J{}\leq$2($C{}-{}J$), impossible for $J{}\leq{}C{}\leq$3.

\runin{Identifications}Now $k{}\geq$12 and $H{}\leq$18. The cycle rank of any connected subgraph of the core is at most $H$. At $D{}\leq$4 its order would be at most $H$+1$\leq$19. the equality lemma therefore gives $D{}\geq$6 on all nonsingleton connected subgraphs there. Split each core cut into two degree-two copies, one in each incident block. Give each a formal zero A, with no triangle or new spoke. Positive $B$ fragments remain on both sides. A real zero A has one vertex of degree two. A positive A has endpoint degrees three and a$-$1 fours between. After any A, real or formal, there are $b{}-$1 fours before the next A. An A together with this following $B$ path forms a slot.

For $u$ slots, $f$ bounded faces and $i$ strict interior vertices of a block, every strict degree is four. Thus $D$=2$u$, $u{}\geq$3, $v$=$u$+$f{}-$1 and $i$+$\Sigma$(a+$b{}-$1)=$f{}-$1 locally. In particular $i$ ranges from 0 to $f{}-$1. Chords are allowed even when $i$=0. A block with $f$=2 is impossible. One spare unit would give either an isolated interior point among twos, a lone four requiring a loop or a cut, or consecutive threes requiring a duplicate edge. With $m$ blocks the identities are

\sbox{\eqbox}{$\displaystyle
\sum(u-2)=k-2,\quad\sum f=H,\quad\sum(v-1)=40-k,\qquad
E=\sum_{\rm full}(a+b-1)=H+m-2-\sum i .
$}\[\boxfit{\eqbox}\]

Exactly $m{}-$1 pairs of copies are identified. The walk has 41$-{}k{}-{}\Sigma{}i$+$m{}-$1 steps. There are no other repeated names on it. $B$ fragments concatenate in their contour order and each join removes two formal slots. The tree has $m{}\leq$min($k{}-$2,$H$).

\runin{Upper endpoint}Each excess step contributes at most two to the left side of the strict score. For $k{}\geq$19, 2$E{}\leq$4$H{}-$4$\leq$12. At 18 we have $H$=6, requiring at least three blocks. Five would require $f$=2. With three or four all but one are polygons. A polygonal leaf is triangular since all but one of its vertices are real tips. Its two true tips each see three triangles, so the two distinct flanking $B$ have $b{}\geq$3. This wastes at least two steps beyond the score at $b$=2 and gives 2($E{}-$2)$\leq$12.

With six polygons, $E{}\leq$10. For at least three leaves the disjoint pairs of true tips have at least one more distinct flank than the number of leaves, since their pairs cannot fill the rim. For two leaves the block tree is a path. Either the four flanks differ or one shared flank crosses five cuts and has $b{}\geq$6. In every case four steps are wasted, contradicting the score. Note $D$ gives the full reduction and scalar checks.

\begin{center}\small\setlength{\tabcolsep}{4.5pt}\sbox{\tabbox}{\begin{tabular}{@{}lrrrrrr@{}}\toprule
$k$ & Core order & $H$ & $C$ & Max. $m$ & One block, $i$ & Max. side weight\\\midrule
12 & 29 & 18 & 4 & 10 & 0--17 & 14\\
13 & 28 & 16 & 6 & 11 & 0--15 & 13\\
14 & 27 & 14 & 8 & 12 & 0--13 & 13\\
15 & 26 & 12 & 10 & 12 & 0--11 & 12\\
16 & 25 & 10 & 13 & 10 & 0--9 & 12\\
17 & 24 & 8 & 15 & 8 & 0--7 & 11\\
\bottomrule\end{tabular}}\boxfit{\tabbox}\end{center}

\Needspace{5\baselineskip}\subsection{Whole sides of a cut}

\runin{Four-edge cuts}The next step justifies the deficit condition even on subdisks containing original rim vertices. A four-edge cut between nonsingletons has connected sides of sizes 20 and 21 by the equality lemma. Both must meet the rim by the core rank bound. They occupy single rim intervals by nonalternation. Each lies outside the other. The side of order 21 is 2-connected. Splitting at a cut gives deficits totaling eight, yet one piece has order at most 11 and the other at most 20, requiring at least 6+4.

At $k{}\leq$13 the side of order 21 needs at least ten units. A degree-two deletion or an exterior chord split gives a piece of order 20 with $D{}\leq$4, enough alone. Otherwise its chordless exterior of length $s$ gives $O$=$s$+2$J$. For $s{}\leq$5 this already exceeds the cap. For 6$\leq{}s{}\leq$9 it needs at least $s$+2 units. If $J$=0 every triangle meets a strict vertex by chordlessness, forcing a charge, and $J{}\geq$1 suffices directly. The cap excludes 6 and 7. Thus the two sides together need at least 26+2$\sqrt{5}{}>$30.452, exceeding even the regular 13-gon.

For 14$\leq{}k{}\leq$17 a degree-two deletion on the larger side would give two disjoint pieces of order 20, each with connected complement reaching the rim. The gap-six argument of subsection \ref{fortyone}.3 excludes this. Otherwise all four defects are trivalent, on the exterior. A proper nonsingleton connected subgraph has $D{}\geq$6, since removing one vertex loses at least three edges, and orders through 19 use the equality lemma. So there is no exterior chord. Internal points of its original rim interval cannot have lost an edge into the unbounded face through the original exterior sector. That interval therefore gives a gap of length at least $k{}-$2$-$6$\geq$6. Its full exterior $s$ satisfies 9$\leq{}s{}\leq$14 by the other three gaps and 2$s{}-$4$\leq$4(21$-{}s$). The whole-face recursion on the 80 boundary classes with such a gap (1,3,7,13,22,34 respectively) gives 744 records, all excluded by subsection \ref{fortyone}.7. The job counts by $s$ are in Note AA.

Consequently every connected subgraph on 2 through 39 vertices has deficit at least six. Otherwise its induced vertex set gives an edge cut of at most four between nonsingletons. The small-perimeter proof of this fact in Note $Y$ does not rely on the later arm tests.

\runin{One global center}Give each block weight $v{}-$1=$u$+$f{}-$2. Move to a neighbor if its side exceeds half the total 40$-{}k$. One cannot go straight back, so the process ends at a central block. A half split permits either center, and equality is included. For every cut choose the side away from this common center. Write $w$ for its weight and $h$=1+$\Sigma$($u{}-$2) for its true A slots. Then 2$\leq{}h{}\leq$min($w$,$k{}-$2), $w$=$h{}-$1+$\Sigma{}f$ and $w{}\leq{}\lfloor$(40$-{}k$)/2$\rfloor$.

The part of each of the two $B$ paths from the cut to the first spoke on the chosen side is an arm. Let their lengths be $l$,$r{}{}^\prime{}\geq$1. The two $B$ faces have opposite sectors at the cut and meet only there. The arms, two end spokes and the $h$-edge rim interval close a simple cycle around the entire chosen side. Its disk has $n$=$w$+$h$+2 vertices, exterior length $s$=$h$+2+$l$+$r{}{}^\prime$, and $w{}-{}l{}-{}r{}{}^\prime$ strict vertices. The only twos are at 0,$l$+1,$l$+1+$h$ starting at the cut. Every other degree is four. These statements include nested cuts. See Note $F$ for the contour argument.

\runin{Arm lemma}If a $B$ of length two passes through a cut, its arm on the chosen side has length one, and the other arm on that side has length at least three. At 12 and 13 put the first arm first by reflecting the whole disk. To disprove the assertion one would need $r{}{}^\prime$=1 or 2 with $w$=2,$\ldots$,14, 2$\leq{}h{}\leq$min($w$,11), $h{}\leq$10 when $w$=14, and $w{}-$1$-{}r{}{}^\prime{}\geq$0. These are the 167 prescriptions of $Y$. No outer chord prohibition is imposed. Of 14,164 whole-face records, the geometric tests leave five.

One is a real disk. Subdivide an equilateral triangle of side two by joining its side midpoints. At the middle point of the two-edge stretch from cut to rim, the three sealed triangles force a straight corner of the intended rhombus, impossible. The other four have $w$=14, hence $k$=12 and credit four. Their second arm has length two, so the completed other $B$ has length at least three and costs one more unit of $J$. One disk already has $J$=4. Each of the other three has $J$=3 and a fully surrounded vertex forcing a charge. $Y$ lists all five face words and witnesses. At 14 through 17 the arm assertion follows from the retained side lists in subsection \ref{fortyone}.6 before it is used for any center test.

\Needspace{5\baselineskip}\subsection{Rims of length 12 and 13}

We use the area refinements of Note $W$ and the cut count of Note $X$. These arguments include a single block. Mark a cut incident with a $B$ of length two and assign its mark to the other $B$. By the arm lemma no cut meets two paths of length two. On all paths of length $b{}\geq$3, crossings plus assigned marks total 2($m{}-$1).

A $B$ path follows a simple path of blocks. Repeating a tree edge would repeat a cut on one face. Along this path the direction relative to the common center switches at most once, first toward and then away from it. Number the internal positions 1,$\ldots$,$b{}-$1. For some integer $t{}{}_{0}$ between 0 and $b{}-$1 the chosen side at a crossing contains the left endpoint if the position is at most $t{}{}_{0}$ and the right endpoint otherwise. Marks must be at least three steps from the chosen end. Thus there are at most max(0,$t{}{}_{0}{}-$2)+max(0,$b{}-$3$-{}t{}{}_{0}$)$\leq{}b{}-$3 marks in addition to at most $b{}-$1 crossings. Summing gives $m{}-$1$\leq{}\Sigma$($b{}-$2), with the sum over paths of length $b{}\geq$3.

\runin{Refined tip bound}Let $c$=$\Sigma{}\lfloor$a/2$\rfloor$+$\Sigma{}\lfloor$($b{}-$1)/2$\rfloor$ be the tax of the 2$k$ ring faces, so $c{}\geq{}p$+$r$. On a large core face, two runs of good tips cannot be separated by a single vertex. Both incident edges there would lie also on the block exterior, forcing degree two in that block. A real tip would itself be good. A cut copy would meet two length-two $B$ paths, forbidden. Thus with several runs at most $s{}-$4 good tips occur. In one run strict closure leaves only one possible excess over 2$j$($s$), three consecutive good tips on a pentagon or hexagon.

In that triple the middle tip is straight. Both flanking $B$ are rhombi since another triangular $B$ would force a straight chain of length three. The end angles on the core face are 60${}^\circ$ plus their respective rim $\beta$ angles. On a pentagon their sum violates subsection \ref{fortyone}.1. On a hexagon the area exceeds two, even with an inward bend. For detail, put $x$=cos $\sigma$, $y$=sin $\sigma$ for the half-sum $\sigma$ of those end angles and $N$=2cos $\tau{}-{}x$ for their half-difference $\tau$. The chord closing the length-two base with its two neighboring edges has length at most two. If $\alpha$ and $\gamma$ are the two end angles, expansion gives cos $\alpha$+cos $\gamma{}\geq{}x{}{}^{2}$. Each angle is between 60${}^\circ$ and 240${}^\circ$, so neither cosine can be at most $-$1/2. Both angles are below 120${}^\circ$, and 60${}^\circ{}<{}\sigma{}\leq$90${}^\circ$. Now $\vert{}\tau{}\vert{}\leq{}\sigma{}-$60${}^\circ$ gives $N{}\geq{}\sqrt{3}{}y$. The quadrilateral closed by this chord has signed Euclidean area yN. The triangle on the closing chord can reduce this by at most $\surd$((1$-$xN)xN). Since (yN$-{}\sqrt{3}$/2)${}^{2}{}-$(1$-$xN)xN$\geq$3/4$-{}\sqrt{3}$xy$>$0 and yN$>{}\sqrt{3}$/2, the area claim follows. $W$ derives these chord formulas.

Each exceptional hexagon can thus pay one extra credit. Each good tip on a triangle or rhombus of the core needs an incident charge outside the A rhombi, with at most two such tips per charge. With $h$ exceptional hexagons and $N{}{}^\prime$ charged rhombi outside A, this gives $g{}\leq$2($J{}{}_{0}$+$h$+$N{}{}^\prime$) for each shift. Round up $g$/2 \textbf{before} averaging over the common shift. Put $D{}{}_{0}$=2$c$+2$\lceil{}g$/2$\rceil{}\geq{}k$+$p{}-{}q$. With $\varepsilon$ the smaller angle of each A rhombus, we have

\sbox{\eqbox}{$\displaystyle
\mathcal A\ge k+4+D_0+
\sum_{A\text{ rhombi}}R(\epsilon)
+\sum_{B\text{ rhombi}}(R(\beta)-2\mu(\beta)).
$}\[\boxfit{\eqbox}\]

The sum $E$ is at least $q$+2$p$+$k{}-{}t$+$\Sigma$($b{}-$2), with that sum again over $b{}\geq$3. The crossing bound absorbs the $m{}-$1 extra steps in $E$, giving $q$+2$p$+$k{}-{}t{}\leq$41$-$2$k$. The score gives 2$t$+2$q{}<$2$k{}-$12+$p$. Eliminate $t$ to get 4$q$+3$p{}<$70$-$4$k$. Since $D{}{}_{0}$ is even and $D{}{}_{0}{}\leq$2$C$, only the following pairs survive.

\begin{center}\small\setlength{\tabcolsep}{4.5pt}\sbox{\tabbox}{\begin{tabular}{@{}lrrr@{}}\toprule
$k$ & $p$ & $q$ & Lower bound for $D{}{}_{0}$\\\midrule
12 & 0 & 4, 5 & 8\\
13 & 0 & 1, 2 & 12\\
13 & 0 & 3, 4 & 10\\
13 & 1 & 2, 3 & 12\\
\bottomrule\end{tabular}}\boxfit{\tabbox}\end{center}

\runin{Turn losses}Use degrees for turns, write $\psi$=360${}^\circ$/$k$ and $\lambda$=2/($\sqrt{3}$ sin $\psi$). Replacing two consecutive edges by their chord and giving it half-angle 2$\pi$/$k$ in subsection \ref{fortyone}.1 deducts $L$($v$)=$\lambda$(1$-$cos($v{}-{}\psi$)) from the regular area $k$ cot($\pi$/$k$)/$\sqrt{3}$, where $v$ is the signed exterior turn. For a three-edge group let $K$=cot(3$\pi$/$k$), $B$($x$)=$K$(1$-$cos $x$)$-$sin $x$. The loss is

\sbox{\eqbox}{$\displaystyle
L_3+\frac{2}{\sqrt3}(B(v)+B(w)+B(v+w)),\qquad
L_3=\frac{3\cot(\pi/k)-9K}{\sqrt3}.
$}\[\boxfit{\eqbox}\]

Both formulas follow by expanding the squared chord length and signed area closed by the reversed chord. Add losses only on edge-disjoint groups. Direct each A rhombus toward its larger rim angle, breaking a square tie either way. At its head $v$=$\varepsilon$ minus the sum of the other A and $B$ sectors. Throughout, $-$180${}^\circ{}<{}v{}<$180${}^\circ$.

\textbf{At 12} the remaining budget after subtracting 24 is 8$\sqrt{3}{}-$12$<$4/$\sqrt{3}$. Follow arrows in a run until one points at a triangular A or two arrows share a head. At that head $v{}\leq{}\varepsilon{}-$60${}^\circ$, so cos($v{}-$30${}^\circ$)$\leq$sin $\varepsilon$. Then $R$($\varepsilon$)+$L$($v$)$\geq$4/$\sqrt{3}$, a contradiction.

\textbf{At 13 with $D{}{}_{0}{}\geq$12} the regular area is below 30.452, leaving less than 1.452. Each $\varepsilon{}<$40${}^\circ$. At the head the two other sectors must total less than 45${}^\circ$, since $R$($\varepsilon$)+$L$($\varepsilon{}-$45${}^\circ$)$>$1.452 and greater sector sums only worsen this lower bound on the allowed interval. Thus no shared head and no arrow into a triangular A are possible. A chain must end at a large A. Hence $p$=1, and only one end of that A can receive an arrow since its two rim sectors sum to more than 90${}^\circ$. All $q{}\geq$2 arrows are in one chain.

Two consecutive arrows give three positive A edges. Their two areas plus the three-edge loss exceed 1.16. Indeed their turns lie in ($-$45${}^\circ$,40${}^\circ$) and are at most their smaller angles. The sine sum in the loss is at most twice the sum of the sines of these angles, and $L{}{}_{3}{}>$1.16. At least 13$-$($p$+$q$+1)$-{}r{}\geq$3 $B$ of length one or two lie between two zero A, since $r{}\leq$6$-{}p$. Choose two nonadjacent ones. Their edge pairs are disjoint from the three positive edges. Each adds more than 0.15, by $L$(0) for a triangle or $L$(60${}^\circ{}-{}\beta$)+$R$($\beta$)$-$2$\mu$($\beta$) for a rhombus. The total exceeds 1.46. $W$ proves the numerical inequalities by elementary bounds and gives the rational interval checks used by the driver.

\textbf{At 13 with $p$=0 and $q$=3 or 4} the budget is less than 3.452. Every turn exceeds $-$90${}^\circ$ or its loss alone exceeds this budget. Shared heads are impossible. With $\varepsilon{}{}_{1}$+$\varepsilon{}{}_{2}$=$s$ at such a head we would have $s{}>$90${}^\circ$, $v{}\leq{}s{}-$180${}^\circ$, and by concavity of sine at fixed sum the two areas plus $L$($v$) are at least (4/$\sqrt{3}$)(1$-$cos $s$)+$\lambda$(1+cos($s{}-{}\psi$))$\geq$4/$\sqrt{3}$+$\lambda$.

There is a head pointing at a triangular A. Each such terminal head costs at least two including its pair loss. For $\varepsilon{}\geq$60${}^\circ$ use its area. For $\varepsilon{}<$60${}^\circ$ use $v{}\leq{}\varepsilon{}-$60${}^\circ$ and expand $R$($\varepsilon$)+$L$($\varepsilon{}-$60${}^\circ$). The constant is $\lambda{}>$2.48 and the cosine and sine coefficients exceed $-$0.11 and $-$0.18. Thus two nonadjacent terminal heads are impossible. There must be adjacent terminal heads or two successive arrows leading to a terminal head.

With $v$ at the terminal and $w$ at its neighbor, two of the entries $v$,$w$,$v$+$w$ are respectively at most $\varepsilon{}{}_{1}{}-$60${}^\circ$, $\varepsilon{}{}_{2}{}-$60${}^\circ$. For two terminals use $v$,$w$. In a chain use $v$,$v$+$w$ since $w{}\leq{}\varepsilon{}{}_{2}{}-{}\varepsilon{}{}_{1}$. Both exceed $-$180${}^\circ$. For either such $d$, $B$($d$)$\geq{}B$($\varepsilon{}-$60${}^\circ$) and 2sin $\varepsilon$+$B$($\varepsilon{}-$60${}^\circ$)$>$1.41. The third $B$ is greater than $-$0.4. These bounds follow from 1.12$<{}K{}<$1.14, monotonicity on [$-$90${}^\circ$,30${}^\circ$] and concavity on [$-$180${}^\circ$,$-$90${}^\circ$], as detailed in $X$. Adding the two areas to the three-edge loss gives more than 1.16+(2/$\sqrt{3}$)(2$\cdot$1.41$-$0.4)$>$3.452. This excludes the remaining cases.

\Needspace{5\baselineskip}\subsection{Complete enumeration at 14 through 17}

The generator in Note~Z takes sides directly, without reconstructing their internal block trees. For the union of these lengths start with every $w$=2,$\ldots$,13, every $h$=2,$\ldots$,min($w$,12) and both positive arm lengths in every order with sum at most $w$. The number of prescriptions is \(\sum_{w=2}^{13}(\min(w,12)-1)w(w-1)/2=3{,}289\). Their order is at most 27. Apply whole-face removal with the degrees of subsection \ref{fortyone}.4 and chords allowed. Here 2$J{}\leq{}w{}-{}l{}-{}r{}{}^\prime$, so the programmed cap of 20 is slack. The result is 15,148 disks before assignment to eligible $k$.

\runin{Read each side back}Rotate a face meeting two rim vertices to their directed consecutive pair, then reverse its remaining path to recover A. A face meeting one rim vertex gives the reversed $B$ path. Others are core faces. The missing paths are the two arms. Check endpoints, vertex names, exterior steps incident to core faces, and the number of blocks by repeated walk visits. For each possible $k$ retain the weight and face restrictions of subsection \ref{fortyone}.4, with at least one block to come. On this disk use proper meeting among genuine faces, angle, area, charge and star tests. The side fee is its sealed $J$ plus a lower bound on its charges. For the two unclosed $B$ faces budget at least one further step on each arm. A run of $z$ forced straight corners requires final $B$ length at least 2$z$+1 by strict closure. Count the prospective $B$ costs only once when completed. Sealed losses on the original rim can be deducted because a length-two-or-longer $B$ breaks a straight run.

Apply subsection \ref{fortyone}.7 to each side, also testing for a verified linear contradiction in the sector angles. Every failure to find a contradiction passes forward. The complete side counts under the corresponding $k$ restrictions and the retained counts respectively are 13,287 and 232 at 14, 3,079 and 91 at 15, 2,907 and 87 at 16, and 493 and 30 at 17. In these lists no arm pair is 1,2 or 2,1. The only 1,1 type is the triangular leaf with a forced straight at each arm end, preventing a $B$ rhombus. This supplies the arm lemma at these lengths. The same argument applies to any descendant side because its own weight obeys the inclusive half bound.

\runin{Build the center}Try each $f$=1,$\ldots$,$H$ except 2. At $f$=$H$ use a bare center with $u$=$k$. Otherwise try $u$=3,$\ldots$,$k{}-$1 and scan the $u$ ordered slots, rotating one occupied slot to zero. Each chosen child of parameters $w$,$h$ contributes $h{}-$1 slots and $w$+1$-{}h$ faces. Try every actual child and allow empty later slots, attaining totals $k{}-{}u$ and $H{}-{}f$. Both increments are positive. There is no condition requiring a free slot. In decreasing slot order identify just the cut labels, append the first arm to the preceding $B$, insert all true child slots in order and append the old outgoing $B$ to the last arm. Only the repeated cut at each join is omitted from the concatenated path. This includes adjacent occupied slots, continuation across the origin and both half-weight centers.

At an occupied slot the local a is zero. Enumerate all other a$\geq$0 and local $b{}\geq$1 subject to the composition in subsection \ref{fortyone}.3 and the two arm requirements on full $B$ lengths. Every unused unit becomes one strict interior vertex. In a bare center keep a greatest cyclic reading of 32(a+$b{}-$1)+a under rotations and reflection. Reflection pairs each A with the $B$ that \textbf{preceded} it. Keep all fillings of ties. With children there is no additional dihedral reduction.

\runin{Necessary tests before filling}The complete score in subsection \ref{fortyone}.3 uses the full number of eligible adjacencies and a maximum set of disjoint pairs, found by including or omitting the wrap pair and matching a path greedily from its end. A prefix deducts only disjoint pairs already fixed. With $e$ additional steps let $z$ be the smaller of $e$ and the number of remaining $B$ that start at length one. The extra score cannot exceed 2$z$+$\lfloor$($e{}-{}z$)/2$\rfloor$. A $B$ gains two only on first becoming nontriangular. A positive A gains at most one and needs at least two steps to gain it. The full prefix rules and the separate payments for child and central faces are given in Note $Z$.

Use the merged area credit $C{}{}^\prime$ on completion of the rim. The bound in subsection \ref{fortyone}.5 requires $c$+$\lceil{}g$/2$\rceil{}\leq{}C{}{}^\prime$. Separately remove child fees and unpaid ring taxes from $C{}{}^\prime$ to obtain a cap on central tax. If $t{}{}^\prime$ known good tips are central, that balance must also be at least $\lceil{}t{}{}^\prime$/2$\rceil$, since the covering faces for these tips are outside the sealed sides. These are separate tests. When $c$+$\lceil{}g$/2$\rceil$=$C$ before merging, less than two units remain for A areas and turn losses. At an arrow head another sector of at least 60${}^\circ$ would cost at least 2+$\lambda$(1$-$cos $\psi$)$>$2 including the A area and pair loss, by the calculation in Note $Z$. Heads must be distinct and lie between positive A with a nontriangular $B$. Require enough such positions.

Temporarily replace the center interior, including its chords, by its boundary polygon. This is a genuine subgraph of any solution. A central boundary degree $d$ becomes 6$-{}d$ in it. Check angles and rotations, with proper meeting and the price test confined to genuine bounded faces. Remove the temporary polygon and fill the central boundary by the whole-face induction, including chords, at the chosen strict count and tax allowance. Check star capacity and apply the full tests of Note $E$, with the double-straight pentagon adjustment in the final area budget. All identifications are now prescribed. There is no identification by coordinate proximity.

\begin{center}\small\setlength{\tabcolsep}{4.5pt}\sbox{\tabbox}{\begin{tabular}{@{}lrrrrrrr@{}}\toprule
$k$ & Profiles & Words & Disk calls & Fillings & Full tests & Raw & Marked\\\midrule
14 & 66,026 & 19,846,673 & 3,180,294 & 83,685,729 & 812,496 & 4,261 & 1,765\\
15 & 25,233 & 2,533,560 & 865,935 & 8,469,923 & 2,135,189 & 12,315 & 5,152\\
16 & 12,011 & 77,614 & 23,367 & 113,451 & 60,944 & 133 & 65\\
17 & 3,139 & 202 & 8 & 64 & 64 & 0 & 0\\
\midrule
All & 106,409 & 22,458,049 & 4,069,604 & 92,269,167 & 3,008,693 & 16,709 & 6,982\\
\bottomrule\end{tabular}}\boxfit{\tabbox}\end{center}

Of the fillings 89,260,474 fail the preliminary star check. The full tests give 188,871 first failures of area, 580,968 of stars, zero of proper meeting, 2,143,933 of angle bounds and 78,212 of compulsory charge. The surviving records are checked against the full cyclic order of edges around every vertex. To compare maps, start a discovery queue with all rim vertices in order. At each vertex read its rotation from its predecessor or discoverer, naming unvisited neighbors in order. Minimize over rim starts and a simultaneous reversal of all rotations. The code reconstructs the map with its unbounded face distinguished. No other outer choice or independent local flip is factored out. Note $G$ gives the construction.

\Needspace{5\baselineskip}\subsection{Exact rejection of a marked map}

Set $p{}{}_{0}$=0 and $\omega$=(1+$i{}\sqrt{3}$)/2. For a positive triangle abc impose $p$\_$c$=$p$\_a+$\omega$($p$\_$b{}-{}p$\_a), for a quadrilateral impose $p$\_a+$p$\_$c$=$p$\_$b$+$p$\_$d$, and at a forced straight corner impose the midpoint relation. Eliminate symbols over $\mathbb{Q}$($\omega$). Select actual oriented unit-edge differences as parameters $X{}{}_{1}$,$\ldots$,$X$\_$d$, using connectivity to express every position as a linear form divided by a common $D{}{}^\prime{}>$0. The checker \file{check41.py} gives explicit substitutions. The driver checks edge integration, vertex equations and rank separately. If two expressions are equal, distinctness fails.

For every pair $i{}<{}j$ put conjugate($X{}{}_{i}$)$X{}{}_{j}$=$C{}{}_{ij}$+iS${}_{ij}$/$\sqrt{3}$. Each pair lies in the closed hexagon $\vert{}C{}\vert{}\leq$1, $\vert{}C{}\pm{}S{}\vert{}\leq$2 by projection. Relax different pairs independently. Squared edge lengths and signed face areas are linear in these variables. For coefficient a+$b{}\omega$ the doubled real part of its product with the displayed pair is (2a+$b$)$C{}-$bS. Further rows use projections on unit directions and lower bounds on rotated projections of pairs of face edges. To obtain the latter bound, propagate intervals on sectors in units of 60${}^\circ$ and sum turns between two edges, also constraining the complementary sum. The lifted total turn is 6 on a bounded face and $-$6 outside. For a resulting interval of width $h{}<$6 the projection on its bisector is at least cos($\pi{}h$/6). Notes S and T together with \file{check41.py} give both signs, the odd-width factors and the exact row order. The angles of the drawing are continuous.

All necessary rows are normalized to be nonnegative, with both signs for equations. A negative constant suffices. Clip each pair hexagon by every one-pair inequality. A nonempty clipped polygon, even a segment or point, has a vertex among the intersections of nonparallel active lines. Test these using integer homogeneous coordinates. For any row, or any positive integer combination of rows, sum the separate exact maxima on these polygons and the constant. A strictly negative result is impossible. Missing a combination proves nothing. The separate angular test used on some side disks instead combines exact sector equations and strict inequalities, tracking whether a strict premise has positive weight.

For the 66 small handoffs of subsection \ref{fortyone}.2, conjugation of a unit variable is reciprocation. Multiply the Laurent edge equations by monomials of exponent sum zero and absolute exponent sum at most four. The checked identities express a nonzero scalar, a scaled vertex difference or a product of two such differences as a linear combination, clearing nonzero monomial factors. Every coefficient is verified by multiplication back. The targets cannot vanish on distinct points. There were 42 scalar, 17 difference and three product identities. The degree bound need not be complete since the other four records were checked by placement.

\begin{center}\small\setlength{\tabcolsep}{4.5pt}\sbox{\tabbox}{\begin{tabular}{@{}lrrrrrr@{}}\toprule
$k$ & Coincidences & Negative constant & Empty polygon & One row & Integer sum & Open\\\midrule
14 & 739 & 76 & 63 & 618 & 269 & 0\\
15 & 1,845 & 581 & 677 & 1,355 & 694 & 0\\
16 & 20 & 22 & 14 & 7 & 2 & 0\\
17 & 0 & 0 & 0 & 0 & 0 & 0\\
\midrule
All & 2,604 & 679 & 754 & 1,980 & 965 & 0\\
\bottomrule\end{tabular}}\boxfit{\tabbox}\end{center}

Thus no marked drawing survives subsection \ref{fortyone}.6. Subsections \ref{fortyone}.3 and \ref{fortyone}.5 exclude all other exterior lengths and the component argument covers disconnected drawings. This excludes order 41.

\subsection{Domain of the check}
For these 6,982 maps the lists obtained from the generator agree byte for byte with the data reconstructed by \file{check41.py}. The comparison routine in \file{edge.py} identifies the exterior by list equality in one step. When a disk consists of one polygon, a bounded list identical to the rim could suppress a triangle or rhombus equation and trigger a rank failure. Every disk submitted to this comparison has more than one bounded face. The recursion handles a single polygon by its own base case. The argument uses the comparison only on its audited domain.

\clearpage
\section{Exclusion at order 42}\label{fortytwo}
Suppose that a drawing of order 42 exists. We need to rule out both a balanced separation and a cut with unequal sides. After these steps the side search can use the deficit bound on connected subgraphs of orders 2 through 40. At the last stage we must match every unresolved ordinary decision to an exact residual proof.

\runin{Local numbering}
Parts 01 and 02 give the reductions. Part 03 supplies the disk and geometric tests used in Part 02. Parts 04--06 treat the core, the low perimeters and the central enumeration. Part 07 gives the exact certificates. Part 08 reconciles the counts. Suffixes such as 04b denote accompanying notes. The local rank $H$ of the core in Part 04 equals the quantity $r$ in Part 01. In Part 01 the letters $E$ and $M$ denote the edge and intervening faces later called $A$ and $B$.
\Needspace{5\baselineskip}\subsection*{01.1\enspace Separators without a minimality assumption}

Take each component alone in its inherited drawing. All cuts are even by summing degrees. There is no bridge. In a disconnected example some component has at most 21 vertices, with equality possible only for two 21$s$. A connected graph with a cut of two edges has a connected shore of size at most 21, again retaining equality. Both shores are connected since each component on either side needs at least two cut edges. The shore has degree deficit $D$ = $\Sigma$(4 $-$ degree) = 2, including the case of coincident cut endpoints. A cut vertex gives a two-edge cut by counting its incident edges at the pieces.

Once these cases have been excluded, deletion of a separating pair $u$,$v$ leaves exactly two pieces. Each has at least four edges to the pair and the pair supplies at most eight. Hence uv is absent and each receives exactly four. Each meets both vertices since neither is a cut vertex. The smaller piece has at most 20 vertices, retaining the tie 20 + 20. On adjoining the pair to that piece one gets an embedded graph of order at most 22 with $D$ = 4, distributed as 1 + 3 or 2 + 2 at the pair. The other piece sits in one face with both attachment vertices on its frontier. This face need not be unbounded. Equivalently the piece alone has $D$ = 4 and at most 20 vertices. A singleton cannot have four edges to a pair in a simple graph.

\Needspace{5\baselineskip}\subsection*{01.2\enspace Independent boundary count}

For a 2-connected plane piece of order $n$ with $D$ missing degrees and outer length $p$, Euler gives $n$ + 1 $-$ $D$/2 bounded faces. Summing lengths gives $T$ = $p$ + 4 $-$ $D$ + $\Sigma$($k$ $-$ 4) over bounded $k$-gons of length at least five, where $T$ counts triangles. Equivalently $\Sigma$($k$ $-$ 3) over bounded faces equals $n$ $-$ $p$ $-$ 3 + $D$/2. All triangles are unit equilateral. A simple unit quadrilateral is a strictly convex rhombus by intersecting the two unit circles at the ends of a diagonal. Neither conclusion requires any condition on nonedges.

Measure angles in units of 60 degrees. If the sum of missing degrees on the boundary is $d$, the bounded sectors there number 3$p$ $-$ $d$. They sum to 3$p$ $-$ 6. The total gain $\Sigma$(1 $-$ angle) must therefore equal 6 $-$ $d$. Reflex and straight angles enter with their actual signs.

Suppose now that the exterior is chordless, every boundary vertex has at least one spoke to the interior, and each bounded face meets the boundary in at most a single vertex or a single edge with endpoints. These hypotheses hold in the 3-connected case. Indeed a chord separates the two arcs, and an arc through an open face between nonadjacent shared vertices separates the two boundary paths upon deletion of its ends. A shared adjacent pair without the edge on that face would similarly isolate the sector between the edge and the arc if nonempty. The sector is nonempty in that case by the local edge order. Three pairwise adjacent exterior vertices would require a triangular exterior, and two faces using that full triangle would leave no spokes.

Label the $p$ edge faces $E$ and the $p$ $-$ $d$ faces $M$ between spokes. An $E$ triangle gives zero gain, an $E$ rhombus gives $-$1, any longer $E$ gives less than 2, and an $M$ gives less than 1 or zero for a triangle. In fact a longer $E$ gives less than 1/2. If the two adjacent interior angles in degrees sum to $S$ $\leq$ 90, the adjacent sides traced from the base endpoints intersect at distances sin($\alpha$)/sin($S$) and sin($\beta$)/sin($S$), both strictly less than 1. This violates simplicity. Thus for $d$ $<$ 6 at least 7 $-$ $d$ distinct nontriangular faces are needed, and more if there are $E$ rhombi. This bound does not require all $M$ to be rhombi.

\Needspace{5\baselineskip}\subsection*{01.3\enspace The remaining graph after stripping the exterior}

Under the preceding boundary hypotheses the 2$p$ $-$ $d$ spokes run in cyclic order. Consecutive ends in the remaining graph $H$ are joined along $E$ by $k$ $-$ 3 edges or along $M$ by $k$ $-$ 2 edges. This tour reaches every spoke and connects $H$, since every component has a spoke. It traces its outer walk including both sides of any bridge. Put $g$ = $\Sigma$($k$ $-$ 3) over $E$ and $M$. Then $h$ = $p$ $-$ $d$ + $g$ is the outer walk length. If $D$ = $d$, $H$ has $n$ $-$ $p$ vertices, 2$n$ $-$ 3$p$ + $d$/2 edges and $r$ = $n$ $-$ 2$p$ + 1 + $d$/2 bounded faces. Counting lengths gives $h$ = $n$ $-$ 3 $-$ $d$/2 $-$ $\Sigma$($k$ $-$ 3) over the $r$ remaining faces.

At order 42 with 3-connectivity this gives $r$ = 43 $-$ 2$p$, $p$ $\leq$ 21, $p$ + 7 $\leq$ $h$ $\leq$ 39. An $H$ leaf would have three spokes consecutive at that leaf. Each of the two intervening sectors must have zero $H$ path length and hence be $E$ triangles. Two successive $E$ sectors are impossible with two spokes at every boundary vertex. Thus $H$ has minimum degree at least two. A repeated visit to an $H$ vertex, a bridge in $H$ or a tied split of $H$ has not been discarded.

\Needspace{5\baselineskip}\subsection*{02.1\enspace Deficit search through twenty}

Write $D$ = 4$v$ $-$ 2$e$. Among connected nonsingletons with maximum degree four and $D$ $\leq$ 4 through order 20 take a minimum. One edge costs six. At a cut vertex, split into two nontrivial connected pieces sharing the cut. The sum of deficits is $D$+4 $\leq$ 8 instead of the required 12. Thus the minimum is 2-connected and cannot have a degree-two vertex since deleting it leaves the same $D$. For $D$ = 2 delete a trivalent vertex to reach $D$ = 4. For $D$ = 0 remove a nonbridge edge to reach the already impossible $D$ = 2 at this order. Hence there are four trivalent marks and all others have degree four. An outer chord is impossible since the two deficits would sum to $D$+6 = 10. All proper connected nonsingletons need $D$ $\geq$ 6, including spanning proper subgraphs.

With the recursion and exact tests in Part 03 we regenerate all prescriptions of Note $B$ with hidden marks allowed. Of 103,634 generated disks, 3,354 passed the screen. The integer test left 66. Laurent identities rule out 42 by a constant, 17 by one vertex difference and 3 by a product of two differences. Four labeled records survive, all at 20. This proves the lower bound and the same minimization applies to every equality case. There are four exterior marks in each. All four check by exact placement. In particular a 20-vertex equality piece has no hidden mark. The successive gaps have maximum 6, 5, 5, 4 in output order. Each record has 16 triangles and two pentagons each with two forced straights, giving area at least 16+2$\sqrt{5}$ in triangle units.

\runin{Rigidity used here}Every positively oriented triangle is forced up to a direct isometry. The two interior vertices incident to three triangles in each pentagon must be straight. The resulting 2,2,1 triangle and its midpoints are equally forced. Glue two forced regions with at least two distinct shared vertices using the unique direct isometry agreeing on them. The placement script checks every overlap, reaches all vertices without using the hexagon, then verifies unit lengths, distinctness, orientation and nonintersection. Reversal of a whole drawing is harmless. This proves that positions used below are necessary.

\Needspace{5\baselineskip}\subsection*{02.2\enspace Exact connector obstruction}

\par\smallskip\begingroup\raggedright\fontsize{8.6}{11}\selectfont\ttfamily\color{ink}
\noindent 20 12 67J J56 J45 78I IG4J7 IHG 8HI 89H G34 9AF FD3GH9 FED AEF ABE D23 BC2DE C12 C01 B0C\\
20 12 34F FD3 FED 78J J67 J56 89I IG5J8 IHG 9HI 9AH G45 AEF4GH ABE D23 BC2DE C12 C01 B0C\\
20 12 45I IG4 IHG 78J J67 J56 8HI5J 89H G34 9AF FD3GH9 FED AEF ABE D23 BC2DE C12 C01 B0C\\
20 12 67J J56 JG5 89I I78 IHGJ7 9HI 9AH G45 BCF FAB FE4GHA E34 ED3 D23 D12 C1DEF C01 B0C\par\endgroup\smallskip

Read these four ordered face lists with the initial twelve symbols 0 through $B$ forming the counterclockwise exterior. The marks split into the first two and last two in boundary order. The exact field is $Q$($\sqrt{3}$,$\sqrt{5}$) with basis 1,$\sqrt{3}$,$\sqrt{5}$,$\sqrt{15}$. Every cross-pair squared distance exceeds four. Thus no outside vertex can join three marks. For a pair of neighboring marks one common unit neighbor is already occupied by the inward triangle. Only the outward equilateral apex is available. For the last record, each pair is two steps apart. One circle intersection is occupied by the middle boundary vertex and the other is the opposite rhombus completion. An edge to that completion crosses an existing edge properly. In every record the potential new tip is farther than two from either mark of the other pair.

Suppose disjoint connected 20-vertex equality pieces A,$B$ leave two vertices $X$,$Y$ in a quartic graph. The total number of edges to the two vertices from A equals that from $B$, since each side has four losses and the same number of direct A--$B$ edges. If XY is present each piece sends three. On A these must split 2+1. The double attachment fixes one tip, more than two from the remaining mark joined via the other vertex, impossible.

If XY is absent, each piece sends four, split 2+2. Both connectors must be the available apices. For either piece at $X$ the ray toward $Y$ is strictly inside the 60${}^\circ$ sector of the new triangle. This is checked by two determinant signs. The two sectors therefore overlap. Neither triangle can contain a vertex of the opposite connected piece. Such a piece would have to fit inside a unit triangle, and even an edge from a corner to a strict interior point would be shorter than one. The distinct triangle boundaries sharing only $X$ cannot have overlapping open sectors without a crossing or containment. This is a contradiction.

\runin{Fourth disk}The sector test alone fails on this record. The determinant signs there are opposite to the needed sign. The separate proper-crossing test is essential to this version. The final checker below tests both pairs explicitly.

\Needspace{5\baselineskip}\subsection*{02.3\enspace Connectivity}

All $D$ $\leq$ 2 connected nonsingletons need at least 22 vertices. At 21, $D$ = 2 cannot have a degree-two vertex since deletion would leave total $D$ = 2 on 20 vertices with no singleton components. Otherwise deleting a trivalent vertex leaves $D$ = 4 with no singleton components, hence one 20-piece. Its three neighbors would have to be marks, impossible by 02.2. A quartic component can lose one nonbridge edge. The arguments in 01.1 now exclude disconnected graphs, two-edge cuts and cut vertices, including 21 + 21. Deleting a separating pair would leave two 20-vertex pieces with deficit four and the pair as connectors. This was just excluded. Thus 3-connectivity is established before the next step.

\Needspace{5\baselineskip}\subsection*{02.4\enspace All cuts of size four}

Suppose both shores are nonsingletons. Each is connected since every component needs four edges out. Their orders are 20 and 22 or 21 and 21. Reduce either shore with a degree-two vertex by deleting that vertex, retaining it separately. The following facts justify iteration. A connected piece of order 20 through 22 with $D$ = 4 has no cut vertex. The two deficits would sum to eight, but the smaller piece has order at most 11 and needs six, the larger has order at most 21 and needs four. Hence there is no leaf either. Deleting a two preserves connectivity and $D$. At most two vertices can be removed, and two were excluded in 02.2.

Thus there remain A and $B$ with four trivalent marks each and at most one extra vertex. At one extra vertex the sizes are 20 and 21, with two links from that vertex to each piece, plus two direct links between pieces. In all cases each complement is connected. A terminal piece has no chord and every connected proper nonsingleton needs $D$ $\geq$ 6. Below order 20 this is known. Removing one or two vertices loses at least three or five edges respectively, and omitting a spanning edge costs two. This proves the assertion and gives the same chord obstruction as in 02.1.

Whenever the complement is exterior all marks must be on the outside. For 21 and 22 we enumerate every such terminal piece with four exterior marks, using outer lengths 4 through 15. Indeed 2$s{}-$4 spokes require 2$s{}-$4 $\leq$ 4($n{}-{}s$). The exact tests leave 24 and 34 labeled candidates, respectively. Each has at least 16 odd bounded faces and maximum gap at most five. Only these necessary bounds are used.

If one piece is nested, all of its connected complement is exterior to it and it has area at least 16. The containing piece has a single bounded face of size $s$ enclosing that entire inner piece and any extra vertex. Thus $s$ $\geq$ 10 by the area bound. The full outer cycle is that of the containing piece, say length $k$. For $k$ $\leq$ 11 its bounded odd count is $k$ + 2$J$ $\geq$ $k$ + 6 by Euler with $D$ = 4 and $J$ the sum of floor((length$-$3)/2). The area is at least 16+$k$+5 after omitting the enclosing face from the odd count, greater than the cap through 11. For $k$ $\geq$ 12 the inner piece lies entirely in the core, whose rank is 43$-$2$k$ $\leq$ 19 by 01.3. The piece has rank $v{}-$1 $\geq$ 19. Equality would leave a larger connected core of minimum degree at least two with the same rank as a proper subgraph on fewer vertices. Contracting that subgraph would give a nontrivial tree with a leaf away from the contracted vertex, impossible. At equality $k$ = 12 and the core has 30 vertices.

Otherwise each complement is outside. If a piece does not touch the rim, the other piece with the possible extra vertex contains the rim. Without an extra vertex this forces nesting. With an extra vertex that has two neighbors on each piece, a rim avoiding the 20-piece could use the extra vertex with both neighbors on the 21-piece. In this case the avoided piece is still in the core and excluded by rank for $k$ $\geq$ 12. For $k$ $\leq$ 11 the two disjoint areas already exceed the cap. The same reasoning covers either avoided side.

When both pieces meet the rim, each occupies a single interval because it and its complement are connected. Alternating endpoints would require intersecting paths in the disk. Neither interval is a singleton, since that vertex would lose two edges. The two ends are marks and the interior has no mark. Indeed both rim edges there remain so that the whole exterior sector is unchanged, and the complement is outside. Each interval therefore has at most its maximum gap in edges. Add two connecting edges or three when the extra vertex lies on the rim. For 21 + 21 this gives $k$ $\leq$ 12 with area at least 32. For 20 + 22 this gives $k$ $\leq$ 13 with area at least 32+2$\sqrt{5}$. For 20 + 21 plus one this gives $k$ $\leq$ 14 with the same lower area. Strict upper bounds are 25.857, 30.452 and 35.414 respectively. All fail.

\runin{Consequence}Every connected subgraph on 2 through 40 vertices has $D$ $\geq$ 6. Passing to its induced graph only decreases $D$ and gives exactly the cut size. This conclusion includes subdisks that meet the original rim.

\Needspace{5\baselineskip}\subsection*{03.1\enspace Geometry of the small pieces}

Area is in units of $\sqrt{3}$/4. Its parity bound follows by rooting a triangulation at one edge. Charge a chord of length $x$ opposite a boundary chain of parity $p$ the cost $F$(distance of $x$ from the integers of parity $p$), with $F$($t$) = $t{}\surd$(4$-{}t{}{}^{2}$)/4 in ordinary units. $F$ is increasing and concave on [0,1]. The parent charge is at most the sum of the children plus the intervening triangle area. Indeed minimize this right hand side in one child length at a time. On each interval between parity integers both summands varying with that length are concave, the area by Heron as in A. Degenerate endpoints follow by subadditivity truncated at one. At the remaining integral child lengths a $\geq$ $b$ $\geq$ 1 the base lies between a$-{}b$+$t$ and a+$b{}-{}t$ for $t$ its parity distance. Heron at both endpoints bounds 16 area${}^{2}$ below by $t{}{}^{2}$(4$-{}t{}{}^{2}$), again using concavity. A unit root opposite an even chain costs one triangle. The grid checks are adverse controls only.

For the upper bound replace runs of $l$ collinear steps by circular arcs traversed in time 2$\pi{}l$/$k$. The mean-zero periodic path has integral squared norm no larger than integral squared speed by Fourier expansion. Its signed area is at most half the latter by Cauchy--Schwarz. Subtract the signed segment increments to obtain $\Sigma$ $l{}{}^{2}$ cot($\pi{}l$/$k$)/$\sqrt{3}$. This is valid with reflex angles and also under the chord grouping used later. Rational upward rounding uses Machin bounds and a lower polynomial for tangent obtained by integrating 1+tan${}^{2}$. For $k$ greater than 20 use $\pi{}\sqrt{3}$ $>$ 5.44. An $l$ $\geq$ $k$/2 is impossible by closure for a simple polygon. The strict bound permits decrementing the upward-rounded integer by one before division.

Triangles and rhombi obey the angle rules of Part 01. Every sector is strictly between 0 and 360 degrees. Signed propagation stores a lower bound as twice its integer floor plus a strict bit, using the same representation for negatives. Exact sums give new bounds by isolating each variable. A nonintersecting adjacent pair of unit arms on the same side needs $\alpha$+$\beta$+max($\alpha$,$\beta$)$>$180${}^\circ$ by the sine law, giving the implemented monotone implication. Faces with forced straights are reduced only for exact equalities. A pentagon with two straights reduces to 2,2,1. With one straight it has sides 2,1,1,1. The two opposite vertices project strictly between the endpoints of the length-two base and lie on the same side. The long-side angles are acute and at most arccos(1/4) by the diagonal bounds. Their half-sum $s$ and half-difference $t$ satisfy 3+4cos${}^{2}{}s$ = 8cos $s$ cos $t$, so 30${}^\circ$ $<$ $s$ $\leq$ 60${}^\circ$. The remaining corners are strictly between 60${}^\circ$ and 300${}^\circ$ because their opposite diagonals exceed one. The trigonometric comparisons are enclosed by rational alternating series.

Offset constraints are on undirected edge directions in units of 60${}^\circ$ modulo three. Shift all by the same uniform number in [0,1) and take floors. In a positive triangular face the increments are two modulo three and opposite rhombus sides agree. A rhombus of angle $b$ contributes an unequal pair with probability $\mu$ = min(1,$b$/60,(180$-{}b$)/60). Its area is at least 2$\mu$ by sine chords. For every shift the number of unequal pairs is at least the combinatorial lower bound. Averaging justifies twice that bound in addition to odd faces. Early stopping in the three-way branching retains only already fixed costs. A degree-three or four interior star of small faces cannot contain three triangles. One or two triangles require some unequal incident rhombus by summing the increments around the vertex. The star search covers each required vertex, retaining all options.

\Needspace{5\baselineskip}\subsection*{03.2\enspace Disk recursion and ranges}

The first-return engine of Note $B$ uses degree strings with $m$ strictly interior vertices of which $u$ are trivalent. A disk with outer $k$ and deficit $D$ has $n$+1$-{}D$/2 bounded faces, total excess $\Sigma$($s{}-$3) = $m{}-$3+$D$/2 and odd count $k$+4$-{}D$+2$J$. Interior induced deficit is at most 2$k{}-{}D$+2$u$ and must be at least four for one vertex or six for two or more by Part 02. At a chordless root boundary capacity is also checked. A triangle contains no strict unit neighbor, a sole branching vertex forces a cut, and a dissection with no interiors needs at least two degree-two vertices by the two end regions, or all twos when there is no chord.

Rotate an inward branching vertex to zero. The incoming boundary edge fixes the face that leaves inward. Follow it to first return $j$ along $b$ interior vertices. The root forbids a direct chord and adjacent endpoints forbid a direct extra edge. The two child disks cannot have a cut since any component separated off their boundary would already be cut off in the parent. On the side against the incident face the new path has degree two except for the split at $j$. On the forward side it has the full path degrees and zero loses one incidence. Try each endpoint degree split, each allocation of the remaining interiors, all feasible path marks and all allocations of interior marks. Split deficits sum to $D$+6+2$b$. Caps add on face unions. Reject duplicate endpoint chords, restore labels and test the full top boundary. Rotation and cache eviction preserve the cases. The auxiliary calls permit arbitrary meetings of faces, appropriate before 3-connectivity.

For order through 20 the outer length runs 3 to 20, interior marks zero to min(4,20$-{}k$), and total order $k$+$u$ to 20. For 21 and 22 only terminal pieces with exterior marks are needed as proved in Part 02. At each fixed boundary use the least dihedral degree string and keep all fillings. The latter programs below modify the boundary ranges of Note AA without requiring a long gap. The budget 20 exceeds half the bounded face count. Each output also passes degree, rotation, Euler and connectivity checks.

\Needspace{5\baselineskip}\subsection*{03.3\enspace Certificate interpretation}

Identify the plane with the complex numbers. Put vertex 0 at zero. An oriented equilateral triangle satisfies (1$-{}i{}\sqrt{3}$)A+(1+$i{}\sqrt{3}$)$B{}-$2$C$ = 0. A positive quadrilateral satisfies the parallelogram relation. A forced straight uses the midpoint relation. These laws are mandatory for every drawing, even if the required vertices have other unit neighbors. Use integer elimination with conjugation and positive pivot rescaling to add a basis of actual oriented unit edges. Each newly independent row has a new parameter and is solved for a previously free vertex variable. The graph is connected, so zero position plus all edge differences suffice. Back substitution gives every position as a linear combination of the basis with denominator $B$. Coincident position rows exclude a map. The routine also checks all original laws and every chosen basis edge.

For unit complex parameters $u{}{}_{i}$ use pairs $x$ = Re(conj($u{}{}_{i}$)$u{}{}_{j}$), $y$ = $\sqrt{3}$ Im(conj($u{}{}_{i}$)$u{}{}_{j}$). Relax the ellipse to the hexagon $\vert{}x{}\vert$ $\leq$ 1, $\vert{}x{}\vert$+$\vert{}y{}\vert$ $\leq$ 2. Its support at (a,$b$) is max($\vert$a$\vert$+$\vert{}b{}\vert$,2$\vert{}b{}\vert$). Direct expansion gives the rows of \file{halfspace.py}. Each edge length squared equals one. Signed areas are nonnegative. In the stronger mode include odd face area $\geq$ one triangle and double-straight pentagon area $\geq$ two. The polygon sum of determinants is twice Euclidean area, so multiplying by 2$\sqrt{3}$ gives 3 per triangle. Additional support inequalities compare a unit edge and a basis direction, with normals of length two.

For turns, total face turn is 360${}^\circ$ or $-$360${}^\circ$ on the reversed exterior. Intersect the sums of closed individual turn intervals along each subpath with the complementary sum bound. Round endpoints outward to multiples $l$,$u$ of 60${}^\circ$. For width less than six the projection of the directed edge product on the midpoint direction has lower bound cos(($u{}-{}l$)$\cdot$30${}^\circ$). The twelve normals in the program have length two or 2$\sqrt{3}$ according to parity, giving right sides 2,3,1,0,$-$1,$-$3. No branch of a turn is dropped. The pair coordinates are allowed to vary independently.

Each row asserts $c$+a$\cdot{}z$ $\geq$ 0. Enumerate intersections of every two nonparallel lines per hexagon after adding one-pair constraints. A nonempty bounded polygon, including a point or segment, has a listed vertex. An empty factor or a strictly negative maximum of any row over those Cartesian factors suffices. Alternatively a nonnegative weighted sum with negative upper bound over the uncut hexagons is impossible. The final upper test is all-integer, independent of pivot choices. An unsuccessful search retains its input.

For the remaining small cases replace conjugates by inverses of unit parameters. Multiply length equations by Laurent monomials whose exponent sum is zero. The identity routine verifies exact cancellation, including a nonzero multiple of one, a normalized difference of two distinct positions or a product of two such differences. All are necessarily nonzero. Its control removes a term and requires rejection. All remainders go to the rigid placement method in Part 02. No mere lack of a witness counts as evidence against a map.

\Needspace{5\baselineskip}\subsection*{04.1\enspace Separators of the core}

By 3-connectivity the rim is a simple chordless cycle and two faces meet properly, as in Part 01. For two shared vertices arcs between them through both face interiors form a Jordan curve. Nonconsecutive vertices of either cycle give graph vertices on both sides after the two shared vertices are removed. Thus a shared pair is adjacent on both cycles, by the same edge, and a third shared vertex would force degree two. Every rim vertex has two spokes. The $p$ edge faces and $p$ intervening faces of Part 01 are now A and $B$ with $p$ there equal to $k$. Their paths along the core have lengths a $\geq$ 0 and $b$ $\geq$ 1 and face sizes a+3, $b$+2. In positive traversal take an A starting from each successive rim edge, followed by $B$ at its second vertex. Consecutive spoke endpoints are linked by those paths, so the induced core is connected. It has 42$-{}k$ vertices, 84$-$3$k$ edges, rank $H$ = 43$-$2$k$ and minimum degree at least two by Part 01. Thus 3 $\leq$ $k$ $\leq$ 21.

A bridge would have two sides each reaching the rim. A side without spokes would contradict the absence of a full bridge. Its traversal interval has an odd number of spokes since only one bridge edge leaves it in the core. One spoke would give a two-edge cut. The two transitions in the outside walk therefore split one A and one $B$. Give each side its wholly attached rim vertices and omit the vertex of the split $B$. Each side loses one bridge, one spoke and two rim edges. It is a nonsingleton of $D$ = 4, impossible by Part 02. The bridge is indeed on the outside walk since that walk through all spokes must reach both sides.

After this exclusion, at a cut vertex of the core each component off it has at least two edges back. Thus there are precisely two, with two links each and no spoke at the cut. Their links cannot alternate since each pair is joined away from the cut. Both components reach the rim by full connectivity after deleting the cut. The two outside transitions are therefore at that cut and enclose even numbers of spokes. If they are both A, delete the cut and give each side its rim interval. Both again have $D$ = 4. Thus the two visits are on $B$ paths, distinct because the faces are simple. Consecutive cuts along one $B$ are allowed. No block can hang inside another block'$s$ bounded face because it needs rim contact.

\Needspace{5\baselineskip}\subsection*{04.2\enspace Perimeters below twelve}

Put $j$($s$) = floor(($s{}-$3)/2), $J$ = $\Sigma{}j$($s$) on bounded faces. With 43 bounded faces Euler gives odd count $k$+4+2$J$. For a simultaneous color shift as in Part 03 let $c$ be a lower bound for the number of charged rhombi over all shifts. We need $J$+$c$ $\leq$ $C$ = floor((A($k$)$-{}k{}-$4)/2) where A($k$) is the integer area cap. This excludes 3 through 8, and $C$ = 0,1,3 at 9,10,11.

Let $p$ count a $\geq$ 2, $q$ count a = 1, $r$ count $b$ $\geq$ 3, $t$ count $b$ = 1. A real tip at a = 0 has core degree two. Indeed it has two spokes and the minimum core degree is two. It belongs to a unique bounded core face. A tip is good when both neighboring $B$ have $b$ $\leq$ 2. Write $g$ for their count. With $\beta$ the $B$ rim angles in 60${}^\circ$ units, 2$\Sigma{}\beta$ $\leq$ 2$k{}-$12$-$2$q$+$p$ by Part 01. Across a good tip the two $\beta$ sum to more than one. This follows from positivity when one $B$ is triangular, or by leaving space for the core sector after subtracting 1 and two rhombus angles 3$-{}\beta$ from six. Thus $k{}-{}p{}-{}q{}-$2$r$ $\leq$ $g$ $<$ 2$\Sigma{}\beta$, with strictness for $g$=0 too. Consequently $q$ $\leq$ $k{}-$13+2$p$+2$r$ and $g$ $\geq$ 13$-$3$p{}-$4$r$.

On a core face of size $s$ $\geq$ 4 at most $s{}-$2 vertices are real tips. Adjacent real tips must meet via a $B$ triangle. A run of $u$ tips has $u{}-$1 straight consecutive steps since the middle vertices see three triangles. Closure requires 2($u{}-$1) $<$ $s$. This excludes $s{}-$1 tips, including the quadrilateral case. For large faces $s{}-$2 $\leq$ 4$j$($s$). A good tip on a small core face needs a charged rhombus by the small-star argument. An A rhombus cannot help, each $B$ rhombus has at most two tip ends and each core rhombus covers at most two. If $z$ is the core part of $J$ then 13$-$4$J$ $\leq$ $g{}-$4$z$ $\leq$ 2($C{}-{}J$), impossible for $C$ $\leq$ 3.

\Needspace{5\baselineskip}\subsection*{04.3\enspace The tree and the score}

Suppress the cut nodes in the block tree, which are all of degree two. In each block replace each incident cut by its own copy of degree two with a formal A of length zero, thereby splitting $B$ into two positive fragments. All other zeros are real. The block boundary associated to a slot (a,$b$) has one 2 for zero A or two 3$s$ separated by a$-$1 fours for a positive A, followed in either case by $b{}-$1 fours. These degrees follow by counting the spokes at each visit. Strict interior degrees are four. At $u$ slots, $f$ bounded block faces, $i$ strictly interior vertices, $v$ vertices in the block,

\sbox{\eqbox}{$\displaystyle
D=2u,\quad u\ge3,\quad v=u+f-1,\quad i+\sum(a+b-1)=f-1.
$}\[\boxfit{\eqbox}\]

The lower bound on $u$ follows from Part 02. The case $f$=2 is impossible. A disk with two bounded faces must be a cycle with one chord, since a common path longer than an edge would have internal degree two in the strict interior. The two degree threes would be adjacent by the sole available extra step, precluding a chord. Equivalently use the displayed formula directly to see that a single interior four with an all-two boundary, an isolated boundary four, and the two adjacent threes are all impossible.

For $m$ blocks, $\Sigma$($u{}-$2)=$k{}-$2, $\Sigma{}f$=$H$ and $\Sigma$($v{}-$1)=41$-{}k$. Each join removes two formal slots and glues the $B$ fragments in order. The total excess $E$ = $\Sigma$(a+$b{}-$1) over the finished ring is $H$+$m{}-$2$-{}\Sigma{}i$. The block weights $v{}-$1 are positive. Move toward a side heavier than half of the total until none exists. The move cannot reverse on a tree, giving a center. Keep both possibilities at equality. Every descendant side has weight $w$ $\leq$ floor((41$-{}k$)/2), including its incident cut copy in its vertex count $w$+1. If $h$ counts its true A, then $h$ = 1+$\Sigma$($u{}-$2) there and its face count is $w$+1$-{}h$. Thus 2 $\leq$ $h$ $\leq$ min($w$,$k{}-$2).

Every $B$ rhombus pair flanking a real tip has $\beta$ sum strictly greater than one. Let $M$ be a disjoint matching of such pairs and $W$ their total number without a disjointness condition. Summing over the matching or over all adjacencies gives the strict score

\sbox{\eqbox}{$\displaystyle
p-2q+2(k-t)>12+\max(2M,W).
$}\[\boxfit{\eqbox}\]

Unused nontriangular $B$ have positive angles. A large A gives strictness by the arm bound. If all $B$ are triangles and no large A exists the rim sum already fails. The score before penalties is at most 2$E$ $\leq$ 4$H{}-$4, since $m$ $\leq$ $H$. This excludes $k$ = 20,21. No order-41 endpoint was used.

\Needspace{5\baselineskip}\subsection*{04.4\enspace Whole sides including exact weight ties}

Open a cut on the side away from the center and trace from the cut along one $B$ arm of $l$ positive steps to a spoke. Follow that spoke, the $h$ retained rim edges, the opposite spoke and the opposite arm of $r$ positive steps back to the cut. The two $B$ faces meet at the cut in opposite sectors and cannot meet elsewhere by proper intersection, so the cycle is simple. All spokes on the chosen side form one contiguous interval between the two transitions. The disk thus sealed contains exactly that part of the core and the rim interval. Its three twos are the cut and the two ends of the rim interval. No other degree is lost. Chords are permitted.

Number its boundary starting at zero in this order. Try $n$=$w$+$h$+2, $s$=$h$+2+$l$+$r$, interior $w{}-{}l{}-{}r$, with degree two at 0,$l$+1,$l$+1+$h$. Both orders of the arms are necessary. For 12 through 19 the union is covered by $w$ = 2 through 14, $h$ = 2 through min($w$,13) with $h$ $\leq$ 11 at 14, $l$,$r$ $\geq$ 1 and $l$+$r$ $\leq$ $w$. There are 4,277 prescriptions. Their proper subdisks satisfy $D$ $\geq$ 6 by Part 02. All use the first-return calculation with arbitrary outer chords. A sealed face meeting the retained rim in an edge is A, and one meeting it in just a vertex is an internal $B$. Reverse the other side to recover the core path. Repeated visits are counted by walk length minus distinct labels. Because bridges were excluded each step belongs to an actual core face. The cut copy is the initial formal slot, and both available arms are retained in their given order.

Filter each side only at eligible $k$. Remove full tax of sealed faces and a lower bound on their simultaneous direction charges. The two open $B$ faces must be distinct and pay at least their minimal completion tax. A run of $z$ corners already seeing three triangles on an arm forces a straight length $z$+1, so the completed $b$ must satisfy 2($z$+1) $<$ $b$+2. Rim flats in the sealed interval are genuine. Other direction charges are nonnegative. The piece'$s$ own simple outer polygon, stars and sectors supply further necessary tests. Every disk retained after these tests is checked again by integer position, support and angle certificates, keeping any unresolved piece. This last step is a pruning step, not a claim of realizability.

\runin{Tie at k = 13}A child of weight 14 has a complementary side of weight 14. Both are in the same list with $h$ counts totaling 13. The two completed $B$ lengths are $l$+$R$ and $r$+$L$ for ordered arms ($l$,$r$) and ($L$,$R$). On the 329 surviving directed sides of this weight, all 13,260 compatible ordered pairs already exceed $C$=6 by tax alone. The multiplicities at 7 through 12 are 428, 1548, 3968, 3770, 3228, 318. This matters because the unpaired list contains short arms of lengths one and two. No blanket exclusion of those individual sides was made. Other equal weights are retained without breaking ties.

\runin{Arm property}After this tie test the only survivors of arm sum at most three are the triangular leaves with arms one and one. Each endpoint of those arms away from the cut sees three triangles, hence cannot be in a $B$ rhombus. Consequently at a cut crossed by a $B$ of length two, the chosen side has opposite arm at least three. The property holds for nested cuts since every descendant side obeys the same bounds.

On each long $B$, $b$ $\geq$ 3, count internal cut crossings and put one mark for each such cut whose other $B$ has length two. Each cut contributes exactly two units in total over long $B$. A simple $B$ path follows a path in the block tree, hence switches just once from traveling up toward the center to going down. At position $j$ from the left the chosen side contains the left endpoint before that switch and the right after. A mark therefore requires $j$ $\geq$ 3 or $b{}-{}j$ $\geq$ 3 respectively. For a switch after $t$ the mark count is at most max(0,$t{}-$2)+max(0,$b{}-$3$-{}t$) $\leq$ $b{}-$3. There are at most $b{}-$1 crossings. Thus $m{}-$1 $\leq$ $\Sigma$($b{}-$2) over long $B$. In particular

\sbox{\eqbox}{$\displaystyle
q+2p+k-t\le 42-2k,\qquad 4q+3p<72-4k.
$}\[\boxfit{\eqbox}\]

The second inequality follows by the strict score. Also the score before penalties is at most 2(42$-$2$k$), excluding $k$ = 18 and 19. At equality in the first displayed bound all $i$ vanish, every positive a is one or two, and every internal vertex of every long $B$ is a cut. A $B$ of length two passing through a cut also has this latter property. Keep these equality cases. Source and exact counts follow in Note 04a--Note 04$b$ and Part 05.

\Needspace{5\baselineskip}\subsection*{05.1\enspace A stronger tip bound}

On one core face two runs of good tips cannot be separated by one vertex. Both intervening edges would be exterior in its block. They are consecutive on the face and on the block exterior, forcing block degree two. A real intervening tip would itself be good. A formal one would cross two $B$ rhombi, excluded by Part 04. Thus a large $s$-face with several runs has at most $s{}-$4 good tips. With one run of $u$ tips, 2($u{}-$1)$<{}s$ by strict closure, and a full cycle of tips is impossible. The only way past 2$j$($s$) good tips is a run of three on a pentagon or hexagon. Its outer $B$ flanks must both be rhombi. Another triangle would force a third consecutive straight step. The end angles on the face are 60${}^\circ$ plus the flanking $B$ rim angles, so both are in (60${}^\circ$,240${}^\circ$). The middle tip is straight.

The pentagon fails the long-side sum bound of Part 03. On the hexagon merge the middle bend to a base of length two. Call its adjacent angles $\alpha$,$\gamma$ and let $s$=($\alpha$+$\gamma$)/2, $u$=($\alpha{}-{}\gamma$)/2. The neighbors of the base endpoints have distance at most two, giving cos $\alpha$ + cos $\gamma$ $\geq$ cos${}^{2}{}s$. Neither cosine can be $\leq$ $-$1/2 since the other is strictly below 1/2, so 60${}^\circ$ $<$ $\alpha$,$\gamma$ $<$ 120${}^\circ$ and 60${}^\circ$ $<$ $s$ $\leq$ 90${}^\circ$. Set $x$=cos $s$, $y$=sin $s$, $M$=2cos $u{}-{}x$ $\geq$ $\sqrt{3}$ $y$, using $\vert{}u{}\vert$ $\leq$ $s{}-$60${}^\circ$. The signed Euclidean area after closing across those two neighbors is yM. The remaining triangle can subtract at most $\surd$((1$-$xM)xM). Now yM $>$ $\sqrt{3}$/2 and

\sbox{\eqbox}{$\displaystyle
(yM-\sqrt3/2)^2-(1-xM)xM=M^2-(\sqrt3 y+x)M+3/4\ge 3/4-\sqrt3 xy>0.
$}\[\boxfit{\eqbox}\]

The quadratic is increasing there. Thus this even face contributes more than two triangle units. For every direction shift, all $g$ good tips are covered at most two per unit by the sum of the core tax, one additional unit per exceptional hexagon, and the charges on non-A rhombi. Indeed each small face tip requires a charge, and a charged rhombus covers at most two tips. With $c$ the ring tax, $R$($b$) = 4sin($b$)/$\sqrt{3}$ and $\mu$($b$) as in Part 03, rounding before averaging gives

\sbox{\eqbox}{$\displaystyle
\mathcal A\ge k+4+D_0+\sum_{A\text{ rhombi}}R(\epsilon)+\sum_{B\text{ rhombi}}(R(\beta)-2\mu(\beta)),\qquad D_0=2c+2\lceil g/2\rceil\ge k+p-q.
$}\[\boxfit{\eqbox}\]

Here $\varepsilon$ is the smaller A angle. The last inequality follows from $c$ $\geq$ $p$+$r$ and $g$ $\geq$ $k{}-{}p{}-{}q{}-$2$r$. There is no subtraction of the A areas in obtaining the tip bound. This principle also applies to the subset of tips in the central block with their incident unsealed $B$ and central faces alone, since sealed child faces cannot cover those tips.

\Needspace{5\baselineskip}\subsection*{05.2\enspace The exact arithmetic split}

Use $D{}{}_{0}$ $\leq$ 8 at $k$ = 12 and $D{}{}_{0}$ $\leq$ 12 at $k$ = 13 and 4$q$+3$p$ $<$ 72$-$4$k$ from Part 04. The \file{turn42.py} output gives ($p$,$q$,minimum even $D{}{}_{0}$).

\par\smallskip\begingroup\raggedright\fontsize{8.6}{11}\selectfont\ttfamily\color{ink}
\noindent 12   (0,4,8) (0,5,8) (1,5,8)\\
13   (0,1,12) (0,2,12) (0,3,10) (0,4,10)\\
     (1,2,12) (1,3,12) (1,4,10) (2,3,12)\par\endgroup\smallskip

Reserve (12,1,5), (13,1,4) and (13,2,3) for Part 05.4. In each case the integer interval $q$+2$p$+3$k{}-$42 $\leq$ $t$ $<$ $k{}-$6+$p$/2$-{}q$ is a singleton, respectively 1,3,4.

\Needspace{5\baselineskip}\subsection*{05.3\enspace All other rows by turns}

Let $x$=$\pi$/$k$, $\psi$=2$x$ and $\lambda$=2/($\sqrt{3}$ sin $\psi$). A pair of rim edges with signed turn $v$ costs a loss $D$($v$) = $\lambda$(1$-$cos($v{}-{}\psi$)) from the regular upper bound $U$ = $k$ cot($x$)/$\sqrt{3}$. Indeed replace them by their chord and assign its replacement arc half-angle 2$x$ in Part 03. The squared chord is 2+2cos $v$ and the signed area removed is 2sin $v$/$\sqrt{3}$. Likewise a group of three edges with turns $v$,$w$ loses

\sbox{\eqbox}{$\displaystyle
D_3+\frac2{\sqrt3}(H(v)+H(w)+H(v+w)),\quad H(z)=K(1-\cos z)-\sin z,\quad K=\cot(3x),\quad D_3=(3\cot x-9K)/\sqrt3.
$}\[\boxfit{\eqbox}\]

The chord terms follow by summing the three dot and cross products. These losses add for edge-disjoint groups. Direct each A rhombus toward its larger rim angle 180${}^\circ{}-{}\varepsilon$, with either end at a tie. The turn at the head is $\varepsilon$ minus the other two sectors.

At 12 and $p$=0 there is a head meeting a neighboring A triangle or another head, by following arrows along a finite run. There $v$ $\leq$ $\varepsilon{}-$60${}^\circ$ and $-$180${}^\circ$ $<$ $v$. Thus cos($v{}-$30${}^\circ$) $\leq$ sin $\varepsilon$ and $R$($\varepsilon$)+$D$($v$) $\geq$ 4/$\sqrt{3}$. The entire room $U{}-$24 = 8$\sqrt{3}{}-$12 is smaller.

At 13 the strict upper bound is 30.452, so with $D{}{}_{0}$ $\geq$ 12 the room is less than 1.452. Every $\varepsilon$ $<$ 40${}^\circ$. The sum of the other sectors at any head is below 45${}^\circ$, since otherwise the loss plus $R$ is at least $D$($\varepsilon{}-$45${}^\circ$)+$R$($\varepsilon$)$>$1.452. The cosine on the relevant interval reaches its maximum at the right endpoint. Thus the arrows cannot terminate at a triangle or share a head. For $p$=0 this is impossible. For the remaining $p$=1 rows all arrows lead to the same end of the large A, since its two angles sum to more than 90${}^\circ$. They form one chain, with at least two consecutive arrows. In their two turns $v$,$w$, both in ($-$45${}^\circ$,40${}^\circ$), sin $v$ + sin $w$ + sin($v$+$w$) $\leq$ 2(sin $\varepsilon{}{}_{1}$ + sin $\varepsilon{}{}_{2}$) by monotonicity and the sum rule. The three-edge loss and the two rhombi cost at least $D{}{}_{3}$ $>$ 1.16. At least 13$-$($p$+$q$+1)$-{}r$ $\geq$ 3 $B$ positions between zero A have $b$ $\leq$ 2, using $r$ $\leq$ 6$-{}p$. Pick two nonadjacent ones. They use only zero A edges. Each costs more than 0.15, using $D$(0) for a triangle or $D$(60${}^\circ{}-{}\beta$)+$R$($\beta$)$-$2$\mu$($\beta$) for a rhombus. For $\beta$ $\geq$ 60${}^\circ$ use monotonicity and nonnegative surplus. The total exceeds the room.

The other rows have $k$=13, $p$=0, $q{}\geq$2 and $D{}{}_{0}$ $\geq$ 10. The room is less than 3.452. A single turn $\leq$ $-$90${}^\circ$ costs at least $\lambda$(1+sin $\psi$)$>$3.452. Two arrows sharing a head would have $s$=$\varepsilon{}{}_{1}$+$\varepsilon{}{}_{2}{}>$90${}^\circ$ and $v$ $\leq$ $s{}-$180${}^\circ$. Concavity at fixed sum gives combined cost at least (4/$\sqrt{3}$)(1$-$cos $s$)+$\lambda$(1+cos($s{}-{}\psi$)) $\geq$ 4/$\sqrt{3}$+$\lambda$. Use $\lambda$ cos $\psi$ $<$ 4/$\sqrt{3}$. Thus there is a terminal head at a triangle. Such a head alone with its arrow costs at least two. If $\varepsilon$ $\geq$ 60${}^\circ$ use $R$. Otherwise expand $R$($\varepsilon$)+$D$($\varepsilon{}-$60${}^\circ$). The constant exceeds 2.48 and the cosine and sine coefficients exceed $-$0.11 and $-$0.18. Hence two nonadjacent terminal heads cannot occur.

Take adjacent terminal heads or the last two arrows of a chain leading to the sole terminal. In the three-edge formula two of $v$,$w$,$v$+$w$ are at most $\varepsilon{}{}_{1}{}-$60${}^\circ$ and $\varepsilon{}{}_{2}{}-$60${}^\circ$, respectively. For a chain use the terminal turn and the sum, since the preceding head encounters the terminal arrow'$s$ acute end. All are above $-$180${}^\circ$. On [$-$90${}^\circ$,30${}^\circ$] $H$ decreases. On [$-$180${}^\circ$,$-$90${}^\circ$] it is concave with minimum at $-$90${}^\circ$ since $K{}>$1. Thus the selected terms are bounded below by $H$($\varepsilon{}-$60${}^\circ$). Adding each $R$ inside the factor 2/$\sqrt{3}$ gives 2sin $\varepsilon$+$H$($\varepsilon{}-$60${}^\circ$) = $K$+($\sqrt{3}{}-{}K$)cos $\varepsilon$/2+(3$-{}\sqrt{3}{}K$)sin $\varepsilon$/2 $>$ 1.41. The remaining term exceeds $-$0.4. The result is above 1.16+(2/$\sqrt{3}$)(2$\cdot$1.41$-$0.4)$>$3.452.

The rational checks in Note 05a returned 30.451556 as upper bound and 1.161816, 1.740717, 0.153736 as lower bounds for $D{}{}_{3}$ and the two local comparisons. The grid uses intervals of width 1/20 degree with analytic slope bounds and alternating series enclosures. A proposed 0.16 threshold for the last comparison fails at 30${}^\circ$.

\Needspace{5\baselineskip}\subsection*{05.4\enspace The three new equality cases}

All three have equality in the first step inequality of Part 04. Apply the tight selector from Note 04$b$. Fill a center with any ordered children meeting the exact weight equations, as in Part 06. In the center all $i$ are zero, a $\leq$ 2, and $b$ $\leq$ 2 with $b$=1 if any child is adjacent, since a longer fragment would have an ordinary interior point on a long $B$. The surviving directed children have no positive true A, verified individually. Subtract their internal $b$=1 counts from the target $t$. Enumerate each central choice with the fixed $p$,$q$,$t$ and exactly $f{}-$1 steps. Do not restrict cyclic order with children except to start with an occupied slot. For single blocks keep a dihedral representative and all its fillings. Test the score, area, actual outside faces, central hole, ordinary disk fillings and completed map as in Part 06. The special arrow-head shortcut for $k$ $\geq$ 14 is disabled.

At 12 all 2,772 complete words fail score. At 13 there are 472,465 complete words. Exactly 76 call the final disk engine. One filling reaches the star test and fails it. No output map remains. Coverage includes all central face counts except the impossible two.

The accepted enumeration uses \file{critical2.cpp}. It computes the remaining tax for the filling only after the ring and sealed faces have been charged. An earlier run with an unreduced allowance failed an assertion and contributes no data.

\Needspace{5\baselineskip}\subsection*{06.1\enspace Central choices}

For $f$=$H$ the center is the unique block with $k$ slots. For $f$ smaller, try $u$ from 3 through $k{}-$1, rotate to put a child at zero, and scan in order. Use every retained side which fits, or leave each later slot vacant. A child with $h$ true slots and $w$+1 vertices contributes $h{}-$1 new slots and $w$+1$-{}h$ bounded core faces. Require sums $k{}-{}u$ and $H{}-{}f$. Both contributions are positive. All choices include ties and neighboring occupied slots. The center need not be unique.

An occupied slot is a formal zero. A central $B$ fragment of length $b$ flanked by arms $r$ and $l$ makes a $B$ of length $b$+$r$+$l$. Start at $b$=1 or the least admissible value from the arm straight bounds. Each step beyond the minimum and each unit of a uses a spare step. Start with $f{}-$1 less the minimum extras. At completion all unused steps are $i$, the number of strict central interior vertices. This visits every nonnegative $i$ satisfying the exact length equation, including zero with chords. The central boundary degree string is given in Part 04. Attach sides in descending slot order. Their roots are identified with their formal copies and no other labels are identified. Drop the two formal positions, inserting the child sequence in order and concatenating the $B$ fragments across each joint. The old lower slot indices survive. This also handles the cyclic join.

Only when there are no children, retain a greatest dihedral word of codes 32(a+$b{}-$1)+a. This base exceeds every a in the domain. At a reflected A the preceding $B$ becomes the following $B$. A completed slot or its reflected value exceeding the first code rules out that representative. Complete comparison resolves all other cases. Tied words still receive all their fillings.

\Needspace{5\baselineskip}\subsection*{06.2\enspace Prefix inequalities}

At setup subtract every child fee, consisting of the sealed tax and the certified direction lower bound, plus the minimum taxes for unsealed $B$. Further tax deductions are the exact increases. At each prefix count real central zeros with both neighboring $B$ already known and small. They require at least half their count rounded up in remaining credit by 05.1. The first position may be missed, which relaxes this test. A global shift satisfies the sealed charge bounds and the central coverage bound simultaneously because the relevant face sets are disjoint.

Each A earns 0, $-$2 or 1 for a=0,1,$\geq$2. Each nontriangular $B$ earns two. Deduct two for each disjoint $B$-rhombus pair already found across a real tip. Child pairs use only sealed $B$ and further prefix pairs only unsealed $B$ whose lengths have become final. With $e$ remaining units, $m$ the smaller of $e$ and the number of unprocessed $B$ still at length one, at most 2$m$+floor(($e{}-{}m$)/2) can be added. Indeed all other positive gains cost at least two steps per point. A possible score no larger than twelve is impossible.

On completion recompute the full cyclic score with the penalty from Part 04. The path greedy matching is optimal by exchanging a first matched edge to the leftmost eligible one. Try the pair across the cyclic join and also forbid it. Compare twice the matching size with the total number of eligible pairs and use the larger penalty. Check that this upper score cannot exceed the prefix bound. Compute the exact integer cap $C{}{}^\prime$ after merging rim flats from $B$ triangles between triangular A. Require ring tax plus half the good count rounded up $\leq$ $C{}{}^\prime$. Separately require enough of $C{}{}^\prime$ after child fees and remaining ring tax for central good tips.

At $k$ $\geq$ 14 if the unmerged $C$ is exhausted by ring tax plus the rounded good count, the remaining room for actual A rhombus areas and a pair loss is strictly below two. Each smaller A angle $\varepsilon$ is below 60${}^\circ$. At its larger end, if either other sector is at least 60${}^\circ$, the turn $v$ $\leq$ $\varepsilon{}-$60${}^\circ$. The largest possible cos($v{}-{}\psi$) is at that endpoint. With the notation of 05.3,

\sbox{\eqbox}{$\displaystyle
R(\epsilon)+D(v)\ \ge\ \lambda[1-\cos(60^\circ+\psi)(\cos\epsilon+\sqrt3\sin\epsilon)]\ \ge\ 2+\lambda(1-\cos\psi).
$}\[\boxfit{\eqbox}\]

This uses $\psi$ $\leq$ 30${}^\circ$. Therefore each larger end needs two positive A and a nontriangular $B$ there. Two heads at one vertex are excluded by the same argument. Counting available sites bounds $q$. This shortcut uses the unmerged $C$ only.

\Needspace{5\baselineskip}\subsection*{06.3\enspace From an exterior to a full disk}

Before choosing a filling keep the simple boundary of the central block and delete all chords and strict interior vertices. The outside faces of that central hole are genuine and must meet properly. The code pads its list temporarily by $s{}-{}u$+1 empty entries, for $s$ central boundary vertices, solely for the rank identity during attachment. Remove them before geometry. The remaining faces number 43$-{}f$. Insert the simple $s$-cycle as a provisional single face. At boundary positions of desired degree $d$ the new degree is 6$-{}d$. Check all degrees, graph rotations and necessary angles. There is no proper meeting test against the provisional face. Remove it, check direction costs of the genuine faces and relabel to reserve $i$ internal names.

Try every central filling within the tax cap. The first engine is the first-return recursion of Part 03. The second one is described below and in Note 06a. Count necessary star charges first, then check full area including double-straight pentagons, stars, face meeting, angles and the direction bound. These are one-sided filters. Each output retains its full oriented face lists and marked outside. At 42 there are 84 unit edges, 168 darts and 43 bounded faces. The 64-bit masks use labels 0 through 41. There are at most 84 direction classes and fewer than 42 rhombi by the odd bound or the smaller subdisk face count.

\Needspace{5\baselineskip}\subsection*{06.4\enspace Two engines and audit ranges}

The driver enables assertions throughout. For each selected row, choose $K$=$k$, $F$=$f$, $N$ the number of lines of gK.tree. route $K$ $F$ $F$ $N$ runs one first-return row. Passing two different inclusive endpoints runs a consecutive group. proute $K$ $F$ $F$ $N$ 1 0 runs one whole-face row. In the latter engine, parameters $M$ $J$ replacing 1 0 retain indices congruent to $J$ modulo $M$, zero-based among words after the dihedral test. All residues must agree on the total position. Require every residue once. The proof calculation uses $M$=1. Never merge partial streams from different engines for the same row.

Each row emits the 20 fields described in Note 05a. End markers record both requested endpoints. The standalone prefix check in Note 06a repeats the length traversal without filling. For every row its first seven columns must agree with the actual row and its column ten must equal columns eight, nine and ten summed on the actual row. Require every planned $f$ exactly once in the adopted ledger, and split outputs by column twenty only at a complete line. The canonical marking program retains only isomorphic copies with the same exterior. A second copy of a row from a different method is a control and receives no additional coverage credit.

\Needspace{5\baselineskip}\subsection*{06.5\enspace Whole-face induction}

Rotate the boundary so a run $r$ through $k{}-$1 to 0 of $l$ = $k{}-{}r$ edges has endpoints of degree above two and all its internal degrees two. A polygon is handled separately. The common incident face returns from zero to $r$ by a simple path $P$. Keep the other exterior path $Q$ = 0 through $r$. Removing the arc edges and its internal vertices leaves a connected graph since any removed passage can be replaced by $Q$. Any cut must separate zero and $r$, as restoring just the arc gives a 2-connected disk. It cannot have a third side. Neither endpoint is a cut. Thus the remaining blocks form a chain, with bridges admitted as single links.

Both $P$ and $Q$ go through each joint in order. Within a nonbridge link the arcs have no shared internal vertex since its outer cycle is simple. Each new $P$ vertex away from the joints was interior to the original disk. The first and last degrees lose one each. At a joint try all positive splits of the old degree. An end degree one forces a single bridge on $Q$, both degrees one, with no extra vertex. For consecutive $Q$ endpoints any nonbridge link requires at least one new $P$ vertex. Otherwise all new path lengths permitted by the cap are tried. The prescribed child cycle goes along $Q$ and back along $P$, using the original degrees on exposed internal $P$ vertices. Split all other interiors among links in all ways, assigning new names disjointly. With $l$=1 a second copy of edge 0$r$ is forbidden. The code also supports trivalent interiors for controls.

The deficit of a suffix must be even and at least six, as must that of each link. At a joint the two deficits add to the old deficit plus four. These tests apply even to a bridge. With $c$ units left the exposed face can have at most 4+2$c$ sides, from $j$($s$)=floor(($s{}-$3)/2). Reserve at least one more edge on a nonfinal link. Recursive disks have fewer bounded faces and their taxes plus that of the removed face equal the full tax. The cache key includes the cyclic degree word after rotation, interior counts, remaining cap and the top flag. The simple interior star test discards a full vertex with three triangles and no large face. No subdisk is lost on eviction.

\Needspace{5\baselineskip}\subsection*{07.1\enspace Reconstructible marked keys}

In each direction and from every exterior starting point give the rim the initial names. Discover the remaining vertices by scanning the cyclic neighbors of each vertex starting with its predecessor on the rim or its discoverer. The full sequence of neighbor names, with four entries per vertex, reconstructs the rotations and marks the outside. Take the least sequence. Discarding only duplicate keys at fixed $k$ is sound since equality reconstructs the same map up to relabeling, rotation of the boundary and reflection. All reflected drawings are allowed. Convert back to faces by the next dart in the rotation, with the outside labels moved to the end, and require the recovered key and rotation checks. Lists from different ranges may still overlap. In this study a repeated map in another range can be checked again.

\Needspace{5\baselineskip}\subsection*{07.2\enspace Exact decisions}

On each canonical row apply position elimination, then modes 0 and 2 of Part 03.3, first trying the constant, empty polygon and single inequality obstructions. A numerical linear solver proposes positive integer weights by scaling and rounding. The code accepts only if exact integer support of the resulting weighted sum is strictly negative. Raw solver status, eigenvalues and all magnitude tolerances have no rejecting authority. If still open, try the strict angle identities of Note 04$b$. When that fails, keep the row for the enhanced check. The solver only proposes coefficients. All inequalities used for exclusion are verified with exact arithmetic.

One additional source of valid rows is nonnegativity of the squared modulus of $\Sigma$(a${}_{i}$+$i{}\sqrt{3}$ $b{}{}_{i}$)$u{}{}_{i}$, with arbitrary integer a${}_{i}$,$b{}{}_{i}$ and unit basis parameters $u{}{}_{i}$. In the $x$,$y$ pair coordinates of Part 03.3 this gives constant $\Sigma$(a${}_{i}{}{}^{2}$+3$b{}{}_{i}{}{}^{2}$) and coefficients 2(a${}_{i}$a${}_{j}$+3$b{}{}_{i}{}b{}{}_{j}$), 2($b{}{}_{i}$a${}_{j}{}-$a${}_{i}{}b{}{}_{j}$). Every proposed vector is checked by direct expansion. Numerical eigenvectors only suggest integer vectors to try. All these rows are globally valid, including ones found on other branches.

A second source is that $x{}{}^{2}$+$y{}{}^{2}$/3 = 1. Split a chosen pair into six closed arcs with starts at multiples of 60${}^\circ$. On the first use $P$($t$) = ((1$-$3$t{}{}^{2}$)/(1+3$t{}{}^{2}$), 6$t$/(1+3$t{}{}^{2}$)) for 0 $\leq$ $t$ $\leq$ 1/3. The parameter angle 2 arctan($\sqrt{3}$ $t$) increases from zero to 60${}^\circ$. Rotation by 60${}^\circ$ on these coordinates is ($x$,$y$) $\mapsto$ (($x{}-{}y$)/2,(3$x$+$y$)/2). Subdivide by rational parameter midpoints as necessary. On an arc from ($x$,$y$) to ($u$,$v$), a variable point ($X$,$Y$) satisfies ($v{}-{}y$)$X$ + ($x{}-{}u$)$Y$ + yu$-$xv $\geq$ 0, the outer side of the chord. All endpoints are included. The checker requires exactly six children for a new pair and exactly two for a refinement, in order. The half-plane relaxation only enlarges the true set. At each leaf a strictly negative integer upper support after adding its rows excludes that entire case.

Normal proof records are regenerated from the numbered map inputs by \file{decide.py}. For the hard records the certificate file \file{hard.jsonl} contains the actual integer vectors, splits, multipliers and associated map strings. \file{exact42.py} checks these using only the standard library, without solving an optimization problem. A null entry is allowed solely for the explicitly identified map below and requires its separate argument.

\Needspace{5\baselineskip}\subsection*{07.3\enspace The final map}

\par\smallskip\begingroup\raggedright\fontsize{8.6}{11}\selectfont\ttfamily\color{ink}
\noindent 42 16 QR1 Q0f Q1HOG0 RS2 R21 ST3 S3IH2 TU4 T43 UV5 U5JOI4 VW6 V65 WX7 W7KJ6 XY8 X87 YZ9\\
Y9LPK8 ZaA ZA9 abB aBMLA bcC bCB cdD cDNPMC deE dED efF eFGNE f0F 0GF 12H 34I 56J 78K\\
9AL BCM DEN GOJKPN HIO LMP\par\endgroup\smallskip

The sole null entry of \file{hard.jsonl} is the displayed map, indexed from zero as $j$16 row 2775. Its marked exterior runs from $Q$ to $f$. Every rim edge has a triangular inside face. At 16 rim vertices the bounded sector sum is 14$\cdot$180${}^\circ$. Subtract the two 60${}^\circ$ ends per rim edge. The 16 intervening $B$ angles therefore sum to 600${}^\circ$. Eight $B$ triangles consume 480${}^\circ$.

The four $B$ pentagons $S$3IH2, $W$7KJ6, aBMLA and eFGNE each have the two neighbors of the rim point straight by three other incident equilateral triangles. Their reduced 2,2,1 triangles have apex $\alpha$=2 arcsin(1/4)$>$28${}^\circ$, since sin 14${}^\circ{}<$14$\pi$/180$<$1/4. Thus the remaining four positive $B$ angles total less than 8${}^\circ$. Write $\beta$ for the one at $Q$ on $Q$1HOG0.

Here 1 and 0 are also straight. QH=QG=2 and OH=OG=1. Let $M$ bisect HG. Both $Q$ and $O$ lie on its perpendicular bisector. Since QM=2 cos($\beta$/2)$>$1$\geq$OM, ray QO is the internal bisector even for an inward bend at $O$. Hence the angle at $Q$ of triangle QHO is $t$=$\beta$/2$<$4${}^\circ$.

At $H$, the base angle $\gamma$ of $S$3IH2 has cos $\gamma$=1/4. Together with triangles 12$H$ and HIO it leaves angle 240${}^\circ{}-{}\gamma$ in $Q$1HOG0. Since 60${}^\circ{}<{}\gamma{}<$90${}^\circ$ this is the ordinary smaller angle. Its sine is sin($\gamma{}-$60${}^\circ$)=($\sqrt{15}{}-{}\sqrt{3}$)/8$>$1/4. But the sine rule and QO$\leq$3 give that same sine as QO sin $t$ $<$ 3$\cdot$4$\pi$/180 $<$ 1/4. Contradiction. This avoids any dependence on convexity of the hexagon or a lower bound for a nonedge. The only numerical estimate used is $\pi{}<$22/7.

\Needspace{12\baselineskip}
\subsection*{08\enspace Accounting for the enumeration}\label{account42}
The odd-face area test excludes $k\leq8$. At 9 through 11 the charge and tip bounds require $13\leq 4C$ with $C\leq3$. For $k\geq20$ the unpenalized score is at most $4H-4\leq8$, whereas it must exceed 12. The arm argument also excludes 18 and 19, which we retain as checks. For each $k$ from 12 to 19 we take $f=1$ and $3\le f\le43-2k$. Part 04 excludes $f=2$. At 12 and 13 the only exceptional $(k,p,q,t)$ are $(12,1,5,1)$, $(13,1,4,3)$ and $(13,2,3,4)$. Part 05 treats these before any general enumeration.

\begin{center}
\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrrrrr@{}}\toprule
$k$ & Rows & Words & Disk calls & Fillings & Raw & Marked\\\midrule
12 & 18 & 2,772 & 0 & 0 & 0 & 0\\
13 & 16 & 472,465 & 76 & 1 & 0 & 0\\
14 & 14 & 69,396,381 & 11,895,122 & 585,304,433 & 17,661 & 7,718\\
15 & 12 & 14,201,091 & 5,521,347 & 77,553,629 & 110,541 & 46,847\\
16 & 10 & 668,885 & 257,458 & 1,773,810 & 5,460 & 2,777\\
17 & 8 & 8,989 & 1,620 & 7,377 & 2 & 2\\
18 & 6 & 0 & 0 & 0 & 0 & 0\\
19 & 4 & 0 & 0 & 0 & 0 & 0\\
\midrule
All & 88 & 84,750,583 & 17,675,623 & 664,639,250 & 133,664 & 57,344\\\bottomrule
\end{tabular}
\end{center}
The ledger in \file{evidence/42/observed.log} contains all 88 distinct pairs $(k,f)$ with twenty fields per row. We record the raw multiplicity before identifying equal marked maps. A tie at a center can give two constructions. A second check of both directions from all $k$ starting points accounts for $2k$ labelings per raw or marked record, a total of 5,695,972. The twelve groups have disjoint marked keys at fixed $k$. Their digests and sizes are in \file{42/expected.txt}.

\runin{Decisions}
Coincident positions eliminate 22,436 maps. Constant contradictions eliminate 5,124, empty factors 5,321, single separating inequalities 16,305 and nonnegative weighted sums 8,146. These classes total 57,332. One map at $k=15$ and eleven at $k=16$ remain. Comparison of the canonical strings as multisets in both directions gives exactly the twelve records in \file{42/hard.jsonl}. Eleven certificate trees have 13 six-way splits, 8 binary splits and 84 leaves in total. Each leaf has strictly negative upper support. Part 07.3 excludes the remaining map. Thus all 57,344 marked maps fail.

\Needspace{6\baselineskip}\runin{Interrupted row}
The internal replay stopped partway through $(14,15)$. The accepted row is a complete regeneration of all 2,353 records in a fresh stream. Its 477,659 bytes begin with the 45,056 saved bytes, which comprise 221 lines and a fragment. Only the regenerated stream enters the calculation. The original counts and the replay agree on the row vectors, marked lists and terminal accounting.

\Needspace{7\baselineskip}\begin{proof}[Proof of the lower bound in Theorem~\ref{main}]
A nonempty example of order at most 42 would have a connected component of some order $n$ in this range. Deleting other components preserves distinct positions and all the incidences, lengths and permitted intersections, even for nested components. Section~\ref{ledger} excludes $n\leq39$. Sections~\ref{forty}, \ref{fortyone} and \ref{fortytwo} exclude $40,41,42$ respectively. These are all the possibilities. Hence $m_4\geq43$.
\end{proof}

\Needspace{10\baselineskip}\section{Harborth's upper bound}\label{upper}
We give a reproducible existence check for Harborth's construction \cite{harborth}, following Gerbracht \cite[Theorem~2.2 and Corollary~2.3]{gerbracht}. The parameter is selected by a sign change. All edge lengths follow identically at a root.

Let $R_\theta$ denote positive rotation through $\theta$ degrees. Write $I(X,r,Y,s)$ for the intersection of circles of radii $r,s$ about $X,Y$ lying to the left of the directed line $XY$. With $d=Y-X$, $q=d\cdot d$ and $u=(r^2-s^2+q)/(2q)$, this is
\[
           I(X,r,Y,s)=X+u d+\sqrt{r^2/q-u^2}\,R_{90}d .
\]
The two lengths follow by squaring. In Figure~\ref{fig:quarter}, $T$ is a parameter and $N$ a vertex.

\begin{figure}[ht]
\centering
\begin{minipage}[c]{.345\linewidth}
\includegraphics[width=\linewidth]{through39/art/quarter.pdf}
\end{minipage}\hfill
\begin{minipage}[c]{.64\linewidth}\small
\begin{align*}
 A&=(0,0), & x&=\sqrt{1-T^2},\\
 B&=(x,T), & C&=(2x,0),\\
 w&=R_{120}(C-B), & P&=C+w,\\
 Q&=C+2w, & D&=C+3w,\\
 R&=B+w, & E&=B+2w .
\end{align*}
\vspace{-1.6em}
\begin{align*}
 F&=I(A,1,E,1),\qquad G=I(F,1,D,2),\\
 H&=G+R_{60}(D-G),\\
 J&=F+R_{60}(G-F),\\
 L&=(D+G)/2,\qquad M=(G+H)/2,\\
 N&=(D+H)/2.
\end{align*}
\end{minipage}
\caption{One quarter of the drawing. The two reflection axes pass through $A,C$ and $H,J$. The vertical alignment of $H,J$ is the only closure condition still to impose.}
\label{fig:quarter}
\end{figure}

On the closed interval of exact decimal endpoints
\[
        0.120725337054925\ \le T\le\ 0.120725337054927
\]
all denominators and radicands are positive. The difference $H_x-J_x$ is positive at the lower endpoint and negative at the upper one. The checks in \file{harborth.py} enclose all operations outward on the grid $2^{-100}\mathbb Z$. Products use the four endpoint products, reciprocal bounds use the opposite positive endpoints, and square roots use integer floor roots with one extra grid unit on the upper side. Thus continuity and the intermediate value theorem give at least one zero. Choose any such zero.

Reflect the quarter across both specified axes. Use the following edges and their images.
\begin{center}\small
$AB,\ AF,\ EF,\ CP,\ PQ,\ QD,\ BR,\ RE,\ BC,\ BP,\ RP,\ RQ,\ EQ,\ ED,$\\
$DL,\ LG,\ GM,\ MH,\ HN,\ ND,\ LM,\ MN,\ NL,\ FG,\ GJ,\ JF.$
\end{center}
Here $w$, $C-B$ and their sum have length one. The circle intersections give $AF=EF=FG=1$ and $DG=2$. The triangle $FGJ$ is unit equilateral. The triangle $DGH$ is equilateral of side two, with the three side midpoints connected. These facts account for every listed edge.

With the axis identifications, the exact checks give 52 distinct vertices, 104 edges, connectivity and degree four. The least squared separation exceeds $0.024531$. For each of $5{,}044$ nonincident edge pairs, projection onto a coordinate axis or a normal to one of the segments strictly separates the two segments, using interval bounds for all four endpoint comparisons. Two incident unit segments with different other ends cannot meet elsewhere. The file \file{evidence/harborth.json} records the boxes and edges. The exact solution lies inside the boxes.

A second check in \file{control.py} takes the box midpoints with a common error radius $\eta$ bounded using the sum of coordinate radii. Possible unit pairs have midpoint distance between $1-2\eta$ and $1+2\eta$. In this drawing these pairs agree with the list. For nonincident midpoint segments it checks disjointness by bounding boxes or orientations, then all four endpoint-to-segment distances against $2\eta$ using squared determinants and dot products. The minimum distance of disjoint planar segments is attained with at least one endpoint, including in the parallel case. Convex combinations of endpoints move by at most $\eta$, which proves separation also at the root. This proves $m_4\le52$ and completes Theorem~\ref{main}.

\runin{Positive controls}
The example has rim length 20, with 13 bounded faces in its core and four repeated vertices on that core's exterior walk (Figure~\ref{fig:graph}). The test in \file{regression.py} recovers it by disk generation and assembly from the actual central and leaf profiles. Two further checks use Winkler's reverse double kite coordinates in \cite[\S6, equations (13) and (15)]{winkler} and the drawing obtained by deleting the poles. The two degree-two poles at order 22 contribute four in total, as do the four trivalent vertices after deletion at order 20. The tests use arithmetic in $\Q(\sqrt3,\sqrt5)$ and permit extra unit pairs. They recover both marked disks from their profiles. These targeted controls exercise the use of equal lengths, cycles at cuts and nonedges.

\appendix
\section{A shorter verification through order 34}\label{short}
This route already gives $m_4\ge35$. It shares the disk recursion and assembly but needs neither the small-branch table nor polynomial subdivision. The cap here is $N=34$.

\subsection{Smaller pieces and five obstructions}
Stop the minimum calculation of Lemma~\ref{d4} at order 16. The 72 chordless records give 53 marked maps and then five after linear elimination. After translation is fixed, all five kernels have complex dimension two. See \file{evidence/first34.jsonl}. In the second case vertices 6 and 10 coincide. For each other case take the displayed edge differences (first position minus second) as parameters $z_0,z_1$. Set
\[
                 z=z_1/z_0,\quad X=\Rea z,\quad Y=\Rea(\dd z).
\]
Then $3X^2+Y^2=3$. With $\overline{a}b=c+d\dd$, an edge $az_0+bz_1$ gives the row
\[
                |a|^2+|b|^2-1+2cX+2dY=0.
\]
Rows below list the constant and the two coefficients, up to a nonzero scalar. The records start at one and the vertex labels at zero.
\begin{center}\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}cllll@{}}\toprule
Case & Basis edges & First row & Second row & $3X^2+Y^2$ or failure\\\midrule
1 & $(5,6),(6,14)$ & $(7,4,4)$ & $(11,12,0)$ & $463/144$\\
2 & --- & --- & --- & $P_6=P_{10}$\\
3 & $(5,15),(12,13)$ & $(5,-3,3)$ & $(25,-9,13)$ & $25/3$\\
4 & $(6,15),(12,14)$ & $(17,9,-9)$ & $(13,11,-5)$ & $1993/729$\\
5 & $(5,6),(6,14)$ & $(7,4,4)$ & $(7,2,2)$ & Inconsistent\\\bottomrule
\end{tabular}
\end{center}
Thus every nontrivial connected piece of deficit at most four has order at least 17. Deletion as in Lemma~\ref{d4} gives at least 18 for deficit at most two. The two sides of a two-edge cut would need at least 36 vertices. Deleting a separating pair would leave at least $17+17$ vertices in addition to the pair. The two pieces obtained from a core bridge or a cut on two $A$ gaps would need at least 34 vertices after deletion of one. This proves the reductions of Section~\ref{cuts} at this cap. Since $H\le11$, a block with $t\le2$ would have at most 12 vertices. The rim arguments remain valid.

\subsection{The shorter word search}
The routine \file{short.cpp} uses $3\le t\le k$, $1\le h\le35-2k-\mathbf1_{\{t<k\}}$, skipping $t=k$ when $k=12$. It uses dihedral normalization, a zero $A$ for a proper block, cost and raw score. With $l$ remaining sites and $R$ units in \eqref{fuel}, positive score can increase by at most $\min(3l,2R)$ because a site contributes at most three and an extra unit at most two. Allow $2(F+\min(F,k-t))$ for other blocks. This word search omits the subset and good-tip tests. It uses the disk tests and the full assembly of Sections~\ref{blocks}--\ref{angles}.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}\toprule
$k$ & Block records & Tests & Stars & Angles\\\midrule
12 &638,717&158,675&0&0\\
13 &44,016&40,082&21&0\\
14 &552&1,222&0&0\\
15 &10&59&0&0\\
16 &0&0&0&0\\
17 &0&0&0&0\\\bottomrule
\end{tabular}
\end{center}
These are intermediate records before isomorphism removal. The 21 star passes yield no survivor of angle propagation. The calculation covers all orders through 34 independently of completion of the larger run.

\section{Cross-check at exactly 39 vertices}\label{last}
At order 39 there are 78 edges, 40 bounded faces and $40-2k$ bounded core faces. The main calculation has $39{,}109$ distinct inputs at the linear stage. It excludes $37{,}489$ by angles and all other $1{,}620$ by exact vector tests. A separate internal computation for this order also covered every allowed perimeter. It provides a check on the result, with shared structural arguments and some shared routines. The theorem above uses the complete calculation documented in this manuscript and supplement.

\subsection{Coverage and differences in pruning}
In the second calculation a centroid is chosen with block weights $t+h-2$ instead of $t-2$. These are positive and sum to $(k-2)+(40-2k)=38-k$. The same centroid argument applies. An alternative disk traversal splits at the first return to the boundary along a face. The early filters and their order differ. The following counts refer to the separate calculation alone. The two angle columns count successive rejections.
\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}\toprule
$k$ & Early maps & Basic angles & Further angles & Exact rejections & Left\\\midrule
12 &0&0&0&0&0\\
13 &1,435&1,421&5&9&0\\
14 &32,472&28,349&2,655&1,468&0\\
15 &1,748&1,343&262&143&0\\
16 &12&11&1&0&0\\
17--19 &0&0&0&0&0\\\midrule
Total &35,667&31,124&2,923&1,620&0\\\bottomrule
\end{tabular}
\end{center}
At $k=12$ the separate check addressed repeated walks as well as the simple core. Two traversals agreed on 389 branch summaries. For central face counts one through twelve, deferring a subdisk test until the central disk was complete gave the same marked sets in each call. The $97{,}295$ records, deduplicated within each call, all failed area or star checks. At thirteen and fourteen faces there was no eligible word. A separate triangular-leaf argument resolved the fifteen-face center. The main enumeration uses the same assembly procedure at all admissible sizes.

At $k=13$ two word traversals agreed on all $1{,}658{,}269$ retained positions for a single block with fourteen faces, including the range endpoints. The aligned single-block totals after fast angles were 670 records and 620 keys. Of the latter, 43 fail a stronger packing test and also have exact angle contradictions. They remain in the second calculation's early count in the table. The other 577 keys yielded 572 angle contradictions and five exact cases. The multiblock part supplied four more exact cases. Perimeter 14 was checked in two groups of $20{,}826$ and $11{,}646$ early keys. The next two perimeters used an additional matching test, and the last three left no key.

\subsection{Terminal comparison}
Compare the maps entering the exact vector stage after each linear pass. From the first computation remove 236 records belonging to smaller orders. The marking is the exterior face, without a chosen root or orientation. In one convention the rim occupies labels $0,\ldots,k-1$ and in the other the last $k$ labels. Translation of the labels by $39-k$ modulo 39 matches the two conventions. Minimization runs over all rim starts and both global directions. Isomorphisms must preserve the rim and all bounded face cycles.
\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}\toprule
$k$ & All orders & At 39 & Second list & Common & First only & Second only\\\midrule
13 &11&9&9&9&0&0\\
14 &1,696&1,468&1,468&1,468&0&0\\
15 &149&143&143&143&0&0\\\midrule
Total &1,856&1,620&1,620&1,620&0&0\\\bottomrule
\end{tabular}
\end{center}
The check in \file{compare39.py} decodes the second list from its stored rotation codes. It compares full canonical face words and verifies a vertex bijection for each pair. There are no duplicates. The supplied bijections reverse rim order in 1, 494 and 56 cases respectively. Removing row zero of the first $k=14$ stream leaves exactly row 489 of the second unmatched. Reversing the deletion reverses the discrepancy. Removing distinct maps on opposite sides detects two differences with equal totals. The same tests work at 13 and 15.

\runin{What the comparison checks}
The comparison tests identity of the two terminal sets. It cannot show that either generator covered its input domain, justify an earlier removal or prove an exact geometric obstruction. The separate proof obligations include the cut cases at $k=12$, every block and filling range at $k=13,\ldots,19$ and all intervening tests, even for batches with empty output. A later comparison of the early sets found $35{,}606$ common maps, $3{,}503$ only in the first and 61 only in the second. Their net difference was therefore $3{,}442$. Applying the same whole-map score, star and two-sided area conditions to both lists left exactly the same $35{,}558$ maps, including all $1{,}620$ terminal pairs. The additional comparison in Note 39 is a diagnostic and is not used for the primary exclusion.
The terminal bijections and the two separate coverage arguments serve different purposes.

The second calculation separately verified $34{,}047$ linear contradictions. Its terminal decisions used 29 strict length failures, 109 collisions at equality, one identical pair of position rows, $1{,}171$ local and 310 full covers by angular intervals. The original test order and polynomial basis can give different reasons for rejecting a common map. The comparison checks the recorded categories and the maps. Regeneration of the second enumeration and its angular interval proof is separate from the supplied primary replay.

\runin{One difference between the sign tests}
At $k=14$, index 1317, the accelerated calculation closes a subsystem in 575 boxes. The reference calculation reaches its 600-box local limit and closes the full system in 919 boxes. A reference replay of the same subsystem with a higher allowance closes in 671 boxes. Both engines use the field and row construction of Section~\ref{vectors}. The final contradiction is unchanged.

\section{Reproducibility and contributions}\label{replay}
The \href{https://joshuawicoff.com/harborth/}{supplement at joshuawicoff.com/harborth/} provides a top-level \file{README.md}, a manifest, the manuscript source and a separate source tree for each calculation. The main proof uses integer and rational checks and analytic estimates. A floating-point search may propose weights for later tests. A proposal is used only after exact verification.

\runin{Review sequence}
Begin with \file{sha256sum -c SHA256SUMS} and \file{python3 -B check_records.py} from a fresh extraction. The second command checks saved counts, digests, decision keys and the restart boundary. These checks cannot establish exhaustiveness by themselves. For a full review use the driver instructions and compare the resulting inputs and decisions with the specified checkpoints. Keep all assertions enabled. Each required process must finish successfully. Empty output alone cannot certify an exclusion.

\begin{enumerate}
\item In \file{through39/}, the angle inputs, integer consequences, terminal records and regeneration scripts accompany the smaller-order calculation. A map line is a list of bounded face cycles. The exterior follows from the singly used edges.
\item In \file{40-primary/} and \file{40-rotations/}, two routes construct the same marked quotient. The signed sums supply the final exclusions. The rotation route also tests a wider set of auxiliary pieces.
\item In \file{41/}, \file{shortcut.sh} generates the cases. The separate \file{check41.py} can check its embedded records or match them against that generation.
\item In \file{42/}, \file{reproduce.sh} regenerates the rows and ordinary decisions. The additional verifier \file{evidence/42/second.py} checks the ordinary decisions and matches both multisets. Its \file{hard} mode checks the residuals alone. The geometric argument in Part 07.3 is required for the null entry.
\end{enumerate}
The computational claim depends on the coverage arguments, correct implementation and correct execution on the indicated inputs. Section numbers and the notation in this manuscript govern over historical cross-checks. The earlier archive also contains the positive example of order 52. It is not needed in any exclusion.

\subsection*{Locating an input through order 39}
The following index gives counts before and after linear elimination. Each entry $x/y$ denotes $x$ marked maps in the input and $y$ maps forwarded to the exact tests. To retrieve a particular row, select the family before filtering by order. Preserve its original line number, since the terminal logs use indices within entire families.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
Family & 35 & 36 & 37 & 38 & 39\\\midrule
$k=13$ & $7/0$ & $38/0$ & $226/0$ & $739/2$ & $1{,}640/9$\\
$k=14$ & $1/0$ & $36/1$ & $500/20$ & $4{,}823/207$ & $35{,}499/1{,}468$\\
$k=15$ & $0/0$ & $0/0$ & $4/0$ & $147/6$ & $1{,}951/143$\\
$k=16$ & $0/0$ & $0/0$ & $0/0$ & $0/0$ & $19/0$\\\bottomrule
\end{tabular}
\end{center}
All other quartic entries are zero. For the auxiliary disks, orders 14 through 19 give $2/0$, $8/0$, $43/5$, $109/4$, $443/36$ and $1{,}801/121$, respectively. No smaller order reaches this stage.

\runin{Contributions and limitations}
Joshua Wicoff, Independent Researcher, directed the project and managed its scope and verification programme. OpenAI's ChatGPT and Codex systems developed the arguments, wrote and ran the programs, performed the internal reviews, reconciled the records and drafted the manuscript. This work is primarily AI-generated. The reviews share mathematical ideas and some code. There has been no human mathematical verification, external peer review or formal proof-assistant certification. We make no priority claim. The lower bound leaves existence at 43 and the exact minimum open.

\smallskip\noindent{\small Original text, figures, data and certificates are available under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0} and original code under the \href{https://opensource.org/license/mit}{MIT license}, to the extent rights apply. See the supplement for notices and attribution.}

\Needspace{.52\textheight}

\end{document}